\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage{amsmath,amsthm,mathtools,newpxmath}
\usepackage{microtype,booktabs,placeins}
\usepackage[margin = 1in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{lag}{HTML}{0E5068}
\definecolor{fluct}{HTML}{A4411F}
\definecolor{guide}{HTML}{CBD4D6}
\definecolor{axis}{HTML}{41494F}
\definecolor{ink}{HTML}{164C61}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\ex}{e_x}
\newcommand{\UC}{U_{\rm C}}
\newcommand{\UP}{U_{\rm P}}
\newcommand{\Ul}{U_{\rm lam}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\gturb}{\gamma_{\rm turb}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\frob}{\mathrm F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\X}{\mathcal X}
\newcommand{\E}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\Om}{\mathcal O}
\newcommand{\CP}{\mathcal C}
\newcommand{\Lp}{\mathcal L}
\newcommand{\av}[1]{\langle#1\rangle}
\newcommand{\xt}[1]{\norm{#1}_{\X}}
\newcommand{\et}[1]{\norm{#1}_{\E}}
\newcommand{\dual}[1]{\norm{#1}_{\E^*}}
\newcommand{\file}[1]{\text{\small\texttt{\detokenize{#1}}}}
\newcommand{\codetree}{https://github.com/zhuolunyang0629/turbulence-threshold-verification/tree/aeeecd691f80e5db8e31f4548dfd8a6251158b45}
\newcommand{\kb}{\overline{k}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal J}
\newcommand{\Leg}{\mathsf L}
\newcommand{\Edual}{E^*}
\newcommand{\base}{V_*}
\newcommand{\test}{\mathcal T}
\newcommand{\DD}{\Omega_{\rm C}}
\newcommand{\wav}{\mathrm w}
\newcommand{\hh}{\mathrm h}
\newcommand{\real}{\operatorname{Re}}
\newcommand{\halfint}{\int_0^H\!}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[On the turbulence threshold for Couette and Poiseuille flows]
{On the turbulence threshold for plane Couette flow\\
 and pipe Poiseuille flow}
\author[D. Bian]{Dongfen Bian}
\author[E. Grenier]{Emmanuel Grenier}
\author[G. Iooss]{G\'erard Iooss}
\author[Z. Yang]{Zhuolun Yang}
\date{}

\address[D. Bian]{School of Mathematics and Statistics, Beijing Institute of Technology, Beijing 100081, China}
\email{biandongfen@bit.edu.cn}

\address[E. Grenier]{Academy of Mathematics and System Science, Chinese Academy of Science, Beijing, China}
\email{emmanuelgrenier@amss.ac.cn}

\address[G. Iooss]{Laboratoire J.A.Dieudonné, I.U.F., Université Côte d’Azur, Parc Valrose, 06108 Nice Cedex 02, France}
\email{iooss.gerard@orange.fr}

\address[Z. Yang]{Department of Mathematics, The Ohio State University, 231 West 18th Avenue, Columbus, OH 43210, USA}
	\email{yang.8242@osu.edu}

\begin{document}

\begin{abstract}
We study how small a perturbation of plane Couette flow or pipe Poiseuille flow can be
without decaying as time tends to infinity.
For all sufficiently large Reynolds numbers~$R$, we construct three-dimensional steady
solutions at a relative~$L^2$ distance of order~$R^{-1/2}$ from plane Couette flow and
travelling waves at a distance of order~$R^{-1}$ from pipe Poiseuille flow.
In the pipe we consider both prescribed flux and prescribed pressure gradient.
We call~$\gturb$ the turbulence threshold from~$X$ to~$Y$ if every perturbation
with initial~$X$-norm sufficiently small compared with~$R^{-\gturb}$ decays in~$Y$,
while some perturbation with initial~$X$-norm comparable to~$R^{-\gturb}$ does not.
For $X=Y=L^2$, our results imply that the thresholds, if they exist, are at least~$1/2$
and~$1$, respectively.
The proof relies on a computer-assisted estimate of the inverse of the linearized
operator which is uniform in the distance to the wall in rescaled variables.
\end{abstract}
\maketitle
\pdfbookmark[1]{Contents}{contents}
\tableofcontents

\section{Introduction and main results}

In this article, we study the transition to turbulence for plane Couette flow and
Poiseuille flow in a circular pipe. More precisely, we consider the three-dimensional
incompressible Navier--Stokes equations
\begin{equation}\label{NS}
 \partial_t U+(U\cdot\nabla)U-\nu\Delta U+\nabla P=0,\qquad
 \nabla\cdot U=0 .
\end{equation}
Here~$U$ denotes the velocity of the fluid, $P$ the pressure and~$\nu=R^{-1}$ the
inverse Reynolds number. We denote by~$\Ul$ the laminar solution of~\eqref{NS} and
by~$u=U-\Ul$ a perturbation of~$\Ul$.

How small can an initial perturbation be and still induce transition to turbulence?
Let~$a(R)$ denote the minimum amplitude of such perturbations measured in the energy
norm. Trefethen et al.~\cite[p.~582]{TTRD} conjectured that for plane Couette
flow~$a(R)=O(R^\beta)$ for some~$\beta<-1$. More generally, Baggett and
Trefethen~\cite[p.~1043]{BT} proposed to determine the \emph{threshold exponent}
\begin{equation*}
 \alpha=\inf\big\{\beta\in\R\mid a(R)=O(R^\beta)
                      \text{ as }R\to+\infty\big\}.
\end{equation*}

The answer depends on what one means by transition. Bedrossian, Germain and
Masmoudi~\cite[Definition~1.4 and Question~(Q1)]{survey} formulated the following
\emph{stability threshold} problem. Given two norms~$X$ and~$Y$, find the
smallest~$\gamma>0$ such that
\begin{equation*}
 \norm{u(0)}_X\ll\nu^\gamma
 \quad\Longrightarrow\quad
 \sup_{t>0}\norm{u(t)}_Y\ll1
 \quad\text{and}\quad
 \lim_{t\to+\infty}\norm{u(t)}_Y=0\,.
\end{equation*}
Here and in the sequel, we write~$a\lesssim b$ if~$a\le Cb$ for some constant~$C$
independent of~$\nu$, and~$a\ll b$ if~$C$ is sufficiently small, as
in~\cite[Section~2.1.1]{BGM}. We write~$a\approx b$ if~$a\lesssim b$ and~$b\lesssim a$.

For~$\norm{u(0)}_X\gg\nu^\gamma$, Bedrossian, Germain and Masmoudi~\cite[p.~543]{BGM}
speak of \emph{possible} instability. In Question~(Q2) of~\cite[p.~378, (1.5)]{survey},
with~$\gamma$ optimal in~(Q1) and~$\gamma'<\gamma$, they ask for a classification of all
solutions satisfying
\begin{equation*}
 \nu^\gamma\lesssim\norm{u(0)}_X\lesssim\nu^{\gamma'}
 \qquad\text{and}\qquad
 \sup_{t\ge0}\norm{u(t)}_Y\gtrsim1\,.
\end{equation*}

Notice that such a perturbation may still converge to zero as~$t\to+\infty$. On the
other hand, the perturbations constructed in this paper remain small in~$L^2$ for all
time and do not decay. We are interested in the second conclusion in~(Q1), namely,
whether for fixed~$\nu>0$ the flow \emph{relaminarizes}, i.e., whether
$\norm{u(t)}_Y\to0$ as~$t\to+\infty$.

\subsection{The turbulence threshold}

We fix the domain, the boundary conditions, the driving law and a class of global
solutions of~\eqref{NS}. For two norms~$X$ and~$Y$ independent of~$\nu$, we propose the
following definition.

\begin{definition}\label{def:threshold}
We call the exponent~$\gturb=\gturb(X,Y)$ the \emph{turbulence threshold} from~$X$ to~$Y$ if, for all sufficiently small~$\nu>0$, every solution satisfies
\begin{equation*}
 \norm{u(0)}_X\ll\nu^{\gturb}
 \quad\Longrightarrow\quad
 \lim_{t\to+\infty}\norm{u(t)}_Y=0\,,
\end{equation*}
and for each~$\gamma'\le\gturb$ there exists a solution satisfying
\begin{equation*}
 \nu^{\gturb}\lesssim\norm{u(0)}_X\lesssim\nu^{\gamma'}
 \qquad\text{and}\qquad
 \limsup_{t\to+\infty}\norm{u(t)}_Y>0\,.
\end{equation*}
\end{definition}

Notice that we allow~$\gamma'=\gturb$. Thus for the second condition it suffices to
find, for each sufficiently small~$\nu$, one solution
with~$\norm{u(0)}_X\approx\nu^{\gturb}$ which does not converge to~$\Ul$ in~$Y$. The
positive upper limit in the definition may tend to zero as~$\nu\to0$.

It follows that, whenever it exists, $\gturb$ is the smallest exponent~$\gamma$ for
which~$\norm{u(0)}_X\ll\nu^\gamma$ implies decay in~$Y$. Indeed, if~$\gamma<\gturb$, the
second condition of the definition gives a nondecaying perturbation
with~$\norm{u(0)}_X\approx\nu^{\gturb}\ll\nu^\gamma$ for~$\nu$ sufficiently small. In
particular, when both exponents exist, $\gturb$ is at most the stability threshold
in~(Q1) for the same norms and the same class of solutions.

For a steady or time-periodic solution with~$u(0)\ne0$, we have~$u(t)=u(0)$ for
arbitrarily large~$t$. Thus the first condition in Definition~\ref{def:threshold}
implies~$\nu^{\gturb}\lesssim\norm{u(0)}_X$. We are therefore led to look for such
solutions as close as possible to the laminar flow.

In what follows we consider all Leray--Hopf solutions
with~$\norm{u(0)}_X<\infty$. For prescribed flux the Leray--Hopf formulation uses
divergence-free test functions of zero flux. Unless otherwise specified, we take
\begin{equation}\label{amplitude}
 \norm u_X=\norm u_Y=\frac{\norm u_2}{\norm{\Ul}_2}\,,
\end{equation}
where the $L^2$ norms are taken over the whole periodic domain, without subtracting the mean.

\subsection{Main results}\label{results}

Let~$\T_L=\R/L\mathbb Z$. For a velocity profile~$U_R$ we denote by~$A_R$ its relative
distance to the laminar flow and by~$B_R$ the corresponding squared relative distance of
the gradients, i.e.,
\begin{equation}\label{AB}
 A_R=\frac{\norm{U_R-\Ul}_2}{\norm{\Ul}_2},\qquad
 B_R=\frac{\norm{\nabla(U_R-\Ul)}_2^2}{\norm{\nabla\Ul}_2^2}.
\end{equation}

We first consider plane Couette flow. The two plates~$y=\pm1$ move with
velocities~$\pm\ex$, where~$\ex$ denotes the unit vector in the~$x$ direction. We impose
periodic boundary conditions in~$x$ and~$z$ on the velocity and pressure. In this case
the laminar solution is~$\UC=y\ex$. Our first main result is the following.

\begin{theorem}[Plane Couette flow]\label{Couette}
For every $L_x,L_z>0$ and every sufficiently large $R$,
\eqref{NS} has a smooth steady solution $(U_R,P_R)$ in
$\T_{L_x}\times(-1,1)\times\T_{L_z}$ with $U_R|_{y=\pm1}=\pm\ex$,
$\partial_x U_R\not\equiv0$ and $\partial_z U_R\not\equiv0$.
For this solution, with $\Ul=\UC$,
\begin{equation}\label{estC}
 6.65<\sqrt R\,A_R<6.66,\qquad
 6.65<\sqrt R\,B_R<6.66 .
\end{equation}
\end{theorem}

We remark that the prescribed periods need not be the least periods of the solution. The
part of the velocity depending on~$x$ is concentrated near~$y=0$ on the
scale~$\sqrt{\nu}$. However, the change in the mean streamwise velocity extends over the
whole channel and gives the leading contribution to~$A_R$. We will see that the change
in the stress on the plates determines~$B_R$. Indeed, since~$U_R-\UC$ vanishes on both
plates, integrating~$\partial_y(U_R-\UC)_1$ we have
\begin{equation*}
 \int\nabla\UC:\nabla(U_R-\UC)=0,\qquad
 B_R=\frac{\norm{\nabla U_R}_2^2}{\norm{\nabla\UC}_2^2}-1\,.
\end{equation*}

We next consider Poiseuille flow in a circular pipe of radius one and axial period~$L$.
Let~$(x,r,\theta)$ denote the cylindrical coordinates. We impose the no-slip boundary
condition at~$r=1$. The laminar solution~$\UP=(1-r^2)\ex$ has flux~$\pi/2$ and pressure
drop per unit length~$4/R$. We prescribe either the flux or the pressure gradient,
allowing the other quantity to depend on time.

\begin{theorem}[Pipe Poiseuille flow]\label{Poiseuille}
For every $L>0$ and every sufficiently large $R$, \eqref{NS} has
smooth travelling waves
\[
 U=U_R(x-c_Rt,r,\theta),\qquad
 P=-G_R x+p_R(x-c_Rt,r,\theta)
\]
in $\T_L\times\{x_\perp\in\R^2:|x_\perp|<1\}$. Here $U_R|_{r=1}=0$,
and $U_R$ and $p_R$ are periodic in their first variable.
The profiles depend on both $x$
and $\theta$ and are invariant under rotation through $2\pi/11$.
The period $L$ may contain several identical cells.

With $\Ul=\UP$ and $Q_R$ denoting the flux, the two families satisfy
\[
 \begin{array}{lll}
 \text{fixed flux} & Q_R=\pi/2, & B_R=R G_R/4-1,\\[2pt]
 \text{fixed pressure gradient} & G_R=4/R, & B_R=1-2Q_R/\pi .
 \end{array}
\]
For both families, with the same constants independent of $L$,
\begin{equation}\label{estP}
 R A_R\longrightarrow A_\infty,\qquad
 R^{4/3}B_R\longrightarrow B_\infty,\qquad
 R^{2/3}(1-c_R)\longrightarrow\lambda_\infty ,
\end{equation}
where
\[
 \begin{aligned}
 2704.230395418&< A_\infty <2704.230395419,\\
 62882.2434107&< B_\infty <62882.2434108,\\
 368.716079561&< \lambda_\infty <368.716079562 .
 \end{aligned}
\]
Finally, for $j=0,1$,
\[
 \lim_{D\to\infty}\limsup_{R\to\infty}
 \frac{\displaystyle\int_{r>D R^{-1/3}}
            |\nabla^j(U_R-\UP)|^2}
      {\displaystyle\int_{r<1}|\nabla^j(U_R-\UP)|^2}=0 .
\]
\end{theorem}

In this case the perturbation is of order~$\nu^{2/3}$ near the axis on the
scale~$r\sim\nu^{1/3}$. Since the area of this part of the cross-section is of
order~$\nu^{2/3}$, we gain another factor~$\nu^{1/3}$ in the~$L^2$ norm, which explains
the order~$\nu$ in~\eqref{estP}. See Section~\ref{p:sec:scaling} for the change of variables.

\subsection{Consequences for the turbulence threshold}
For the norms in~\eqref{amplitude}, denote by~$\gamma_{\rm C}$ and~$\gamma_{\rm P}$
the turbulence thresholds for plane Couette flow and pipe Poiseuille flow, respectively,
whenever they exist. For the solutions of Theorem~\ref{Couette} the velocity is
independent of time, while for those of Theorem~\ref{Poiseuille} it changes only by a
translation in~$x$. Thus in both cases~$\norm{u(t)}_Y=\norm{u(0)}_X=A_R>0$ for all~$t$.
It follows from Definition~\ref{def:threshold}, \eqref{estC} and~\eqref{estP} that
\begin{equation*}
 \nu^{\gamma_{\rm C}}\lesssim A_R\approx\sqrt{\nu}\quad\text{in the channel},\qquad
 \nu^{\gamma_{\rm P}}\lesssim A_R\approx\nu\quad\text{in the pipe}\,.
\end{equation*}
The latter estimate holds for both prescribed flux and prescribed pressure gradient.
Letting~$\nu\to0$, we obtain
\begin{equation}\label{gammas}
 \gamma_{\rm C}\ge\tfrac12,\qquad \gamma_{\rm P}\ge1 .
\end{equation}

It is an open question whether the two inequalities in~\eqref{gammas} are optimal.
The solutions constructed above already satisfy the second condition in
Definition~\ref{def:threshold} with exponents~$1/2$ and~$1$, respectively. Thus to
prove equality it suffices to show that there exist
constants~$c_{\rm C},c_{\rm P}>0$ such that for all sufficiently small~$\nu$ every
solution relaminarizes provided that
\begin{equation*}
 \norm{u(0)}_X\le c_{\rm C}\sqrt{\nu}\quad\text{in the channel},\qquad
 \norm{u(0)}_X\le c_{\rm P}\nu\quad\text{in the pipe}\,.
\end{equation*}
For plane Couette flow, Chen, Wei and Zhang~\cite[Theorem~1.1]{CWZ} proved decay for
initial perturbations of size at most~$c\nu$ in~$H^2$. We emphasize that the choice of
the norm is important here, since the periods of the elementary cells in our
construction tend to zero as~$\nu\to0$. For Poiseuille flow in a pipe, the spectral
estimate in~\cite[Theorem~1.1]{pipe} by the same authors concerns the linearized equations.

We may also take~$\norm{v}_X=\norm{\nabla v}_2/\norm{\nabla\Ul}_2$ for admissible~$H^1$
perturbations with zero trace on the walls, keeping~$Y$ as in~\eqref{amplitude}. In this
case~$\norm{u(0)}_X=\sqrt{B_R}$ for the solutions in Theorems~\ref{Couette}
and~\ref{Poiseuille}. Thus by~\eqref{estC} and~\eqref{estP}, the turbulence thresholds,
if they exist, are at least~$1/4$ and~$2/3$, respectively.

\subsection{Transition to turbulence in shear flows}\label{nagata}
Let us recall the stability diagram of Schmid and
Henningson~\cite[pp.~3--7, Fig.~1.2]{SH}. For~$R<R_E$ the energy of any perturbation
decreases monotonically. For~$R_E<R<R_G$ the energy of a perturbation may increase for
some time, although every solution eventually returns to the laminar flow. Notice that
the existence of a second steady solution, even if it is unstable, precludes global
stability of the laminar flow. Thus the critical Reynolds number~$R_G$ for global
stability may be smaller than the Reynolds number~$R_T$ for the onset of sustained turbulence.

For~$R>R_G$ the laminar flow may still be \emph{conditionally stable}, i.e., all
sufficiently small perturbations decay. There are also arbitrarily large perturbations
which decay.
For example, for plane Couette flow, $u=b e^{-\nu\pi^2t}\sin(\pi y)\ex$ is such a
perturbation for any~$b\in\R$.

Estimates of the amplitude below which all disturbances decay were obtained by Kreiss,
Lundbladh and Henningson~\cite[Section~2]{KLH} and Liefvendahl and
Kreiss~\cite[p.~311]{LK}. Chapman~\cite{Ch} studied the dependence of the size of
the basin of attraction of the laminar flow on~$R$.

If we measure the initial perturbation in~$X$ and take failure to relaminarize in~$Y$
as the criterion for transition, then Definition~\ref{def:threshold} implies
$\alpha=-\gturb$ in the notation of Baggett and Trefethen~\cite{BT}, provided
$\gturb$ exists. However, $\alpha$ may exist even when~$\gturb$ does not. For instance, if
$a(R)\approx R^{-\gamma}\log R$, then~$\alpha=-\gamma$, although no exponent
satisfies both conditions in Definition~\ref{def:threshold}.

It is interesting to compare~\eqref{estP} with the experiment of Hof, Juel and
Mullin~\cite{HJM}. They injected a pulse of water through six holes in the wall of a
pipe and found that the minimum injection rate needed to trigger turbulence downstream,
divided by the flux in the pipe, was of order~$R^{-1}$. Although the same power appears
in~\eqref{estP}, the quantity measured in the experiment is a ratio of fluxes,
whereas~$A_R$ is the relative~$L^2$ norm of a velocity perturbation. The agreement of
the two powers alone does not imply that~$\gamma_{\rm P}=1$.

\subsection{The lift-up effect and the self-sustaining process}

We illustrate by an example for plane Couette flow the distinction between transient
growth and failure to relaminarize. Recall that for a smooth
perturbation~$u=(u_1,u_2,u_3)$ of~$\UC$, the Reynolds--Orr
equation~\cite[Eq.~(1.11)]{SH} reads
\begin{equation*}
 \frac12\frac{d}{dt}\norm{u}_2^2
 =-\int u_1u_2\,dx\,dy\,dz-\nu\norm{\nabla u}_2^2\,.
\end{equation*}
Consider a pair of counter-rotating streamwise vortices, usually called \emph{rolls}.
Where the rolls lift slower fluid into a faster layer, we have~$u_2>0$ and~$u_1<0$, and
where they carry faster fluid downwards, we have~$u_2<0$ and~$u_1>0$. In both cases the
first term on the right hand side gives a positive contribution to the energy of the
perturbation. The resulting regions of low and high streamwise velocity are called \emph{streaks}.

To see this \emph{lift-up effect}~\cite[Sections~1.3 and~1.4.2]{BGM} directly
from~\eqref{NS}, let us consider solutions independent of~$x$. We set~$\tau=\nu t$ and write
\[
 u=(v_1,\nu v_2,\nu v_3)(\tau,y,z),\qquad
 P=\nu^2 q(\tau,y,z),\qquad v_\perp=(v_2,v_3).
\]
Substituting in~\eqref{NS}, we obtain
\[
 \begin{aligned}
  \partial_\tau v_\perp+(v_\perp\cdot\nabla)v_\perp
    -\Delta v_\perp+\nabla q&=0,\qquad \nabla\cdot v_\perp=0,\\
  \partial_\tau v_1+v_\perp\cdot\nabla v_1-\Delta v_1&=-v_2,
 \end{aligned}
\]
where~$\nabla$ and~$\Delta$ are taken in the variables~$(y,z)$ and~$v_1,v_\perp$ vanish at~$y=\pm1$.

We take~$v_1(0)=0$ and fix smooth divergence-free initial data~$v_\perp(0)$ vanishing on
the plates with~$v_2(0)\not\equiv0$. Then~$\partial_\tau v_1(0)=-v_2(0)\not\equiv0$.
Since the above system is independent of~$\nu$, we can choose~$\tau_0>0$ independent
of~$\nu$ such that
\[
 \norm{u(0)}_X\approx\nu,\qquad \norm{u(\tau_0/\nu)}_Y\gtrsim1.
\]
On the other hand, by the energy estimate and the Poincar\'e inequality, $v_\perp$
decays exponentially in~$L^2$. Applying the same estimates to the equation for~$v_1$
with the exponentially decaying right hand side~$-v_2$, we obtain exponential decay
of~$v_1$ as well. Thus a perturbation of order~$\nu$ grows to order one and eventually
decays to zero. For the solutions of Theorems~\ref{Couette} and~\ref{Poiseuille}, we
have~$\norm{u(t)}_Y=A_R>0$ for all~$t$ and~$A_R\to0$ as~$R\to+\infty$.

In the above example the equations for the rolls are independent of the streaks. For
solutions depending on~$x$, the streaks can in turn sustain the rolls. In the
\emph{self-sustaining process} proposed by Waleffe~\cite[Section~II, Fig.~1]{W97}, the
streaks produced by the rolls become unstable to a wave depending on~$x$ which bends the
streaks in the spanwise direction. The wave extracts energy from the streaks and,
although its average in~$x$ is zero, its Reynolds stresses can regenerate the rolls.

\subsection{Three-dimensional equilibria of plane Couette flow}\label{sec:equilibria}
By continuation of a branch of equilibria bifurcating from Taylor vortices,
Nagata~\cite[Sections~2 and~3]{N} obtained numerically three-dimensional equilibria at
zero rotation. Waleffe~\cite[Sections~IV and~V]{W03} recovered these equilibria by
continuation from free-slip to no-slip boundary conditions. Equilibria concentrated near
the centre of the channel, as in Theorem~\ref{Couette}, were computed by Eckhardt and
Zammert~\mbox{\cite[Section~3.1]{EZ}}. We do not know whether the solutions constructed
in this paper belong to Nagata's branch.

For the equilibria in Theorem~\ref{Couette} we can determine the directions of the
energy transfers in Waleffe's self-sustaining process. To this end we write
\begin{equation}\label{c:decomp}
 U_R=M(y)\ex+s(y,z)\ex+\mathbf r(y,z)+\mathbf w(x,y,z)\,,
\end{equation}
where~$M$ is the horizontal average of~$(U_R)_1$ and~$M+s$ is its average in~$x$.
Here~$s$ denotes the streak, $\mathbf r$ the rolls, i.e., the transverse part of the
average of~$U_R$ in~$x$, and~$\mathbf w=(w_1,w_2,w_3)$ the wave, with zero average
in~$x$. Denote by~$[\,\cdot\,]$ the volume average. Taking the inner product
of~\eqref{NS} with~$\mathbf r$ and integrating by parts, we have
\begin{equation}\label{c:roll-work}
 \nu\big[|\nabla\mathbf r|^2\big]
 =-\big[\mathbf r\cdot(\mathbf w\cdot\nabla)\mathbf w\big]
 =\big[\mathbf w\cdot(\mathbf w\cdot\nabla)\mathbf r\big]\,.
\end{equation}
In particular, the work done by the Reynolds stresses of the wave on the rolls is equal
to the viscous dissipation of the rolls. For the solutions in Theorem~\ref{Couette}, the
work done on the wave by the mean shear and by the streak satisfies, respectively,
\[
 -[M'w_1w_2]<0,\qquad
 -[w_1\,\mathbf w\cdot\nabla s]>
 \nu\big[|\nabla\mathbf w|^2+|\nabla\mathbf r|^2\big].
\]
Thus the wave returns energy to the mean flow. The energy transferred from the streak to
the wave compensates for this loss as well as for the viscous dissipation of both the
wave and the rolls. All these transfers take place simultaneously in a steady flow. We
prove the two inequalities in Section~\ref{c:sec:transfer}.

\subsection{The basin of attraction of plane Couette flow}
Pringle, Willis and Kerswell~\cite[Section~1]{PWK} looked for a perturbation of least
energy on the laminar--turbulent boundary, called a \emph{minimal seed}. For plane
Couette flow, the dependence of this energy on~$R$ was studied by Duguet et
al.~\cite[p.~084103-2]{DMBH}.

At~$R=1000$, Wang, Gibson and Waleffe~\cite[Fig.~5]{WGW} followed numerically the two
branches of the unstable manifold of a lower branch equilibrium. One of the trajectories
returned to the laminar flow while the other developed turbulent motion. We remark that
upon enlarging the domain one may encounter instabilities with longer periods. In the
case of Theorem~\ref{Couette}, although the channel is fixed, the number of elementary
cells in the channel tends to infinity with~$R$.

It would be interesting to know whether, for all sufficiently small~$\nu$, there exist
solutions with~$\norm{u(0)}_X=o(\sqrt{\nu})$ converging in~$L^2$, possibly up to
translations, to the equilibria of Theorem~\ref{Couette}. Since translations preserve
the distance to~$\UC$, we would have~$\lim_{t\to+\infty}\norm{u(t)}_Y=A_R>0$.
By Definition~\ref{def:threshold} this would imply~$\gamma_{\rm C}>1/2$ whenever
the threshold exists.

\medskip
The rest of the paper is organized as follows. In Section~\ref{sec:common} we outline
the proofs and give some preliminary estimates. Section~\ref{c:sec:cell} is devoted to
the proof of Theorem~\ref{Couette}. In Sections~\ref{p:sec:scaling} and~\ref{p:sec:ext}
we derive the equations for the travelling waves and estimate the linearized operator,
respectively. We complete the proof of Theorem~\ref{Poiseuille} in
Section~\ref{p:sec:limits}. In Appendices~\ref{ap:channel} and~\ref{ap:pipe} we give the
details of the computer-assisted estimates and specify the arithmetic assumptions used
in the computations.
The programs and numerical data for both proofs are in our
\href{https://github.com/zhuolunyang0629/turbulence-threshold-verification}{GitHub repository}
(revision~\href{\codetree}{\file{aeeecd691f80}}).

\subsection{AI disclosure}
We obtained Theorem \ref{Couette} accidentally with ChatGPT Astra 6.3 while working on other objectives. We went on searching for Theorem \ref{Poiseuille}. We found the results interesting, so we polished the writing and proposed Definition \ref{def:threshold}. We claim no credit for the proof of Theorems \ref{Couette} and \ref{Poiseuille}.

\section{Preliminaries}\label{sec:common}

\subsection{Outline of the proofs}

Let us first explain the different powers of~$\nu$ in Theorems~\ref{Couette}
and~\ref{Poiseuille}. In the channel the Couette flow vanishes to first order at~$y=0$.
In the pipe, in a frame moving with the velocity of the Poiseuille flow at the axis, the
laminar velocity is~$-r^2\ex$ and vanishes to second order. Suppose more generally that
the variation of the laminar velocity at a distance~$d$ from the centre is of
order~$d^m$. We look for a perturbation of the same order whose length scale is~$d$. In
the frame moving with the velocity at the centre, the convection and diffusion terms are
then of orders~$d^{2m-1}$ and~$\nu d^{m-2}$, respectively. Equating these two
quantities, we obtain
\begin{equation*}
 d^{m+1}=\nu\,.
\end{equation*}
This suggests taking~$d=\sqrt{\nu}$ for plane Couette flow and~$d=\nu^{1/3}$ for pipe
Poiseuille flow. In the first case we look for a steady solution. In the second case the
speed of the wave is also an unknown and we look for a correction of order~$d^2$ to the
velocity at the axis.

After a change of variables we are thus led in both cases to a problem with viscosity
one on a periodic cell, with the distance to the wall of order~$d^{-1}$. We first
construct an approximate solution on such a cell. The main difficulty is to obtain an
estimate for the inverse of the linearized operator independent of the distance to the
wall. Moreover, since each prescribed period must contain an integral number of cells,
we need to vary the wave numbers in a fixed neighbourhood of their initial values. It is
important that this neighbourhood be independent of the distance to the wall as well.

In passing back to the original variables there is a difference between the two
problems. In the pipe the perturbation is concentrated near the axis and the area of the
cross-section it occupies enters the calculation of its~$L^2$ norm. In the channel one
might expect a similar gain in the~$L^2$ norm from the small thickness of the layer
about~$y=0$. However, the transport of streamwise momentum in this layer changes the
mean velocity throughout the channel. By conservation of streamwise momentum, the same
constant determines the leading terms in the change of the mean velocity and in the
excess stress on the plates. This explains why we obtain the same bounds for~$A_R$
and~$B_R$ in~\eqref{estC}.

\subsection{An inverse estimate}
We first give two elementary lemmas which will be used in both proofs. Let~$\mathcal V$
and~$\mathcal W$ be real Hilbert spaces of perturbations and test functions,
respectively. In our applications the two norms are equivalent for each fixed cell.
However, the constants in the equivalence of the norms may depend on the distance to the wall.

For the linearized operator~$L$, we estimate~$h$ in terms of~$Lh$ and finitely many
linear functionals~$P_i h$. If we could solve the adjoint equations~$L^*z_i=P_i$, then
we would have~$P_i h=(Lh)[z_i]$. In fact, it suffices to solve these equations
approximately, provided that we estimate the errors in~$\mathcal V^*$. In particular,
the estimates must hold for all the Fourier modes, including those which are omitted in
the calculation of~$z_i$.

\begin{lemma}\label{lem:measure}
Let $L:\mathcal V\to\mathcal W^*$ be a bounded Fredholm operator of index zero. Suppose $P_i\in\mathcal V^*$ and $z_i\in\mathcal W$, $1\le i\le N$, satisfy
\begin{align}
 \mu\norm{h}_{\mathcal V}^2
 &\le b_1\norm{Lh}_{\mathcal W^*}\norm h_{\mathcal V}
       +b_2\norm{Lh}_{\mathcal W^*}^2+\sum_{i=1}^N|P_i h|^2
       \quad(h\in\mathcal V)\,,\label{eq:commonenergy}\\
 \sum_i\norm{z_i}_{\mathcal W}^2&\le Z_0^2,\qquad
 \sum_i\norm{P_i-L^*z_i}_{\mathcal V^*}^2\le\eta^2\,,\label{eq:commontest}
\end{align}
where $(L^*z)[h]=(Lh)[z]$ and the constants are nonnegative. If $K>0$ satisfies
\begin{equation}\label{eq:commonK}
 b_1/K+b_2/K^2+(\eta+Z_0/K)^2<\mu\,,
\end{equation}
then $L$ is invertible and $\norm{L^{-1}}_{\mathcal W^*\to\mathcal V}\le K$.
\end{lemma}
\begin{proof}
Since~$P_i h=(Lh)[z_i]+(P_i-L^*z_i)[h]$, by the triangle inequality in~$\R^N$
and~\eqref{eq:commontest}, we have
\begin{equation}\label{eq:commonobs}
 \left(\sum_i|P_i h|^2\right)^{1/2}
 \le Z_0\norm{Lh}_{\mathcal W^*}+\eta\norm h_{\mathcal V}\,.
\end{equation}
If~$\norm h_{\mathcal V}=1$ and~$\norm{Lh}_{\mathcal W^*}\le 1/K$, substituting the
above estimate into~\eqref{eq:commonenergy} gives a contradiction to~\eqref{eq:commonK}.
Hence~$\norm h_{\mathcal V}\le K\norm{Lh}_{\mathcal W^*}$ for all~$h\in\mathcal V$. In
particular, $L$ is injective. Since~$L$ is Fredholm of index zero, it is also
surjective. The lemma is proved.
\end{proof}

\subsection{Correction of an approximate solution}
Once we have the inverse estimate, we use the contraction mapping theorem to correct the
approximate solution. For the pipe it is convenient to use a more accurate approximation
to estimate the residual, keeping the previously constructed adjoint tests. We therefore
allow the operator~$A$ in the following lemma to differ from the derivative at the
approximate solution. We will also use the last estimate in the lemma to compare
solutions in pipes of different radii.

\begin{lemma}\label{lem:correction}
Let~$\mathcal U,\mathcal Z$ be Banach spaces and let $A:\mathcal U\to\mathcal Z$
be an isomorphism with $\norm{A^{-1}}\le M$. Suppose that on the closed ball
$\norm h_{\mathcal U}\le r$ we have
\begin{equation*}
 F(h)=f+Ah+\mathcal R h+B(h,h)\,,
\end{equation*}
where $\mathcal R$ and $B$ are bounded linear and bilinear maps into~$\mathcal Z$,
respectively. If
\begin{equation}\label{eq:commonball}
 M\big(\norm f_{\mathcal Z}+r\norm{\mathcal R}+r^2\norm B\big)<r,\qquad
 M\big(\norm{\mathcal R}+2r\norm B\big)<1\,,
\end{equation}
then $F$ has a unique zero in this ball. Moreover, for any two points of the ball,
\begin{equation}\label{eq:commonstability}
 \norm{h_1-h_2}_{\mathcal U}\le
 \frac{M}{1-M(\norm{\mathcal R}+2r\norm B)}
 \norm{F(h_1)-F(h_2)}_{\mathcal Z}\,.
\end{equation}
\end{lemma}
\begin{proof}
Let~$T(h)=h-A^{-1}F(h)$. By the first inequality in~\eqref{eq:commonball}, $T$ maps the
closed ball into a strictly smaller concentric ball. Since
$B(h_1,h_1)-B(h_2,h_2)=B(h_1-h_2,h_1)+B(h_2,h_1-h_2)$, we have
\begin{equation*}
 \norm{T(h_1)-T(h_2)}_{\mathcal U}
 \le M\big(\norm{\mathcal R}+2r\norm B\big)\norm{h_1-h_2}_{\mathcal U}\,.
\end{equation*}
By the second inequality in~\eqref{eq:commonball} and the contraction mapping theorem,
$T$ has a unique fixed point in the ball, which is the desired zero of~$F$.
Subtracting the two equalities~$h_i=T(h_i)+A^{-1}F(h_i)$ and using the above
estimate, we obtain~\eqref{eq:commonstability}.
\end{proof}

We remark that for a symmetric bilinear map on a real Hilbert space the
estimate~$\norm{B(h,h)}\le b\norm h^2$ implies~$\norm B\le b$. Indeed, for two unit
vectors this follows from the polarization identity and the parallelogram law. We use
this observation for the velocity in both problems. In the pipe we estimate the product
of the wave speed and the velocity separately.

\subsection{Pressure and regularity}\label{sec:regularity}
In both problems we first obtain a weak solution by testing the equations against
divergence-free vector fields with zero trace on the walls and with the same symmetries
as the solution. For completeness we explain how to recover the pressure and obtain
smoothness of the solution. Here we can fix the cell, since we do not need a regularity
estimate uniform in its size.

In the pipe we include the constant pressure gradient in the forcing term. In either
case the weak equation then holds for every divergence-free test function vanishing on
the walls. Indeed, by the invariance of the solution under the finite group of
symmetries, the integral in the weak formulation is unchanged if we replace the test
function by its average over this group. The same argument applies to translations by
the smaller periods of the solution.

The residual in the momentum equation thus defines a bounded linear functional on the
space of periodic~$H^1$ vector fields with zero trace on the walls, which vanishes on
the kernel of the divergence operator. Recall that the divergence maps this space onto
the subspace of~$L^2$ functions with zero mean and has a bounded right inverse. Indeed,
we can solve the divergence equation with zero boundary values on a cut
cell~\cite[Chap.~III]{Galdi} and extend the solution periodically across its end faces.
It follows that there exists a periodic pressure in~$L^2$, unique upon fixing its mean.
By uniqueness, the normalized pressure has the same symmetries as the velocity.

For plane Couette flow we subtract the linear velocity with the prescribed boundary
values, so that in both cases the boundary conditions for the Stokes system are
homogeneous. Since the velocity belongs to~$H^1\subset L^6$, the convection term belongs
to~$L^{3/2}$. The additional transport term in the moving frame belongs to~$L^2$. By the
interior and boundary estimates for the Stokes system~\cite[Chap.~IV]{Galdi}, the
velocity belongs to~$W^{2,3/2}$. Here the periodic faces are interior to the
periodically extended domain. In particular, the gradient belongs to~$L^3$, so that the
right hand side is in~$L^2$. Applying the Stokes estimates again, we obtain~$H^2$
regularity of the velocity. Thus the velocity is bounded and its gradient belongs
to~$L^6$, which in turn gives~$W^{2,6}$ regularity. Differentiating the equation and
iterating the above argument, we obtain smoothness up to the walls.

\section{Steady solutions near plane Couette flow}\label{c:sec:cell}

In this section we prove Theorem~\ref{Couette}. We first make a change of variables so
that the viscosity is equal to one and the distance between the two plates tends to
infinity as~$R\to\infty$. In these variables our approximate solution agrees
with~$(SY-C)\ex$ outside a fixed neighbourhood of the midplane in the upper half of the
channel. We will see that the constant~$C$ in this expression plays the same role in the
estimates of~$A_R$ and~$B_R$.

\subsection{A change of variables}\label{c:periods}
Let~$\DD=\T_{L_x}\times(-1,1)\times\T_{L_z}$. For~$H>0$ to be chosen below, we
set~$(X,Y,Z)=H(x,y,z)$ and consider the following problem in the enlarged channel
\begin{equation}\label{c:wide}
 -\Delta V+(V\cdot\nabla)V+\nabla P_V=0,\qquad
 \nabla\cdot V=0,\qquad V|_{Y=\pm H}=\pm(SH-C)\ex\,.
\end{equation}
Throughout this section we take~$S=165$. The constant~$C$ will be determined by the
approximate solution.

We first consider solutions of~\eqref{c:wide} periodic in~$X$ and~$Z$ with wave
numbers~$a$ and~$b$, respectively. For convenience we still denote by~$V$ the velocity
in the variables~$(\theta,Y,\zeta)$, where~$(\theta,\zeta)=(aX,bZ)$, and by~$\av{\cdot}$
the average over the two angles of period~$2\pi$. We look for solutions satisfying
\begin{align}
 V(\theta+\pi,Y,-\zeta)&=(V_1,V_2,-V_3)(\theta,Y,\zeta)\,,\nonumber\\
 V(-\theta,-Y,\zeta+\pi)&=(-V_1,-V_2,V_3)(\theta,Y,\zeta)\,.\label{c:symmetry}
\end{align}
By the second equality in~\eqref{c:symmetry}, it suffices to determine~$V$ for~$Y\ge0$.
Moreover, $\av{V_1}$ is odd in~$Y$ and, by the first equality, $\av{V_3}=0$.
Since~$\partial_Y\av{V_2}=0$ and~$V_2$ vanishes on the plates, we also have~$\av{V_2}=0$.

In order to obtain the prescribed periods in Theorem~\ref{Couette}, we will need to vary
both~$a$ and~$b$ near~$a_0=3/4$ and~$b_0=3/2$, respectively. To this end we
introduce~$D=\operatorname{diag}(a_0/a,1,b_0/b)$ and~$\nabla_0=(a_0\partial_\theta,\partial_Y,b_0\partial_\zeta)$,
and denote
\begin{equation*}
 \norm h_E^2=\halfint\av{|\nabla_0h|^2}\dd Y\,.
\end{equation*}
Note that~$\nabla\cdot(Dh)=\nabla_0\cdot h$. Thus by writing the perturbation in the
form~$Dh$ we can impose the same divergence-free condition on~$h$ for all~$a,b$. Our
main result in the enlarged channel is the following proposition.

\begin{samepage}
\begin{proposition}[A cell between distant walls]\label{c:cell}
There are a constant~$85.48<C<85.49$ and a fixed field~$W=d_*(Y)\ex+f_*$ with~$\av{f_*}=0$ and~$W=-C\ex$ for~$Y\ge26$. For all sufficiently large~$H$ and all~$(a,b)$ in one fixed neighbourhood of~$(a_0,b_0)$, system~\eqref{c:wide} has a smooth solution with periodic pressure, symmetries~\eqref{c:symmetry} and nontrivial dependence on both horizontal variables. Its velocity has the form
\begin{equation}\label{c:cellV}
 V=(SY+d_*)\ex+D(f_*+h),\qquad \norm h_E\le10^{-6}\,.
\end{equation}
Here~$h$ has zero wall values and obeys~\eqref{c:symmetry}.
\end{proposition}
\end{samepage}

We postpone the proof of Proposition~\ref{c:cell} to Section~\ref{c:sec:correct}. Let us
first use it to prove Theorem~\ref{Couette}. For a given~$R$, in order that the
velocities of the plates be~$\pm\ex$ after rescaling, we choose~$H$ so that
\begin{equation}\label{c:height}
 R=H(SH-C),\qquad H=\frac{C+\sqrt{C^2+4SR}}{2S}\,.
\end{equation}
In general neither~$HL_x$ nor~$HL_z$ is an integral multiple of the corresponding period
for~$(a_0,b_0)$. Let~$j,k$ be the nearest integers to~$HL_xa_0/(2\pi)$
and~$HL_zb_0/(2\pi)$, respectively, which are positive for~$R$ sufficiently large. Then
\begin{equation*}
 a=\frac{2\pi j}{HL_x},\qquad b=\frac{2\pi k}{HL_z},\qquad
 |a-a_0|+|b-b_0|\le\frac{\pi}{H}\left(\frac1{L_x}+\frac1{L_z}\right)\,.
\end{equation*}
In particular, for all sufficiently large~$R$ we can apply Proposition~\ref{c:cell} with
these wave numbers. We extend the solution periodically and set
\begin{equation}\label{c:scale}
 U_R(x,y,z)=\frac HR V(Hx,Hy,Hz),\qquad
 P_R(x,y,z)=\frac{H^2}{R^2}P_V(Hx,Hy,Hz)\,.
\end{equation}
Then we obtain a solution of~\eqref{NS} in~$\DD$ with the desired boundary conditions.
Indeed, each term in the momentum equation acquires the factor~$H^3/R^2$, and the
boundary values follow from~\eqref{c:height}. There are~$j$ periods in~$x$ and~$k$
periods in~$z$. Here we have used the fact that the neighbourhood in
Proposition~\ref{c:cell} is independent of~$H$, since~$H$ is already determined by~$R$
when we choose the two periods.

\subsection{Estimates of the velocity and the wall stress}\label{c:sec:compare}

It remains to prove~\eqref{estC}. We write~$V=(SY+d)\ex+f$ with~$\av f=0$. Taking the
horizontal average of the first component of~\eqref{c:wide} and using the
divergence-free condition, we obtain
\begin{equation}\label{c:stress}
 T=S+d'-\av{f_1f_2}\quad\text{independent of }Y\,.
\end{equation}
At either plate the second term in the stress~$(S+d')-\av{f_1f_2}$ vanishes. To
estimate~$T$ it is convenient to integrate~\eqref{c:stress} over the part of the channel
where~$f_*$ vanishes. In fact, shrinking the neighbourhood of~$(a_0,b_0)$ if necessary,
we may assume that~$\norm{D^2}\le1.1$. Since the mean of~$h$ vanishes at~$Y=0$
and~$d_*(26)=-C$, by~\eqref{c:cellV} and the Cauchy--Schwarz inequality we have
\begin{align}
 |d(26)+C|&\le\sqrt{1.1\cdot26}\,10^{-6}\,,\nonumber\\
 \int_{26}^H|\av{f_1f_2}|\dd Y
 &\le\frac12\int_{26}^H\av{|f|^2}\dd Y
 \le\frac{1.1\cdot10^{-12}}{2a_0^2}<10^{-12}\,.\label{c:tail}
\end{align}
Here we used the Poincar\'e inequality on the reference torus in the last inequality.
Now integrating~\eqref{c:stress} from~$26$ to~$H$ and using~$d(H)=-C$, for~$H\ge260$ we obtain
\begin{equation}\label{c:delta}
 H|T-S|\le\frac{H}{H-26}\big(\sqrt{1.1\cdot26}\,10^{-6}+10^{-12}\big)
 <6\cdot10^{-6}\,.
\end{equation}

We first estimate~$B_R$. Multiplying~\eqref{NS} by~$U_R$ and integrating by parts
over~$\DD$, we see that the integrals involving the pressure and the convection term
vanish by periodicity and the boundary conditions. Since both the outward unit normal
and the velocity change signs from one plate to the other, we have
\begin{equation*}
 \int_{\DD}|\nabla U_R|^2
 = L_xL_z\sum_{\sigma=\pm1}\av{\partial_y(U_R)_1}\big|_{y=\sigma}
 =2L_xL_z\,\frac{H^2T}{R}\,,
\end{equation*}
where in the last equality we used~\eqref{c:scale}, \eqref{c:stress} and the fact
that~$f=0$ on the plates. Since the corresponding integral for~$\UC$ is~$2L_xL_z$, it
follows from~\eqref{c:height} that
\begin{equation}\label{c:drag}
 B_R=\frac HR\big(C+H(T-S)\big)\,.
\end{equation}

To estimate~$A_R$, we observe that the Couette flow in the enlarged channel with the
same boundary values as~$V$ is~$(S-C/H)Y\ex$. Denoting the difference of the mean
streamwise velocities by~$g(Y)=d(Y)+CY/H$ and integrating~\eqref{c:stress} from~$Y$
to~$H$, we have
\begin{equation}\label{c:triangle}
 g(Y)=-\big(C+H(T-S)\big)(1-Y/H)-\int_Y^H\av{f_1f_2}(t)\dd t\,.
\end{equation}
Thus the same constant~$C+H(T-S)$ as in~\eqref{c:drag} occurs in the linear function
in~\eqref{c:triangle}. By~\eqref{c:tail}, for~$Y\ge26$ the error in approximating~$g$ by
this function is less than~$10^{-12}$. See Figure~\ref{c:fig:comparison} for the
corresponding profiles of the approximate solution.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,text=axis]
\tikzset{mean/.style={draw=lag,line width=1.05pt,line join=round},
         rms/.style={draw=fluct,line width=1.0pt,dash pattern=on 3pt off 1.35pt,line join=round}}
\foreach \capY/\shiftX/\dist/\heading in {8/0/0.828/{Near the midplane},64/7.73/0.1035/{From midplane to plate}}{
 \begin{scope}[shift={(\shiftX,0)},x=\dist cm,y=.041cm]
  \node[anchor=south west,inner sep=0pt,font=\small\bfseries,text=black] at (0,91) {\heading};
  \foreach \v in {20,40,60,80}{
   \draw[guide,line width=.28pt] (0,\v)--(\capY,\v);
   \node[left=2pt] at (0,\v) {\v};
  }
  \ifnum\capY=64
   \fill[lag,opacity=.055] (0,0) rectangle (8,85);
   \draw[lag!50,densely dotted] (8,0)--(8,85);
  \fi
  \draw[axis,line width=.4pt] (0,85)--(0,0)--(\capY,0);
  \foreach \j in {0,...,4}{
     \pgfmathtruncatemacro{\xx}{\j*\capY/4}
     \draw[axis,line width=.38pt] (\xx,0)--(\xx,-1.45) node[below=1pt] {\xx};
  }
\ifnum\capY=8
  \draw[mean] plot coordinates {
   (0.0000000,-0.0000000) (0.0147059,1.8953075) (0.0294118,3.7893283) (0.0441176,5.6807753) (0.0588235,7.5683604)
   (0.0735294,9.4507950) (0.0882353,11.3267887) (0.1029412,13.1950499) (0.1176471,15.0542856) (0.1323529,16.9032013)
   (0.1470588,18.7405014) (0.1617647,20.5648896) (0.1764706,22.3750695) (0.1911765,24.1697457) (0.2058824,25.9476244)
   (0.2205882,27.7074150) (0.2352941,29.4478319) (0.2500000,31.1675960) (0.2647059,32.8654369) (0.2794118,34.5400958)
   (0.2941176,36.1903276) (0.3088235,37.8149045) (0.3235294,39.4126189) (0.3382353,40.9822874) (0.3529412,42.5227544)
   (0.3676471,44.0328964) (0.3823529,45.5116263) (0.3970588,46.9578979) (0.4117647,48.3707106) (0.4264706,49.7491142)
   (0.4411765,51.0922138) (0.4558824,52.3991746) (0.4705882,53.6692268) (0.4852941,54.9016700) (0.5000000,56.0958784)
   (0.5147059,57.2513042) (0.5294118,58.3674823) (0.5441176,59.4440334) (0.5588235,60.4806675) (0.5735294,61.4771864)
   (0.5882353,62.4334859) (0.6029412,63.3495571) (0.6176471,64.2254877) (0.6323529,65.0614618) (0.6470588,65.8577595)
   (0.6617647,66.6147559) (0.6764706,67.3329188) (0.6911765,68.0128065) (0.7058824,68.6550643) (0.7205882,69.2604205)
   (0.7352941,69.8296821) (0.7500000,70.3637294) (0.7647059,70.8635108) (0.7794118,71.3300365) (0.7941176,71.7643723)
   (0.8088235,72.1676330) (0.8235294,72.5409757) (0.8382353,72.8855926) (0.8529412,73.2027047) (0.8676471,73.4935541)
   (0.8823529,73.7593981) (0.8970588,74.0015020) (0.9117647,74.2211331) (0.9264706,74.4195547) (0.9411765,74.5980203)
   (0.9558824,74.7577685) (0.9705882,74.9000179) (0.9852941,75.0259629) (1.0000000,75.1367695) (1.0147059,75.2335719)
   (1.0294118,75.3174695) (1.0441176,75.3895239) (1.0588235,75.4507572) (1.0735294,75.5021496) (1.0882353,75.5446388)
   (1.1029412,75.5791183) (1.1176471,75.6064372) (1.1323529,75.6273997) (1.1470588,75.6427651) (1.1617647,75.6532483)
   (1.1764706,75.6595200) (1.1911765,75.6622076) (1.2058824,75.6618964) (1.2205882,75.6591304) (1.2352941,75.6544135)
   (1.2500000,75.6482112) (1.2647059,75.6409521) (1.2794118,75.6330289) (1.2941176,75.6248007) (1.3088235,75.6165942)
   (1.3235294,75.6087055) (1.3382353,75.6014017) (1.3529412,75.5949228) (1.3676471,75.5894829) (1.3823529,75.5852721)
   (1.3970588,75.5824579) (1.4117647,75.5811868) (1.4264706,75.5815855) (1.4411765,75.5837627) (1.4558824,75.5878100)
   (1.4705882,75.5938033) (1.4852941,75.6018040) (1.5000000,75.6118601) (1.5294118,75.6382696) (1.5588235,75.6731857)
   (1.5882353,75.7166081) (1.6176471,75.7684074) (1.6470588,75.8283470) (1.6764706,75.8961019) (1.7058824,75.9712757)
   (1.7352941,76.0534147) (1.7647059,76.1420213) (1.7941176,76.2365649) (1.8235294,76.3364919) (1.8529412,76.4412349)
   (1.8823529,76.5502199) (1.9117647,76.6628733) (1.9411765,76.7786279) (1.9705882,76.8969276) (2.0000000,77.0172315)
   (2.0294118,77.1390178) (2.0588235,77.2617865) (2.0882353,77.3850614) (2.1176471,77.5083919) (2.1470588,77.6313544)
   (2.1764706,77.7535530) (2.2058824,77.8746196) (2.2352941,77.9942147) (2.2647059,78.1120263) (2.2941176,78.2277706)
   (2.3235294,78.3411903) (2.3529412,78.4520546) (2.3823529,78.5601581) (2.4117647,78.6653197) (2.4411765,78.7673818)
   (2.4705882,78.8662088) (2.5000000,78.9616862) (2.5294118,79.0537193) (2.5588235,79.1422322) (2.5882353,79.2271662)
   (2.6176471,79.3084790) (2.6470588,79.3861432) (2.6764706,79.4601454) (2.7058824,79.5304850) (2.7352941,79.5971728)
   (2.7647059,79.6602307) (2.7941176,79.7196897) (2.8235294,79.7755899) (2.8529412,79.8279788) (2.8823529,79.8769112)
   (2.9117647,79.9224474) (2.9411765,79.9646536) (2.9705882,80.0036001) (3.0000000,80.0393613) (3.0294118,80.0720150)
   (3.0588235,80.1016414) (3.0882353,80.1283230) (3.1176471,80.1521440) (3.1470588,80.1731897) (3.1764706,80.1915463)
   (3.2058824,80.2073003) (3.2352941,80.2205383) (3.2647059,80.2313465) (3.2941176,80.2398108) (3.3235294,80.2460161)
   (3.3529412,80.2500465) (3.3823529,80.2519847) (3.4117647,80.2519121) (3.4411765,80.2499086) (3.4705882,80.2460524)
   (3.5000000,80.2404198) (3.5294118,80.2330855) (3.5588235,80.2241221) (3.5882353,80.2136002) (3.6176471,80.2015885)
   (3.6470588,80.1881534) (3.6764706,80.1733594) (3.7058824,80.1572688) (3.7352941,80.1399418) (3.7647059,80.1214365)
   (3.7941176,80.1018089) (3.8235294,80.0811129) (3.8529412,80.0594004) (3.8823529,80.0367214) (3.9117647,80.0131235)
   (3.9411765,79.9886529) (3.9705882,79.9633535) (4.0000000,79.9372675) (4.0588235,79.8828956) (4.1176471,79.8258394)
   (4.1764706,79.7663744) (4.2352941,79.7047516) (4.2941176,79.6411985) (4.3529412,79.5759213) (4.4117647,79.5091063)
   (4.4705882,79.4409213) (4.5294118,79.3715175) (4.5882353,79.3010308) (4.6470588,79.2295829) (4.7058824,79.1572829)
   (4.7647059,79.0842281) (4.8235294,79.0105058) (4.8823529,78.9361933) (4.9411765,78.8613598) (5.0000000,78.7860667)
   (5.0588235,78.7103685) (5.1176471,78.6343136) (5.1764706,78.5579448) (5.2352941,78.4813000) (5.2941176,78.4044127)
   (5.3529412,78.3273127) (5.4117647,78.2500259) (5.4705882,78.1725755) (5.5294118,78.0949817) (5.5882353,78.0172625)
   (5.6470588,77.9394334) (5.7058824,77.8615083) (5.7647059,77.7834993) (5.8235294,77.7054171) (5.8823529,77.6272709)
   (5.9411765,77.5490690) (6.0000000,77.4708184) (6.0588235,77.3925254) (6.1176471,77.3141956) (6.1764706,77.2358336)
   (6.2352941,77.1574436) (6.2941176,77.0790294) (6.3529412,77.0005940) (6.4117647,76.9221402) (6.4705882,76.8436705)
   (6.5294118,76.7651870) (6.5882353,76.6866914) (6.6470588,76.6081854) (6.7058824,76.5296704) (6.7647059,76.4511475)
   (6.8235294,76.3726179) (6.8823529,76.2940823) (6.9411765,76.2155417) (7.0000000,76.1369967) (7.0588235,76.0584478)
   (7.1176471,75.9798957) (7.1764706,75.9013407) (7.2352941,75.8227832) (7.2941176,75.7442236) (7.3529412,75.6656622)
   (7.4117647,75.5870992) (7.4705882,75.5085348) (7.5294118,75.4299692) (7.5882353,75.3514026) (7.6470588,75.2728352)
   (7.7058824,75.1942669) (7.7647059,75.1156980) (7.8235294,75.0371286) (7.8823529,74.9585586) (7.9411765,74.8799883)
   (8.0000000,74.8014176)
  };
  \draw[rms] plot coordinates {
   (0.0000000,38.8765061) (0.0147059,38.8760485) (0.0294118,38.8746553) (0.0441176,38.8722653) (0.0588235,38.8687766)
   (0.0735294,38.8640469) (0.0882353,38.8578931) (0.1029412,38.8500923) (0.1176471,38.8403816) (0.1323529,38.8284587)
   (0.1470588,38.8139826) (0.1617647,38.7965737) (0.1764706,38.7758152) (0.1911765,38.7512536) (0.2058824,38.7224000)
   (0.2205882,38.6887314) (0.2352941,38.6496921) (0.2500000,38.6046957) (0.2647059,38.5531267) (0.2794118,38.4943435)
   (0.2941176,38.4276801) (0.3088235,38.3524498) (0.3235294,38.2679479) (0.3382353,38.1734554) (0.3529412,38.0682430)
   (0.3676471,37.9515749) (0.3823529,37.8227139) (0.3970588,37.6809256) (0.4117647,37.5254835) (0.4264706,37.3556750)
   (0.4411765,37.1708060) (0.4558824,36.9702071) (0.4705882,36.7532394) (0.4852941,36.5193000) (0.5000000,36.2678284)
   (0.5147059,35.9983117) (0.5294118,35.7102904) (0.5441176,35.4033639) (0.5588235,35.0771957) (0.5735294,34.7315174)
   (0.5882353,34.3661339) (0.6029412,33.9809264) (0.6176471,33.5758555) (0.6323529,33.1509643) (0.6470588,32.7063792)
   (0.6617647,32.2423117) (0.6764706,31.7590580) (0.6911765,31.2569988) (0.7058824,30.7365974) (0.7205882,30.1983982)
   (0.7352941,29.6430234) (0.7500000,29.0711692) (0.7647059,28.4836018) (0.7794118,27.8811527) (0.7941176,27.2647128)
   (0.8088235,26.6352272) (0.8235294,25.9936890) (0.8382353,25.3411329) (0.8529412,24.6786291) (0.8676471,24.0072768)
   (0.8823529,23.3281984) (0.8970588,22.6425332) (0.9117647,21.9514320) (0.9264706,21.2560519) (0.9411765,20.5575522)
   (0.9558824,19.8570896) (0.9705882,19.1558160) (0.9852941,18.4548755) (1.0000000,17.7554033) (1.0147059,17.0585253)
   (1.0294118,16.3653589) (1.0441176,15.6770154) (1.0588235,14.9946033) (1.0735294,14.3192339) (1.0882353,13.6520288)
   (1.1029412,12.9941292) (1.1176471,12.3467089) (1.1323529,11.7109893) (1.1470588,11.0882596) (1.1617647,10.4799004)
   (1.1764706,9.8874135) (1.1911765,9.3124574) (1.2058824,8.7568897) (1.2205882,8.2228163) (1.2352941,7.7126468)
   (1.2500000,7.2291523) (1.2647059,6.7755190) (1.2794118,6.3553853) (1.2941176,5.9728398) (1.3088235,5.6323500)
   (1.3235294,5.3385827) (1.3382353,5.0960808) (1.3529412,4.9087902) (1.3676471,4.7794864) (1.3823529,4.7092249)
   (1.3970588,4.6969858) (1.4117647,4.7396536) (1.4264706,4.8323559) (1.4411765,4.9690504) (1.4558824,5.1431817)
   (1.4705882,5.3482454) (1.4852941,5.5781828) (1.5000000,5.8275958) (1.5294118,6.3669276) (1.5588235,6.9372039)
   (1.5882353,7.5185049) (1.6176471,8.0974353) (1.6470588,8.6650324) (1.6764706,9.2153040) (1.7058824,9.7442565)
   (1.7352941,10.2492581) (1.7647059,10.7286209) (1.7941176,11.1813223) (1.8235294,11.6068164) (1.8529412,12.0049051)
   (1.8823529,12.3756470) (1.9117647,12.7192925) (1.9411765,13.0362366) (1.9705882,13.3269839) (2.0000000,13.5921227)
   (2.0294118,13.8323039) (2.0588235,14.0482267) (2.0882353,14.2406251) (2.1176471,14.4102590) (2.1470588,14.5579060)
   (2.1764706,14.6843553) (2.2058824,14.7904022) (2.2352941,14.8768440) (2.2647059,14.9444767) (2.2941176,14.9940915)
   (2.3235294,15.0264731) (2.3529412,15.0423967) (2.3823529,15.0426272) (2.4117647,15.0279171) (2.4411765,14.9990053)
   (2.4705882,14.9566164) (2.5000000,14.9014596) (2.5294118,14.8342277) (2.5588235,14.7555971) (2.5882353,14.6662267)
   (2.6176471,14.5667579) (2.6470588,14.4578138) (2.6764706,14.3399998) (2.7058824,14.2139024) (2.7352941,14.0800900)
   (2.7647059,13.9391121) (2.7941176,13.7915000) (2.8235294,13.6377663) (2.8529412,13.4784052) (2.8823529,13.3138927)
   (2.9117647,13.1446868) (2.9411765,12.9712273) (2.9705882,12.7939367) (3.0000000,12.6132198) (3.0294118,12.4294645)
   (3.0588235,12.2430417) (3.0882353,12.0543059) (3.1176471,11.8635952) (3.1470588,11.6712323) (3.1764706,11.4775240)
   (3.2058824,11.2827622) (3.2352941,11.0872243) (3.2647059,10.8911730) (3.2941176,10.6948574) (3.3235294,10.4985128)
   (3.3529412,10.3023617) (3.3823529,10.1066137) (3.4117647,9.9114660) (3.4411765,9.7171042) (3.4705882,9.5237021)
   (3.5000000,9.3314226) (3.5294118,9.1404179) (3.5588235,8.9508298) (3.5882353,8.7627902) (3.6176471,8.5764216)
   (3.6470588,8.3918371) (3.6764706,8.2091413) (3.7058824,8.0284302) (3.7352941,7.8497919) (3.7647059,7.6733066)
   (3.7941176,7.4990472) (3.8235294,7.3270796) (3.8529412,7.1574631) (3.8823529,6.9902505) (3.9117647,6.8254883)
   (3.9411765,6.6632177) (3.9705882,6.5034739) (4.0000000,6.3462874) (4.0588235,6.0396821) (4.1176471,5.7435498)
   (4.1764706,5.4579711) (4.2352941,5.1829678) (4.2941176,4.9185089) (4.3529412,4.6645174) (4.4117647,4.4208763)
   (4.4705882,4.1874338) (4.5294118,3.9640082) (4.5882353,3.7503928) (4.6470588,3.5463595) (4.7058824,3.3516629)
   (4.7647059,3.1660436) (4.8235294,2.9892310) (4.8823529,2.8209463) (4.9411765,2.6609048) (5.0000000,2.5088179)
   (5.0588235,2.3643953) (5.1176471,2.2273463) (5.1764706,2.0973816) (5.2352941,1.9742146) (5.2941176,1.8575620)
   (5.3529412,1.7471454) (5.4117647,1.6426915) (5.4705882,1.5439333) (5.5294118,1.4506104) (5.5882353,1.3624691)
   (5.6470588,1.2792636) (5.7058824,1.2007555) (5.7647059,1.1267143) (5.8235294,1.0569175) (5.8823529,0.9911507)
   (5.9411765,0.9292077) (6.0000000,0.8708902) (6.0588235,0.8160080) (6.1176471,0.7643789) (6.1764706,0.7158284)
   (6.2352941,0.6701897) (6.2941176,0.6273035) (6.3529412,0.5870178) (6.4117647,0.5491875) (6.4705882,0.5136749)
   (6.5294118,0.4803485) (6.5882353,0.4490835) (6.6470588,0.4197612) (6.7058824,0.3922692) (6.7647059,0.3665006)
   (6.8235294,0.3423542) (6.8823529,0.3197340) (6.9411765,0.2985494) (7.0000000,0.2787142) (7.0588235,0.2601475)
   (7.1176471,0.2427723) (7.1764706,0.2265161) (7.2352941,0.2113106) (7.2941176,0.1970911) (7.3529412,0.1837968)
   (7.4117647,0.1713701) (7.4705882,0.1597571) (7.5294118,0.1489067) (7.5882353,0.1387710) (7.6470588,0.1293049)
   (7.7058824,0.1204658) (7.7647059,0.1122139) (7.8235294,0.1045117) (7.8823529,0.0973239) (7.9411765,0.0906173)
   (8.0000000,0.0843609)
  };
  \else
  \draw[mean] plot coordinates {
   (0.0000000,-0.0000000) (0.0147059,1.8953075) (0.0294118,3.7893283) (0.0441176,5.6807753) (0.0588235,7.5683604)
   (0.0735294,9.4507950) (0.0882353,11.3267887) (0.1029412,13.1950499) (0.1176471,15.0542856) (0.1323529,16.9032013)
   (0.1470588,18.7405014) (0.1617647,20.5648896) (0.1764706,22.3750695) (0.1911765,24.1697457) (0.2058824,25.9476244)
   (0.2205882,27.7074150) (0.2352941,29.4478319) (0.2500000,31.1675960) (0.2647059,32.8654369) (0.2794118,34.5400958)
   (0.2941176,36.1903276) (0.3088235,37.8149045) (0.3235294,39.4126189) (0.3382353,40.9822874) (0.3529412,42.5227544)
   (0.3676471,44.0328964) (0.3823529,45.5116263) (0.3970588,46.9578979) (0.4117647,48.3707106) (0.4264706,49.7491142)
   (0.4411765,51.0922138) (0.4558824,52.3991746) (0.4705882,53.6692268) (0.4852941,54.9016700) (0.5000000,56.0958784)
   (0.5147059,57.2513042) (0.5294118,58.3674823) (0.5441176,59.4440334) (0.5588235,60.4806675) (0.5735294,61.4771864)
   (0.5882353,62.4334859) (0.6029412,63.3495571) (0.6176471,64.2254877) (0.6323529,65.0614618) (0.6470588,65.8577595)
   (0.6617647,66.6147559) (0.6764706,67.3329188) (0.6911765,68.0128065) (0.7058824,68.6550643) (0.7205882,69.2604205)
   (0.7352941,69.8296821) (0.7500000,70.3637294) (0.7647059,70.8635108) (0.7794118,71.3300365) (0.7941176,71.7643723)
   (0.8088235,72.1676330) (0.8235294,72.5409757) (0.8382353,72.8855926) (0.8529412,73.2027047) (0.8676471,73.4935541)
   (0.8823529,73.7593981) (0.8970588,74.0015020) (0.9117647,74.2211331) (0.9264706,74.4195547) (0.9411765,74.5980203)
   (0.9558824,74.7577685) (0.9705882,74.9000179) (0.9852941,75.0259629) (1.0000000,75.1367695) (1.0147059,75.2335719)
   (1.0294118,75.3174695) (1.0441176,75.3895239) (1.0588235,75.4507572) (1.0735294,75.5021496) (1.0882353,75.5446388)
   (1.1029412,75.5791183) (1.1176471,75.6064372) (1.1323529,75.6273997) (1.1470588,75.6427651) (1.1617647,75.6532483)
   (1.1764706,75.6595200) (1.1911765,75.6622076) (1.2058824,75.6618964) (1.2205882,75.6591304) (1.2352941,75.6544135)
   (1.2500000,75.6482112) (1.2647059,75.6409521) (1.2794118,75.6330289) (1.2941176,75.6248007) (1.3088235,75.6165942)
   (1.3235294,75.6087055) (1.3382353,75.6014017) (1.3529412,75.5949228) (1.3676471,75.5894829) (1.3823529,75.5852721)
   (1.3970588,75.5824579) (1.4117647,75.5811868) (1.4264706,75.5815855) (1.4411765,75.5837627) (1.4558824,75.5878100)
   (1.4705882,75.5938033) (1.4852941,75.6018040) (1.5000000,75.6118601) (1.5294118,75.6382696) (1.5588235,75.6731857)
   (1.5882353,75.7166081) (1.6176471,75.7684074) (1.6470588,75.8283470) (1.6764706,75.8961019) (1.7058824,75.9712757)
   (1.7352941,76.0534147) (1.7647059,76.1420213) (1.7941176,76.2365649) (1.8235294,76.3364919) (1.8529412,76.4412349)
   (1.8823529,76.5502199) (1.9117647,76.6628733) (1.9411765,76.7786279) (1.9705882,76.8969276) (2.0000000,77.0172315)
   (2.0294118,77.1390178) (2.0588235,77.2617865) (2.0882353,77.3850614) (2.1176471,77.5083919) (2.1470588,77.6313544)
   (2.1764706,77.7535530) (2.2058824,77.8746196) (2.2352941,77.9942147) (2.2647059,78.1120263) (2.2941176,78.2277706)
   (2.3235294,78.3411903) (2.3529412,78.4520546) (2.3823529,78.5601581) (2.4117647,78.6653197) (2.4411765,78.7673818)
   (2.4705882,78.8662088) (2.5000000,78.9616862) (2.5294118,79.0537193) (2.5588235,79.1422322) (2.5882353,79.2271662)
   (2.6176471,79.3084790) (2.6470588,79.3861432) (2.6764706,79.4601454) (2.7058824,79.5304850) (2.7352941,79.5971728)
   (2.7647059,79.6602307) (2.7941176,79.7196897) (2.8235294,79.7755899) (2.8529412,79.8279788) (2.8823529,79.8769112)
   (2.9117647,79.9224474) (2.9411765,79.9646536) (2.9705882,80.0036001) (3.0000000,80.0393613) (3.0294118,80.0720150)
   (3.0588235,80.1016414) (3.0882353,80.1283230) (3.1176471,80.1521440) (3.1470588,80.1731897) (3.1764706,80.1915463)
   (3.2058824,80.2073003) (3.2352941,80.2205383) (3.2647059,80.2313465) (3.2941176,80.2398108) (3.3235294,80.2460161)
   (3.3529412,80.2500465) (3.3823529,80.2519847) (3.4117647,80.2519121) (3.4411765,80.2499086) (3.4705882,80.2460524)
   (3.5000000,80.2404198) (3.5294118,80.2330855) (3.5588235,80.2241221) (3.5882353,80.2136002) (3.6176471,80.2015885)
   (3.6470588,80.1881534) (3.6764706,80.1733594) (3.7058824,80.1572688) (3.7352941,80.1399418) (3.7647059,80.1214365)
   (3.7941176,80.1018089) (3.8235294,80.0811129) (3.8529412,80.0594004) (3.8823529,80.0367214) (3.9117647,80.0131235)
   (3.9411765,79.9886529) (3.9705882,79.9633535) (4.0000000,79.9372675) (4.0588235,79.8828956) (4.1176471,79.8258394)
   (4.1764706,79.7663744) (4.2352941,79.7047516) (4.2941176,79.6411985) (4.3529412,79.5759213) (4.4117647,79.5091063)
   (4.4705882,79.4409213) (4.5294118,79.3715175) (4.5882353,79.3010308) (4.6470588,79.2295829) (4.7058824,79.1572829)
   (4.7647059,79.0842281) (4.8235294,79.0105058) (4.8823529,78.9361933) (4.9411765,78.8613598) (5.0000000,78.7860667)
   (5.0588235,78.7103685) (5.1176471,78.6343136) (5.1764706,78.5579448) (5.2352941,78.4813000) (5.2941176,78.4044127)
   (5.3529412,78.3273127) (5.4117647,78.2500259) (5.4705882,78.1725755) (5.5294118,78.0949817) (5.5882353,78.0172625)
   (5.6470588,77.9394334) (5.7058824,77.8615083) (5.7647059,77.7834993) (5.8235294,77.7054171) (5.8823529,77.6272709)
   (5.9411765,77.5490690) (6.0000000,77.4708184) (6.0588235,77.3925254) (6.1176471,77.3141956) (6.1764706,77.2358336)
   (6.2352941,77.1574436) (6.2941176,77.0790294) (6.3529412,77.0005940) (6.4117647,76.9221402) (6.4705882,76.8436705)
   (6.5294118,76.7651870) (6.5882353,76.6866914) (6.6470588,76.6081854) (6.7058824,76.5296704) (6.7647059,76.4511475)
   (6.8235294,76.3726179) (6.8823529,76.2940823) (6.9411765,76.2155417) (7.0000000,76.1369967) (7.0588235,76.0584478)
   (7.1176471,75.9798957) (7.1764706,75.9013407) (7.2352941,75.8227832) (7.2941176,75.7442236) (7.3529412,75.6656622)
   (7.4117647,75.5870992) (7.4705882,75.5085348) (7.5294118,75.4299692) (7.5882353,75.3514026) (7.6470588,75.2728352)
   (7.7058824,75.1942669) (7.7647059,75.1156980) (7.8235294,75.0371286) (7.8823529,74.9585586) (7.9411765,74.8799883)
   (8.0000000,74.8014176) (8.1176471,74.6442752) (8.2352941,74.4871320) (8.3529412,74.3299881) (8.4705882,74.1728436)
   (8.5882353,74.0156988) (8.7058824,73.8585537) (8.8235294,73.7014084) (8.9411765,73.5442630) (9.0588235,73.3871174)
   (9.1764706,73.2299718) (9.2941176,73.0728261) (9.4117647,72.9156803) (9.5294118,72.7585346) (9.6470588,72.6013888)
   (9.7647059,72.4442429) (9.8823529,72.2870971) (10.0000000,72.1299513) (10.1176471,71.9728054) (10.2352941,71.8156596)
   (10.3529412,71.6585137) (10.4705882,71.5013679) (10.5882353,71.3442220) (10.7058824,71.1870762) (10.8235294,71.0299303)
   (10.9411765,70.8727844) (11.0588235,70.7156386) (11.1764706,70.5584927) (11.2941176,70.4013468) (11.4117647,70.2442010)
   (11.5294118,70.0870551) (11.6470588,69.9299093) (11.7647059,69.7727634) (11.8823529,69.6156175) (12.0000000,69.4584717)
   (12.1176471,69.3013258) (12.2352941,69.1441799) (12.3529412,68.9870341) (12.4705882,68.8298882) (12.5882353,68.6727423)
   (12.7058824,68.5155965) (12.8235294,68.3584506) (12.9411765,68.2013048) (13.0588235,68.0441589) (13.1764706,67.8870130)
   (13.2941176,67.7298672) (13.4117647,67.5727213) (13.5294118,67.4155754) (13.6470588,67.2584296) (13.7647059,67.1012837)
   (13.8823529,66.9441378) (14.0000000,66.7869920) (14.1176471,66.6298461) (14.2352941,66.4727003) (14.3529412,66.3155544)
   (14.4705882,66.1584085) (14.5882353,66.0012627) (14.7058824,65.8441168) (14.8235294,65.6869709) (14.9411765,65.5298251)
   (15.0588235,65.3726792) (15.1764706,65.2155333) (15.2941176,65.0583875) (15.4117647,64.9012416) (15.5294118,64.7440958)
   (15.6470588,64.5869499) (15.7647059,64.4298040) (15.8823529,64.2726582) (16.0000000,64.1155123) (16.1176471,63.9583664)
   (16.2352941,63.8012206) (16.3529412,63.6440747) (16.4705882,63.4869289) (16.5882353,63.3297830) (16.7058824,63.1726371)
   (16.8235294,63.0154913) (16.9411765,62.8583454) (17.0588235,62.7011995) (17.1764706,62.5440537) (17.2941176,62.3869078)
   (17.4117647,62.2297619) (17.5294118,62.0726161) (17.6470588,61.9154702) (17.7647059,61.7583244) (17.8823529,61.6011785)
   (18.0000000,61.4440326) (18.1176471,61.2868868) (18.2352941,61.1297409) (18.3529412,60.9725950) (18.4705882,60.8154492)
   (18.5882353,60.6583033) (18.7058824,60.5011574) (18.8235294,60.3440116) (18.9411765,60.1868657) (19.0588235,60.0297199)
   (19.1764706,59.8725740) (19.2941176,59.7154281) (19.4117647,59.5582823) (19.5294118,59.4011364) (19.6470588,59.2439905)
   (19.7647059,59.0868447) (19.8823529,58.9296988) (20.0000000,58.7725529) (20.1176471,58.6154071) (20.2352941,58.4582612)
   (20.3529412,58.3011154) (20.4705882,58.1439695) (20.5882353,57.9868236) (20.7058824,57.8296778) (20.8235294,57.6725319)
   (20.9411765,57.5153860) (21.0588235,57.3582402) (21.1764706,57.2010943) (21.2941176,57.0439484) (21.4117647,56.8868026)
   (21.5294118,56.7296567) (21.6470588,56.5725109) (21.7647059,56.4153650) (21.8823529,56.2582191) (22.0000000,56.1010733)
   (22.1176471,55.9439274) (22.2352941,55.7867815) (22.3529412,55.6296357) (22.4705882,55.4724898) (22.5882353,55.3153439)
   (22.7058824,55.1581981) (22.8235294,55.0010522) (22.9411765,54.8439064) (23.0588235,54.6867605) (23.1764706,54.5296146)
   (23.2941176,54.3724688) (23.4117647,54.2153229) (23.5294118,54.0581770) (23.6470588,53.9010312) (23.7647059,53.7438853)
   (23.8823529,53.5867395) (24.0000000,53.4295936) (24.1176471,53.2724477) (24.2352941,53.1153019) (24.3529412,52.9581560)
   (24.4705882,52.8010101) (24.5882353,52.6438643) (24.7058824,52.4867184) (24.8235294,52.3295725) (24.9411765,52.1724267)
   (25.0588235,52.0152808) (25.1764706,51.8581350) (25.2941176,51.7009891) (25.4117647,51.5438432) (25.5294118,51.3866974)
   (25.6470588,51.2295515) (25.7647059,51.0724056) (25.8823529,50.9152598) (26.0000000,50.7581139) (64.0000000,0.0000000)
  };
  \draw[rms] plot coordinates {
   (0.0000000,38.8765061) (0.0147059,38.8760485) (0.0294118,38.8746553) (0.0441176,38.8722653) (0.0588235,38.8687766)
   (0.0735294,38.8640469) (0.0882353,38.8578931) (0.1029412,38.8500923) (0.1176471,38.8403816) (0.1323529,38.8284587)
   (0.1470588,38.8139826) (0.1617647,38.7965737) (0.1764706,38.7758152) (0.1911765,38.7512536) (0.2058824,38.7224000)
   (0.2205882,38.6887314) (0.2352941,38.6496921) (0.2500000,38.6046957) (0.2647059,38.5531267) (0.2794118,38.4943435)
   (0.2941176,38.4276801) (0.3088235,38.3524498) (0.3235294,38.2679479) (0.3382353,38.1734554) (0.3529412,38.0682430)
   (0.3676471,37.9515749) (0.3823529,37.8227139) (0.3970588,37.6809256) (0.4117647,37.5254835) (0.4264706,37.3556750)
   (0.4411765,37.1708060) (0.4558824,36.9702071) (0.4705882,36.7532394) (0.4852941,36.5193000) (0.5000000,36.2678284)
   (0.5147059,35.9983117) (0.5294118,35.7102904) (0.5441176,35.4033639) (0.5588235,35.0771957) (0.5735294,34.7315174)
   (0.5882353,34.3661339) (0.6029412,33.9809264) (0.6176471,33.5758555) (0.6323529,33.1509643) (0.6470588,32.7063792)
   (0.6617647,32.2423117) (0.6764706,31.7590580) (0.6911765,31.2569988) (0.7058824,30.7365974) (0.7205882,30.1983982)
   (0.7352941,29.6430234) (0.7500000,29.0711692) (0.7647059,28.4836018) (0.7794118,27.8811527) (0.7941176,27.2647128)
   (0.8088235,26.6352272) (0.8235294,25.9936890) (0.8382353,25.3411329) (0.8529412,24.6786291) (0.8676471,24.0072768)
   (0.8823529,23.3281984) (0.8970588,22.6425332) (0.9117647,21.9514320) (0.9264706,21.2560519) (0.9411765,20.5575522)
   (0.9558824,19.8570896) (0.9705882,19.1558160) (0.9852941,18.4548755) (1.0000000,17.7554033) (1.0147059,17.0585253)
   (1.0294118,16.3653589) (1.0441176,15.6770154) (1.0588235,14.9946033) (1.0735294,14.3192339) (1.0882353,13.6520288)
   (1.1029412,12.9941292) (1.1176471,12.3467089) (1.1323529,11.7109893) (1.1470588,11.0882596) (1.1617647,10.4799004)
   (1.1764706,9.8874135) (1.1911765,9.3124574) (1.2058824,8.7568897) (1.2205882,8.2228163) (1.2352941,7.7126468)
   (1.2500000,7.2291523) (1.2647059,6.7755190) (1.2794118,6.3553853) (1.2941176,5.9728398) (1.3088235,5.6323500)
   (1.3235294,5.3385827) (1.3382353,5.0960808) (1.3529412,4.9087902) (1.3676471,4.7794864) (1.3823529,4.7092249)
   (1.3970588,4.6969858) (1.4117647,4.7396536) (1.4264706,4.8323559) (1.4411765,4.9690504) (1.4558824,5.1431817)
   (1.4705882,5.3482454) (1.4852941,5.5781828) (1.5000000,5.8275958) (1.5294118,6.3669276) (1.5588235,6.9372039)
   (1.5882353,7.5185049) (1.6176471,8.0974353) (1.6470588,8.6650324) (1.6764706,9.2153040) (1.7058824,9.7442565)
   (1.7352941,10.2492581) (1.7647059,10.7286209) (1.7941176,11.1813223) (1.8235294,11.6068164) (1.8529412,12.0049051)
   (1.8823529,12.3756470) (1.9117647,12.7192925) (1.9411765,13.0362366) (1.9705882,13.3269839) (2.0000000,13.5921227)
   (2.0294118,13.8323039) (2.0588235,14.0482267) (2.0882353,14.2406251) (2.1176471,14.4102590) (2.1470588,14.5579060)
   (2.1764706,14.6843553) (2.2058824,14.7904022) (2.2352941,14.8768440) (2.2647059,14.9444767) (2.2941176,14.9940915)
   (2.3235294,15.0264731) (2.3529412,15.0423967) (2.3823529,15.0426272) (2.4117647,15.0279171) (2.4411765,14.9990053)
   (2.4705882,14.9566164) (2.5000000,14.9014596) (2.5294118,14.8342277) (2.5588235,14.7555971) (2.5882353,14.6662267)
   (2.6176471,14.5667579) (2.6470588,14.4578138) (2.6764706,14.3399998) (2.7058824,14.2139024) (2.7352941,14.0800900)
   (2.7647059,13.9391121) (2.7941176,13.7915000) (2.8235294,13.6377663) (2.8529412,13.4784052) (2.8823529,13.3138927)
   (2.9117647,13.1446868) (2.9411765,12.9712273) (2.9705882,12.7939367) (3.0000000,12.6132198) (3.0294118,12.4294645)
   (3.0588235,12.2430417) (3.0882353,12.0543059) (3.1176471,11.8635952) (3.1470588,11.6712323) (3.1764706,11.4775240)
   (3.2058824,11.2827622) (3.2352941,11.0872243) (3.2647059,10.8911730) (3.2941176,10.6948574) (3.3235294,10.4985128)
   (3.3529412,10.3023617) (3.3823529,10.1066137) (3.4117647,9.9114660) (3.4411765,9.7171042) (3.4705882,9.5237021)
   (3.5000000,9.3314226) (3.5294118,9.1404179) (3.5588235,8.9508298) (3.5882353,8.7627902) (3.6176471,8.5764216)
   (3.6470588,8.3918371) (3.6764706,8.2091413) (3.7058824,8.0284302) (3.7352941,7.8497919) (3.7647059,7.6733066)
   (3.7941176,7.4990472) (3.8235294,7.3270796) (3.8529412,7.1574631) (3.8823529,6.9902505) (3.9117647,6.8254883)
   (3.9411765,6.6632177) (3.9705882,6.5034739) (4.0000000,6.3462874) (4.0588235,6.0396821) (4.1176471,5.7435498)
   (4.1764706,5.4579711) (4.2352941,5.1829678) (4.2941176,4.9185089) (4.3529412,4.6645174) (4.4117647,4.4208763)
   (4.4705882,4.1874338) (4.5294118,3.9640082) (4.5882353,3.7503928) (4.6470588,3.5463595) (4.7058824,3.3516629)
   (4.7647059,3.1660436) (4.8235294,2.9892310) (4.8823529,2.8209463) (4.9411765,2.6609048) (5.0000000,2.5088179)
   (5.0588235,2.3643953) (5.1176471,2.2273463) (5.1764706,2.0973816) (5.2352941,1.9742146) (5.2941176,1.8575620)
   (5.3529412,1.7471454) (5.4117647,1.6426915) (5.4705882,1.5439333) (5.5294118,1.4506104) (5.5882353,1.3624691)
   (5.6470588,1.2792636) (5.7058824,1.2007555) (5.7647059,1.1267143) (5.8235294,1.0569175) (5.8823529,0.9911507)
   (5.9411765,0.9292077) (6.0000000,0.8708902) (6.0588235,0.8160080) (6.1176471,0.7643789) (6.1764706,0.7158284)
   (6.2352941,0.6701897) (6.2941176,0.6273035) (6.3529412,0.5870178) (6.4117647,0.5491875) (6.4705882,0.5136749)
   (6.5294118,0.4803485) (6.5882353,0.4490835) (6.6470588,0.4197612) (6.7058824,0.3922692) (6.7647059,0.3665006)
   (6.8235294,0.3423542) (6.8823529,0.3197340) (6.9411765,0.2985494) (7.0000000,0.2787142) (7.0588235,0.2601475)
   (7.1176471,0.2427723) (7.1764706,0.2265161) (7.2352941,0.2113106) (7.2941176,0.1970911) (7.3529412,0.1837968)
   (7.4117647,0.1713701) (7.4705882,0.1597571) (7.5294118,0.1489067) (7.5882353,0.1387710) (7.6470588,0.1293049)
   (7.7058824,0.1204658) (7.7647059,0.1122139) (7.8235294,0.1045117) (7.8823529,0.0973239) (7.9411765,0.0906173)
   (8.0000000,0.0843609) (8.1176471,0.0730838) (8.2352941,0.0632801) (8.3529412,0.0547629) (8.4705882,0.0473682)
   (8.5882353,0.0409519) (8.7058824,0.0353880) (8.8235294,0.0305659) (8.9411765,0.0263892) (9.0588235,0.0227733)
   (9.1764706,0.0196447) (9.2941176,0.0169389) (9.4117647,0.0146000) (9.5294118,0.0125793) (9.6470588,0.0108341)
   (9.7647059,0.0093277) (9.8823529,0.0080278) (10.0000000,0.0069068) (10.1176471,0.0059402) (10.2352941,0.0051073)
   (10.3529412,0.0043897) (10.4705882,0.0037718) (10.5882353,0.0032399) (10.7058824,0.0027822) (10.8235294,0.0023884)
   (10.9411765,0.0020498) (11.0588235,0.0017587) (11.1764706,0.0015085) (11.2941176,0.0012936) (11.4117647,0.0011090)
   (11.5294118,0.0009506) (11.6470588,0.0008145) (11.7647059,0.0006978) (11.8823529,0.0005976) (12.0000000,0.0005117)
   (12.1176471,0.0004381) (12.2352941,0.0003750) (12.3529412,0.0003209) (12.4705882,0.0002745) (12.5882353,0.0002348)
   (12.7058824,0.0002008) (12.8235294,0.0001717) (12.9411765,0.0001468) (13.0588235,0.0001254) (13.1764706,0.0001072)
   (13.2941176,0.0000916) (13.4117647,0.0000782) (13.5294118,0.0000668) (13.6470588,0.0000571) (13.7647059,0.0000487)
   (13.8823529,0.0000416) (14.0000000,0.0000355) (14.1176471,0.0000303) (14.2352941,0.0000258) (14.3529412,0.0000220)
   (14.4705882,0.0000188) (14.5882353,0.0000160) (14.7058824,0.0000137) (14.8235294,0.0000117) (14.9411765,0.0000099)
   (15.0588235,0.0000085) (15.1764706,0.0000072) (15.2941176,0.0000061) (15.4117647,0.0000052) (15.5294118,0.0000045)
   (15.6470588,0.0000038) (15.7647059,0.0000032) (15.8823529,0.0000028) (16.0000000,0.0000023) (16.1176471,0.0000020)
   (16.2352941,0.0000017) (16.3529412,0.0000014) (16.4705882,0.0000012) (16.5882353,0.0000010) (16.7058824,0.0000009)
   (16.8235294,0.0000008) (16.9411765,0.0000006) (17.0588235,0.0000005) (17.1764706,0.0000005) (17.2941176,0.0000004)
   (17.4117647,0.0000003) (17.5294118,0.0000003) (17.6470588,0.0000002) (17.7647059,0.0000002) (17.8823529,0.0000002)
   (18.0000000,0.0000001) (18.1176471,0.0000001) (18.2352941,0.0000001) (18.3529412,0.0000001) (18.4705882,0.0000001)
   (18.5882353,0.0000001) (18.7058824,0.0000001) (18.8235294,0.0000000) (18.9411765,0.0000000) (19.0588235,0.0000000)
   (19.1764706,0.0000000) (19.2941176,0.0000000) (19.4117647,0.0000000) (19.5294118,0.0000000) (19.6470588,0.0000000)
   (19.7647059,0.0000000) (19.8823529,0.0000000) (20.0000000,0.0000000) (20.1176471,0.0000000) (20.2352941,0.0000000)
   (20.3529412,0.0000000) (20.4705882,0.0000000) (20.5882353,0.0000000) (20.7058824,0.0000000) (20.8235294,0.0000000)
   (20.9411765,0.0000000) (21.0588235,0.0000000) (21.1764706,0.0000000) (21.2941176,0.0000000) (21.4117647,0.0000000)
   (21.5294118,0.0000000) (21.6470588,0.0000000) (21.7647059,0.0000000) (21.8823529,0.0000000) (22.0000000,0.0000000)
   (22.1176471,0.0000000) (22.2352941,0.0000000) (22.3529412,0.0000000) (22.4705882,0.0000000) (22.5882353,0.0000000)
   (22.7058824,0.0000000) (22.8235294,0.0000000) (22.9411765,0.0000000) (23.0588235,0.0000000) (23.1764706,0.0000000)
   (23.2941176,0.0000000) (23.4117647,0.0000000) (23.5294118,0.0000000) (23.6470588,0.0000000) (23.7647059,0.0000000)
   (23.8823529,0.0000000) (24.0000000,0.0000000) (24.1176471,0.0000000) (24.2352941,0.0000000) (24.3529412,0.0000000)
   (24.4705882,0.0000000) (24.5882353,0.0000000) (24.7058824,0.0000000) (24.8235294,0.0000000) (24.9411765,0.0000000)
   (25.0588235,0.0000000) (25.1764706,0.0000000) (25.2941176,0.0000000) (25.4117647,0.0000000) (25.5294118,0.0000000)
   (25.6470588,0.0000000) (25.7647059,0.0000000) (25.8823529,0.0000000) (26.0000000,0.0000000) (64.0000000,0.0000000)
  };
  \fi
  \node[anchor=north] at ({.5*\capY},-11) {Distance from midplane, $Y$};
  \ifnum\capY=8
    \node[text=lag,anchor=west] at (3.5,70) {Mean deficit};
    \node[text=fluct,anchor=west] at (3.0,28) {Fluctuation};
    \draw[fluct,thin] (3.35,24.5)--(2.62,15.8);
  \else
    \node[text=lag,anchor=south west] at (26,54) {$C(1-Y/H)$};
    \draw[lag,thin] (30,54)--(29,47.8);
  \fi
 \end{scope}
}
\end{tikzpicture}
\caption{Numerical illustration for the comparison field~$V_*=(SY+d_*)\ex+f_*$ at~$H=64$. The solid curve gives the mean axial deficit~$-d_*(Y)-CY/H$ relative to the laminar flow with the same wall speeds. The dashed curve gives~$\av{|f_*|^2}^{1/2}$. The shaded region on the right is enlarged on the left. Beyond~$Y=26$ the fluctuation of this field vanishes and the deficit is exactly linear. The height is illustrative.}\label{c:fig:comparison}
\end{figure}

Since the average of~$|\UC|^2$ over~$\DD$ is~$1/3$, by~\eqref{c:scale}, the symmetry
of~$V$ and~$\av f=0$, we have
\begin{equation*}
 \frac RH A_R=\left(\frac3H\halfint\big(g^2+\av{|f|^2}\big)\dd Y\right)^{1/2}.
\end{equation*}
Note that in this norm the linear function in~\eqref{c:triangle} has norm~$C+H(T-S)$,
since~$\int_0^H(1-Y/H)^2\dd Y=H/3$. On~$[0,26]$ the integral of~$g^2+\av{|f|^2}$ is
bounded uniformly in~$H,a,b$ by~\eqref{c:cellV} and the vanishing of the mean of~$h$
at~$0$. Thus the error on this interval is~$O(H^{-1/2})$ in the above norm. On~$[26,H]$
we use~\eqref{c:tail} to estimate both the integral of~$\av{|f|^2}$ and the last term
in~\eqref{c:triangle}. By the reverse triangle inequality, we obtain
\begin{equation}\label{c:comparison}
 \left|\frac RH A_R-\big(C+H(T-S)\big)\right|
 \le\sqrt3\,10^{-12}+O(H^{-1/2})\,.
\end{equation}
By~\eqref{c:height}, $H/\sqrt R\to1/\sqrt{165}$ as~$R\to\infty$.
Combining~\eqref{c:delta}, \eqref{c:drag} and~\eqref{c:comparison}, and recalling
that~$85.48<C<85.49$, we obtain~\eqref{estC}. This proves Theorem~\ref{Couette} assuming Proposition~\ref{c:cell}.

\FloatBarrier
\subsection{Energy transfer from the streaks to the wave}\label{c:sec:transfer}

We now prove the two inequalities concerning Waleffe's self-sustaining process in
Section~\ref{sec:equilibria}. We first derive two identities which hold for any solution
as in Theorem~\ref{Couette}. Recall the decomposition~\eqref{c:decomp} in~$\DD$.
Denoting by a bar the average in~$x$, we have~$\overline{U_R}=(M+s)\ex+\mathbf r$. Note
that~$s$, $\mathbf r$ and~$\mathbf w$ all vanish on the plates.

We denote by~$\cP_0$ and~$\cP_{\wav}$ the work done by the mean shear on
the streak and on the wave,
respectively, and by~$\cT$ the work done by the streak on the wave, i.e.,
\begin{equation}\label{c:work}
 \cP_0=-[M' s r_2],\qquad
 \cP_{\wav}=-[M'w_1w_2],\qquad
 \cT=-[w_1\,\mathbf w\cdot\nabla s]\,.
\end{equation}
Then in addition to~\eqref{c:roll-work}, we have
\begin{equation}\label{c:wave-work}
 \nu\big[|\nabla s|^2\big]=\cP_0-\cT\,,\qquad
 \nu\big[|\nabla\mathbf w|^2+|\nabla\mathbf r|^2\big]=\cP_{\wav}+\cT\,.
\end{equation}
Indeed, taking the average in~$x$ of the convection term in~\eqref{NS}, we obtain
\begin{equation*}
 \mathbf r\cdot\nabla\overline{U_R}
       +\nabla\cdot\overline{\mathbf w\otimes\mathbf w}\,.
\end{equation*}
Multiplying the first component of the averaged equation by~$s$ and integrating by
parts, we obtain the first equality in~\eqref{c:wave-work}. Here the integral
of~$s\,\mathbf r\cdot\nabla s$ vanishes, and the contributions from the transport of~$M$
and the Reynolds stresses of the wave are~$\cP_0$ and~$-\cT$, respectively. Subtracting
the averaged equation from~\eqref{NS} and taking the inner product with~$\mathbf w$, we
have
\begin{equation*}
 \nu\big[|\nabla\mathbf w|^2\big]
 =-[(\mathbf w\otimes\mathbf w):\nabla\overline{U_R}]
 =\cP_{\wav}+\cT-\nu\big[|\nabla\mathbf r|^2\big]\,,
\end{equation*}
where the last equality follows from~\eqref{c:roll-work} and~\eqref{c:work}.

Since the plates do no work on the rolls, if~$\mathbf w=0$, by~\eqref{c:roll-work} we
have~$\mathbf r=0$ and hence~$s=0$ by~\eqref{c:wave-work}. In this case the solution is
the Couette flow. For a nontrivial solution the second equality in~\eqref{c:wave-work}
determines the sum of the work done on the wave by the mean shear and by the streak. To
determine the sign of each term we will use the approximation in
Proposition~\ref{c:cell}. More precisely, for our solutions we will show that
\begin{equation}\label{c:production-sign}
 \cP_{\wav}<0,\qquad
 \cP_0>\nu\big[|\nabla s|^2\big],\qquad
 \cT>\nu\big[|\nabla\mathbf w|^2+|\nabla\mathbf r|^2\big]>0\,.
\end{equation}
It is also of interest to compare the contributions of the rolls and the wave to the
production of energy of~$U_R-\UC$. In this case the shear has slope one. Taking the
inner product of the equation for~$U_R-\UC$ with~$U_R-\UC$, we see that the transport
by~$U_R$ has zero integral and the production is~$-[(U_R-\UC)_1(U_R)_2]$. By
orthogonality and~\eqref{AB}, we obtain the first equality below. We will also prove the
second estimate for the solutions constructed above.
\begin{equation}\label{c:lamwork}
 -[s r_2]-[w_1w_2]=\frac{B_R}{R}\,,\qquad
 0.0301<\frac{[w_1w_2]}{B_R/R}<0.0302\,.
\end{equation}
In particular, with respect to the laminar shear, the wave returns slightly more than
three per cent of the total production. To prove both~\eqref{c:production-sign}
and~\eqref{c:lamwork}, we calculate the stresses in the enlarged channel. For a
fluctuation~$f$ and a function~$A=A(Y)$, we denote
\begin{align*}
 I_0(f,A)&=-\halfint A\av{\overline{f_1}\,\overline{f_2}}\dd Y\,,\\
 I_{\wav}(f,A)&=-\halfint A\av{(f_1-\overline{f_1})(f_2-\overline{f_2})}\dd Y\,.
\end{align*}
Taking~$A=1$ and~$A=S+d_*'$, respectively, by the integrations in rational arithmetic in
Appendix~\ref{c:sec:coordinates} we have
\begin{equation}\label{c:worktable}
\begin{array}{c|rr}
 &j=0&j=\wav\\ \hline
 I_j(f_*,1)&(88.065,88.066)&(-2.578,-2.577)\\
 I_j(f_*,S+d_*')&(6617,6618)&(-118,-117)
\end{array}
\end{equation}
Here and below the~$L^2$ norms in the enlarged channel are taken with respect to the
horizontal average and integration over~$(0,H)$. The same calculation
gives~$\norm{f_*}_2<40$. Moreover, by Appendix~\ref{c:sec:strain} we
have~$\norm{S+d_*'}_\infty<1200$ and~$\sup_Y\av{|f_*|^2}^{1/2}<1001$.

We next estimate the error in replacing the velocity in~\eqref{c:cellV} by the
approximate solution in these integrals. Let~$\tilde h=h-\av h$. In the notation of
Section~\ref{c:sec:compare} we have~$f=D(f_*+\tilde h)$ and~$d=d_*+(a_0/a)\av{h_1}$.
Since~$D$ multiplies the first component by~$a_0/a$ and leaves the second component
unchanged, by symmetry and~\eqref{c:scale} we obtain
\begin{align*}
 -[s r_2]&=\frac{Ha_0}{R^2a}I_0(f_*+\tilde h,1),&
 -[w_1w_2]&=\frac{Ha_0}{R^2a}I_{\wav}(f_*+\tilde h,1)\,,\\
 \cP_j&=\frac{H^3a_0}{R^3a}I_j(f_*+\tilde h,S+d')&& (j=0,\wav)\,.
\end{align*}

Let~$r=10^{-6}$. By the horizontal Poincar\'e inequality, \eqref{c:cellV}
and~$\norm{D^2}\le1.1$, we have
\begin{equation*}
 \norm{\tilde h}_2\le r/a_0,\qquad
 \sup_Y\av{|\tilde h|^2}^{1/2}\le r/\sqrt{a_0},\qquad
 \norm{d'-d_*'}_2\le\sqrt{1.1}\,r\,.
\end{equation*}
For the second inequality we integrated the derivative of~$\av{|\tilde h|^2}$ from the
wall and used~$2ab\le a_0a^2+b^2/a_0$. Since both the average in~$x$ and the projection
onto functions with zero average in~$x$ are orthogonal projections on each horizontal
plane, expanding the differences and using the Cauchy--Schwarz inequality we obtain, for~$j=0,\wav$,
\begin{align*}
 |I_j(f_*+\tilde h,1)-I_j(f_*,1)|
 &\le(80+r/a_0)r/a_0<0.00011\,,\\
 |I_j(f_*+\tilde h,S+d')-I_j(f_*,S+d_*')|
 &\le1200\cdot0.00011\\
 &\quad+\sqrt{1.1}\,r\cdot1002(40+r/a_0)<0.18\,.
\end{align*}
Here, in the term involving~$d'-d_*'$, we used the uniform bound~$1002$ for the
horizontal root mean square of one of the two velocity factors and the bound~$40+r/a_0$
for the~$L^2$ norm of the other. In particular, these estimates are independent of~$H$.

By the first identity in~\eqref{c:lamwork} the factor~$Ha_0/(R^2a)$ cancels in the
quotient. Thus by the first row of~\eqref{c:worktable} and the above estimates, we have
\begin{equation*}
 0.0301<\frac{2.57689}{85.48922}
 <\frac{[w_1w_2]}{B_R/R}
 <\frac{2.57811}{85.48378}<0.0302\,.
\end{equation*}
Similarly, it follows from the second row that~$\cP_{\wav}<0$ and~$\cP_0>0$. In
particular, neither the streak nor the rolls vanish identically. By~\eqref{c:wave-work},
we obtain~\eqref{c:production-sign}. This also shows, in view of~\eqref{c:roll-work},
that the wave gains energy from the streak and does strictly positive work on the rolls
through its Reynolds stresses.

\subsection{The equation for the perturbation}\label{c:sec:correct}

We now prove Proposition~\ref{c:cell}. One of the main difficulties in the proof is to
estimate the inverse of the linearized operator uniformly in~$H$. In fact, even if we
have such an estimate for~$(a_0,b_0)$, a direct perturbation argument for nearby wave
numbers would involve the size of the velocity~$SY\ex$ on~$[0,H]$. We will use the
transport by this shear to obtain an additional weighted estimate for the part of the
velocity depending on~$X$.

Our approximate solution is a finite Fourier sum in the horizontal variables with
coefficients which are continuous and piecewise polynomial in~$Y$. We give the
description of the coefficients and the estimate of the residual in
Section~\ref{c:sec:finite} and Appendices~\ref{c:sec:coordinates} and~\ref{c:sec:arithmetic}.

Let~$E$ be the space of real~$H^1$ vector fields~$h$ on the reference cell
satisfying~\eqref{c:symmetry}, $\nabla_0\cdot h=0$ and~$h|_{Y=\pm H}=0$, equipped with
the norm defined in Section~\ref{c:periods}. Unless otherwise specified, an integral
without limits denotes the horizontal average followed by integration from~$0$ to~$H$.
We denote by~$h_{\wav}$ the sum of the modes of~$h$ with nonzero streamwise frequency
and introduce on~$E$ a second norm
\begin{equation}\label{c:norms}
 \norm h_{\X}^2=\norm h_E^2+\int_4^H Y\av{|h_{\wav}|^2}\dd Y\,.
\end{equation}
For each fixed~$H$ the two norms are equivalent. To see the reason for the weight,
consider the convection of the fluctuation by the horizontal mean~$d(Y)\ex$ of a
perturbation. Since~$d(0)=0$, we only have~$|d(Y)|\le\sqrt Y\,\norm{d'}_2$ from the
energy estimate. On the other hand, the derivative in this term is taken in~$X$. Thus it
suffices to introduce the weight for~$h_{\wav}$.

For~$V=(SY+d_*)\ex+D(f_*+h)$ as in~\eqref{c:cellV}, the weak formulation of~\eqref{c:wide} is
\begin{equation}\label{c:weak}
 \int\big(\nabla(V-SY\ex):\nabla(Dv)
                         -(V\otimes V):\nabla(Dv)\big)=0,\quad v\in E\,,
\end{equation}
where~$(\nabla v)_{ij}=\partial_jv_i$ in the cell with wave numbers~$a,b$. Here the
integral of~$\nabla(SY\ex):\nabla(Dv)$ vanishes since the mean of~$v$ is zero
at~$Y=0,H$. We write the left hand side of~\eqref{c:weak}
as~$F_{a,b}+L_{a,b}h+\B_{a,b}(h,h)$ in~$\Edual$, where~$F_{a,b}$ is the residual
at~$h=0$, $L_{a,b}$ is the linearized operator and~$\B_{a,b}$ is symmetric and bilinear.
We will prove the following lemma.

\begin{lemma}[Uniform estimates]\label{c:uniform}
For the profile of Section~\ref{c:sec:finite}, all sufficiently large~$H$ and all~$(a,b)$ in a fixed neighbourhood of~$(a_0,b_0)$,
\begin{equation}\label{c:linear}
 \norm{F_{a,b}}_{\Edual}<5\cdot10^{-11},\qquad
 \norm{L_{a,b}h}_{\Edual}\ge10^{-4}\norm h_{\X}\quad(h\in E)\,.
\end{equation}
\end{lemma}

We postpone the proof of Lemma~\ref{c:uniform} to
Sections~\ref{c:sec:inverse}--\ref{c:sec:finite}. To apply Lemma~\ref{lem:correction},
we also need an estimate of the nonlinear term independent of~$H$.

\begin{lemma}[Convection]\label{c:product}
If~$\norm{D^2}\le1.1$, then~$\norm{\B_{a,b}(h,h)}_{\Edual}\le5\norm h_{\X}^2$ for every~$H\ge26$.
\end{lemma}

\begin{proof}
We write~$h=d\ex+f$ with~$\av f=0$. Then~$\norm h_{\X}^2=\norm{d'}_2^2+\norm f_{\X}^2$.
We first show that
\begin{equation}\label{c:product-est}
 \norm f_4^2\le
 \left(\sum_{\kappa\ne0}\frac{1}{2|\kappa|^3}\right)^{1/2}\norm f_E^2
 <2.36\norm f_E^2\quad(f\ne0)\,,
\end{equation}
where~$\kappa=(ma_0,nb_0)$, $m,n\in\mathbb Z$. Indeed, we extend~$f$ to the lower half
of the channel by symmetry and then by zero to the whole line in~$Y$.
Let~$w=(|\kappa|^2+\xi^2)^{-1}$ for~$\kappa\ne0$ and~$w=0$ for~$\kappa=0$, where~$\xi$
is the Fourier variable corresponding to~$Y$. Applying the Cauchy--Schwarz inequality to
the convolution representing the Fourier transform of~$f\otimes f$, we can bound its
modulus squared by~$(w*w)(G*G)$, where~$G=(|\kappa|^2+\xi^2)|\widehat f|^2$. By the
Cauchy--Schwarz inequality again, the first factor is bounded by
\begin{equation*}
 \norm w_2^2=\sum_{\kappa\ne0}\int_{\R}
 \frac{\dd\xi}{2\pi(|\kappa|^2+\xi^2)^2}
 =\sum_{\kappa\ne0}\frac{1}{4|\kappa|^3}\,.
\end{equation*}
By Plancherel's theorem the integral of~$G$ is~$2\norm f_E^2$, so that the integral
of~$G*G$ is~$4\norm f_E^4$. Dividing by two to restrict the integral of~$|f|^4$ to the
upper half, we obtain the first inequality in~\eqref{c:product-est}. For the second one,
separating the sum over~$n=0$ and estimating the sum over positive~$m$ for each~$n\ne0$
by the integral of~$(x^2+4n^2)^{-3/2}$ on~$(0,\infty)$, we have~$\sum_{\kappa\ne0}|\kappa|^{-3}\le a_0^{-3}(9\zeta(3)/4+\zeta(2))$.

Let~$\norm v_E=1$. Since~$(Dh)\cdot\nabla=h\cdot\nabla_0$, by integration by parts the
quadratic term in~\eqref{c:weak} is~$\int(h\cdot\nabla_0 h)\cdot D^2v$. For the term
involving only~$f$ we place the derivative on the test function and
use~\eqref{c:product-est}. For~$d\,a_0\partial_\theta f$ we integrate by parts
in~$\theta$, so that only~$f_{\wav}$ enters the integral.
Using~$|d(Y)|\le\sqrt Y\,\norm{d'}_2$, the horizontal Poincar\'e inequality for~$Y\le4$
and~\eqref{c:norms} for~$Y>4$, we obtain
\begin{equation*}
 \int|d f_{\wav}|^2\le \norm{d'}_2^2
 \left(\frac{4}{a_0^2}\norm f_E^2+\int_4^H Y\av{|f_{\wav}|^2}\dd Y\right)
 \le\frac{4}{a_0^2}\norm{d'}_2^2\norm f_{\X}^2\,.
\end{equation*}
Thus, apart from the factor~$\norm{D^2}$, this term is bounded
by~$(2/a_0)\norm{d'}_2\norm f_{\X}$. For the other mixed term~$f_2 d'\ex$, we use the
fact that every frequency of~$f_2$ has length at least~$b_0=2a_0$. Indeed, by the first
equality in~\eqref{c:symmetry}, if~$n=0$ then~$m$ must be even. Since the Fourier
coefficients vanish at~$H$, integrating the derivative of their modulus squared we have
\begin{equation*}
 |\widehat f_2(\kappa,Y)|^2\le|\kappa|^{-1}
 \halfint\big(|\partial_Y\widehat f_2|^2+|\kappa|^2|\widehat f_2|^2\big)\dd Y\,.
\end{equation*}
Since~$d'$ depends only on~$Y$, only the corresponding frequencies of~$v_1$ occur in the
integral of~$f_2d'v_1$. Their sum has~$L^2$ norm at most~$1/b_0$. Summing the above
inequalities over~$\kappa$, we obtain
\begin{equation*}
 \left|\int f_2d'v_1\right|
 \le b_0^{-1}\norm{d'}_2\sup_Y\av{|f_2|^2}^{1/2}
 \le b_0^{-3/2}\norm{d'}_2\norm f_{\X}\,.
\end{equation*}
Since the convection of the mean by itself vanishes, combining the above estimates and
using~$\norm{D^2}\le1.1$ we can bound the quadratic term by
\begin{equation*}
 1.1\big(2.36\norm f_{\X}^2+(2/a_0+b_0^{-3/2})\norm{d'}_2\norm f_{\X}\big)
 \le5\norm h_{\X}^2\,.\qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{c:cell}]
For each fixed~$H$, the Stokes form in~\eqref{c:weak} is coercive on~$E$. Since the
approximate solution is bounded and~$H^1$ is compactly embedded into~$L^2$, it follows
from~\eqref{c:weak} that the remaining terms in~$L_{a,b}$ define a compact operator
from~$E$ to~$\Edual$. Thus~$L_{a,b}$ is Fredholm of index zero. By
Lemma~\ref{c:uniform}, it is invertible and~$\norm{L_{a,b}^{-1}}_{\Edual\to\X}\le10^4$.

By Lemma~\ref{c:product} and polarization we have~$\norm{\B_{a,b}}\le5$ as a bilinear
operator from~$\X\times\X$ to~$\Edual$. We apply Lemma~\ref{lem:correction}
with~$A=L_{a,b}$, $\mathcal R=0$ and~$r=10^{-6}$. Indeed, the inequalities
in~\eqref{eq:commonball} follow from
\begin{equation*}
 10^4(5\cdot10^{-11}+5r^2)=5.5\cdot10^{-7}<r,\qquad
 10^4\cdot10r=0.1<1\,.
\end{equation*}
Therefore, there exists a solution of~\eqref{c:weak} with~$\norm h_E\le\norm h_{\X}\le r$.

To see that the solution depends on both horizontal variables, we consider the
coefficients of~$\cos\theta$ in~$(f_*)_3$ and of~$\cos\zeta$ in~$(f_*)_1$ at~$Y=0$. By
Section~\ref{c:sec:finite}, in the ordinary cosine expansion they are less than~$-10a_0$
and~$-34b_0$, respectively. By the trace estimate in the proof of Lemma~\ref{c:product},
the corresponding coefficients of~$h$ have absolute values at most~$\sqrt{2/a_0}\,r$.
Hence both coefficients of~$D(f_*+h)$ are nonzero.

Extending the solution to the lower half by the second equality in~\eqref{c:symmetry},
we obtain a solution of the full system with periodic pressure by
Section~\ref{sec:regularity}. Subtracting~$(S-C/H)Y\ex$ to reduce to homogeneous
boundary conditions, we also obtain the desired regularity from the argument there. The
proposition is proved.
\end{proof}

\subsection{A uniform estimate for the linearized equation}\label{c:sec:inverse}

We first consider the case~$(a,b)=(a_0,b_0)$. Let~$\base=SY\ex+W$ and~$L=L_{a_0,b_0}$. Then
\begin{equation}\label{c:L}
 (Lh)[v]=\int\Big(\nabla_0 h:\nabla_0 v-
 h\cdot\big(\nabla_0 v+(\nabla_0 v)^\top\big)\base\Big)\,.
\end{equation}
By integration by parts, the last two terms in~\eqref{c:L} are the inner products
of~$(\base\cdot\nabla_0)h$ and~$(h\cdot\nabla_0)\base$ with~$v$. Here and below we can
integrate over the whole channel and divide by two by symmetry. In particular, no
boundary term arises at~$Y=0$. If we take~$v=h$, the integral
involving~$(\base\cdot\nabla_0)h$ vanishes. In order to obtain the weighted estimate
in~\eqref{c:linear}, we will choose a test function for which the transport by~$SY\ex$
gives a positive term away from~$Y=0$. The error near~$Y=0$ will be estimated by
finitely many linear functionals of~$h$.

\begin{lemma}[Energy with observations]\label{c:observations}
For every~$H\ge26$ there is a linear map~$\test:E\to E$ and a fixed list of~$957$ observations~$Ph=(P_i h)_i$ supported in~$0\le Y\le10$ such that
\begin{equation}\label{c:obs}
 \norm{\test h}_E\le81\norm h_E,\qquad
 (Lh)[\test h]+|Ph|^2\ge\tfrac18\norm h_{\X}^2\,.
\end{equation}
\end{lemma}

Suppose that~$\norm h_{\X}=1$ and~$\norm{Lh}_{\Edual}$ is small. Then by~\eqref{c:obs},
$|Ph|$ has a positive lower bound. On the other hand, if we can solve the adjoint
equations~$L^\top z_i=P_i$ with sufficiently small errors, then~$P_i h$ is close
to~$(Lh)[z_i]$ for each~$i$. This will give a contradiction by the following lemma.

\begin{lemma}[Adjoint tests]\label{c:adjoint}
For the observations of Lemma~\ref{c:observations} there are solenoidal tests~$z_i$ with the prescribed symmetries, constant axial mean and zero fluctuations above~$22$, such that
\begin{equation}\label{c:adj}
 \left(\sum_i\norm{\nabla_0z_i}_2^2\right)^{1/2}<730,\qquad
 \left(\sum_i\norm{P_i-L^\top z_i}_{\X^*}^2\right)^{1/2}<0.022\,.
\end{equation}
Here~$L^\top z_i$ acts on~$h$ by the integral in~\eqref{c:L} even when the test has a nonzero terminal mean.
\end{lemma}

We construct~$\test h$ in Section~\ref{c:sec:shear} and complete the proofs of
Lemmas~\ref{c:observations} and~\ref{c:adjoint} in Section~\ref{c:sec:finite}. We will
also prove there that~$\norm{F_{a_0,b_0}}_{\Edual}<3.4\cdot10^{-11}$. Assuming these
estimates, we first prove Lemma~\ref{c:uniform}.

\begin{proof}[Proof of Lemma~\ref{c:uniform}]
The tests in Lemma~\ref{c:adjoint} may have nonzero mean at~$Y=H$. We modify each~$z_i$
on~$[26,H]$ by linearly interpolating its mean between the value at~$26$ and zero
at~$H$, and denote the resulting test by~$\widehat z_i\in E$. Since the mean vanishes
at~$0$ and is constant for~$Y\ge22$, by the Cauchy--Schwarz inequality the increase in
either quantity in~\eqref{c:adj} is at most
\begin{equation*}
 730\sqrt{22/(H-26)}\,.
\end{equation*}
Indeed, in~\eqref{c:L} only the diffusion term is affected by this modification,
since~$\base$ is parallel to~$\ex$ for~$Y\ge26$ and~$\av{h_2}=0$. Thus for~$H$
sufficiently large, \eqref{eq:commontest} holds with~$\mathcal V=\X$, $\mathcal W=E$,
$Z_0=1000$ and~$\eta=0.1$. By~\eqref{eq:commonobs} we have
\begin{equation}\label{c:P}
 |Ph|\le0.1\norm h_{\X}+1000\norm{Lh}_{\Edual}\,.
\end{equation}

On~$[0,26]$ we can estimate the~$L^2$ norm of a test
function by its energy norm, using the vanishing of the mean at~$0$ and the horizontal
Poincar\'e inequality. On each polynomial interval in this region the change in the
coefficients in~\eqref{c:weak} is~$O(|a-a_0|+|b-b_0|)$ in~$L^\infty$. For~$Y>26$ the
horizontal average in the residual vanishes and, as we have just seen, only the
diffusion term contributes when testing the linearized equation against~$\widehat z_i$.
Therefore, uniformly in~$H$, we have
\begin{equation*}
 \norm{F_{a,b}-F_{a_0,b_0}}_{\Edual}+
 \left(\sum_i\norm{(L_{a,b}-L)^\top\widehat z_i}_{\Edual}^2\right)^{1/2}
 =O(|a-a_0|+|b-b_0|)\,.
\end{equation*}

To use~\eqref{c:obs}, it suffices to estimate the change of the bilinear form
when~$v=\test h$. This is important for the term involving~$(SY-C)\partial_X$ on~$Y>26$.
In this region the test function to be constructed below takes the form
\begin{equation*}
 \test h=h+\tfrac12 K h+J_h,\qquad
 K_m=\begin{cases}\ii/(ma_0)&m\ne0,\\0&m=0,\end{cases}
\end{equation*}
where~$m$ denotes the signed streamwise Fourier index and~$J_h$ is independent of~$X$.
By periodicity the inner product of~$(SY-C)\partial_X(Dh)$ with~$Dh$ vanishes, and so
does its inner product with~$DJ_h$ by averaging in~$X$. Integrating by parts in~$X$ in
the remaining term gives
\begin{equation*}
 \frac{a}{2a_0}\int_{26}^H(SY-C)\av{|D h_{\wav}|^2}\dd Y\,.
\end{equation*}
It follows from the weight in~\eqref{c:norms} that the change of this integral is
bounded by~$O(|a-a_0|+|b-b_0|)\norm h_{\X}^2$ independently of~$H$. In the term
involving~$S h_2\ex$, since~$\av{h_2}=0$, the horizontal Poincar\'e inequality suffices.
Using also the first estimate in~\eqref{c:obs} for the diffusion term, we obtain
\begin{equation*}
 |((L_{a,b}-L)h)[\test h]|=O(|a-a_0|+|b-b_0|)\norm h_{\X}^2\,.
\end{equation*}

Consequently we can choose a neighbourhood of~$(a_0,b_0)$ independent of~$H$ such that
the first inequality in~\eqref{c:linear} holds and~\eqref{c:obs} holds for~$L_{a,b}$
with~$1/8$ replaced by~$0.11$. By the estimate for~$(L_{a,b}-L)^\top\widehat z_i$, we
also have~\eqref{c:P} with~$L$ and~$0.1$ replaced by~$L_{a,b}$ and~$0.12$, respectively.
Since~$\norm{\test h}_E\le81\norm h_{\X}$, for~$K=10^4$ the condition~\eqref{eq:commonK}
follows from
\begin{equation*}
 81\cdot10^{-4}+(0.12+1000\cdot10^{-4})^2=0.0565<0.11\,.
\end{equation*}
As in the proof of Proposition~\ref{c:cell}, the Fredholm index of~$L_{a,b}$ is zero
independently of~\eqref{c:linear}. The second inequality in~\eqref{c:linear} now follows
from Lemma~\ref{lem:measure}.
\end{proof}

\subsection{Choice of the test function}\label{c:sec:shear}

We now construct the test function in Lemma~\ref{c:observations}. For convenience, in
this subsection we drop the subscript in~$\nabla_0$ and write~$h=(u,v,w)$,
$\base=U\ex+F$, where~$U=SY-85.5$. Here we have used~$85.5$ in place of~$C$ in the
definition of~$U$ to simplify the estimates of~$F$. For~$(p,q)=(ma_0,nb_0)$ we
denote~$k^2=p^2+q^2$. When using complex Fourier coefficients we take the real part of
the Hermitian inner product.

The two terms in the linearization corresponding to~$U\ex$ are~$U\partial_X h$
and~$Sv\ex$. For~$m\ne0$ we will use the first term to control the second. For~$m=0$ the
first term vanishes. In this case we will make use of the fact that the second term
occurs only in the first equation.

Recall that the operator~$K$ defined in Section~\ref{c:sec:inverse}
satisfies~$\partial_XK h=-h_{\wav}$. Thus, taking the inner product of~$U\partial_X h$
with~$K h$ on each horizontal plane, we obtain~$U\av{|h_{\wav}|^2}$. Since~$U$ changes
sign, we introduce a cut-off function supported where~$U$ is positive. Let~$t$
be~$(Y-1.5)/2$ truncated to~$[0,1]$ and set
\begin{equation}\label{c:Z}
 \chi=t^2(1.5-t),\qquad
 Z_h=\chi K h+\chi' K\nabla_{\hh}(-\Delta_{\hh})^{-1}v\,,
\end{equation}
where~$\hh$ denotes the horizontal variables and the inverse is taken to be zero on
constants. Since the divergence of the second term in~\eqref{c:Z} is~$-\chi'Kv$, $Z_h$
is divergence free. We extend it to the lower half of the channel by~\eqref{c:symmetry}.

On each interval in~$Y$ let~$A,B,D_1,G$ be upper bounds
for~$|F_1|, |(F_2,F_3)|, |\partial_XF_1|, |\nabla F|$, respectively. For~$m\ne0$, we denote
\begin{equation*}
 z_k=\frac{\chi+\chi'/k}{|p|},\qquad
 d_k=\frac{2\chi'+|\chi''|/k}{|p|},\qquad
 \ell_k=\frac{U(\chi'')_++3S\chi'}{2k^2}\,.
\end{equation*}
If~$v=0$ by symmetry, we omit the terms involving~$1/k$ in~$z_k,d_k$ and
take~$\ell_k=0$. To estimate~$Z_h$ we use the divergence-free condition~$v'=-i(pu+qw)$,
which implies that~$|v'|\le k|(u,w)|$. In fact, the modulus of the second term
in~\eqref{c:Z} is~$\chi'|v|/(|p|k)$. The part of its gradient obtained by
differentiating~$v$ has modulus
\begin{equation*}
 \frac{\chi'}{|p|}\big(|v|^2+|v'|^2/k^2\big)^{1/2}\le\frac{\chi'}{|p|}|h|\,.
\end{equation*}
It follows, upon differentiating also the two cut-off factors, that~$|Z_h|\le z_k|h|$
and~$|\nabla Z_h-\chi K\nabla h|\le d_k|h|$. Since~$\chi'\le3/8$, $|\chi''|\le3/4$
and~$k\ge1.5$ for all the modes in which~$v$ may be nonzero, we have~$\chi/|p|+d_k/k<3$
in both cases. Hence~$\norm{Z_h}_E\le3\norm h_E$.

We next estimate~$(Lh)[Z_h]$ from below. By the skew symmetry of~$K$ the part of the
diffusion term involving~$\chi K\nabla h$ vanishes, and the remaining integrand is
bounded in absolute value by~$|\nabla h|^2/16+4d_k^2|h|^2$. In the convection terms
corresponding to~$U\ex$, the horizontal correction in~\eqref{c:Z} has a useful
cancellation. Indeed, this correction is~$-\chi'(p,q)v/(pk^2)$. Taking its inner product
with~$U\partial_Xh+Sv\ex$ and using~$pu+qw=iv'$, we obtain
\begin{equation*}
 \frac{1}{k^2}\int\big(U\chi'\real(\bar v v')-S\chi'|v|^2\big)
 =-\int\frac{U\chi''+3S\chi'}{2k^2}|v|^2\,.
\end{equation*}
Here we have used the fact that~$\chi'$ has compact support in~$(0,H)$. The absolute
value of the integrand in the inner product of~$Sv\ex$ with~$\chi K h$ is bounded by~$S\chi|h|^2/(2|p|)$.

For the term involving~$F_1\partial_Xh=F_1\partial_Xh_{\wav}$ we integrate by parts
in~$X$. By the bounds for~$z_k$, the horizontal~$L^2$ norms of~$Z_h$
and~$\partial_X Z_h$ are bounded by~$(\chi+\chi'/1.48)/0.74$ and~$\chi+\chi'/1.48$,
respectively, times that of~$h_{\wav}$. Using the bounds~$D_1$ for~$\partial_XF_1$
and~$A$ for~$F_1$ when differentiating~$F_1Z_h$, we obtain an upper
bound~$(A+D_1/0.74)(\chi+\chi'/1.48)\av{|h_{\wav}|^2}$ for the absolute value of the
horizontal integral. By Young's inequality the terms
involving~$(F_2\partial_Y+F_3\partial_Z)h$ and~$(h\cdot\nabla)F$ are bounded in absolute
value by~$|\nabla h|^2/32+8B^2|Z_h|^2$ and~$G|h|^2/8+2G|Z_h|^2$, respectively.

Combining these estimates, apart from the two negative terms involving~$|\nabla h|^2$,
we obtain a lower bound for~$(Lh)[Z_h]$ given by the sum over the modes of the integrals
of~$\lambda_k |h|^2-\ell_k|v|^2$, where
\begin{align}
 \lambda_k={}&\chi(U-A-D_1/0.74)
 -(A+D_1/0.74)\chi'/1.48\nonumber\\
 &-\frac{S\chi}{2|p|}-G/8-(2G+8B^2)z_k^2-4d_k^2\,.\label{c:lambda}
\end{align}
For~$m=0$ we take~$\lambda_k=-G/8$ and~$\ell_k=0$. Both coefficients are taken to be
zero for~$Y<1.5$, since~$Z_h$ vanishes there.

For~$Y\ge3.5$, we have~$\chi=1/2$, $U\ge492$ and~$(A,B,D_1,G)\le(14,0.27,0.005,23)$
componentwise. For~$m\ne0$, subtracting~$S/2+G$ in~\eqref{c:lambda} to account for the
strain in~$(Lh)[h]$, we still have a lower bound greater than~$53$ at~$Y=3.5$ and
increasing with slope~$S/2$. In particular this bound is greater than~$Y/8$, which gives
the weighted term in~\eqref{c:obs}.

We turn to the streamwise average of~$h$. In this case we need to estimate the integral
of~$Suv$. Since the shear does not enter the transverse equations for~$m=0$, we can use
a transverse test function depending on~$u$ so that the diffusion term cancels this
integral up to a term depending on the trace.

For each~$q=nb_0$, $1\le n\le6$, we define a transverse divergence-free field~$J_h$ in
this harmonic on~$[10,H]$, vanishing at both endpoints, by
\begin{equation*}
 (\nabla\phi,\nabla J_h)=-S\int_{10}^H\av{u\,\phi_2}\dd Y
\end{equation*}
for all transverse divergence-free~$\phi$ in the same harmonic vanishing at both
endpoints. By the Riesz representation theorem and the Poincar\'e inequality, $J_h$ is
well defined and~$\norm{\nabla J_h}_2\le(S/q^2)\norm{\nabla u}_2$ in this harmonic. We
extend each of these fields by zero on~$[0,10]$ and then to the lower half of the
channel by~\eqref{c:symmetry}. We still denote their sum by~$J_h$.
Taking~$\test h=h+Z_h+J_h$, we obtain the first estimate in~\eqref{c:obs} since
\begin{equation*}
 \norm{\test h}_E=\norm{h+Z_h+J_h}_E
 \le(1+3+S/b_0^2)\norm h_E<81\norm h_E\qquad(h\ne0)\,.
\end{equation*}

For the second estimate, we decompose the transverse part of~$h$ in each of these
harmonics into its orthogonal projection onto the above space with respect to the
gradient inner product and the remainder. By the definition of~$J_h$, the diffusion term
tested against~$J_h$ cancels the integral of~$Suv$ corresponding to the projection. The
remainder has the least energy among all divergence-free extensions of the boundary
values at~$10$ which vanish at~$H$. To estimate its energy we write the normal component
as~$q\psi$ in normalized Fourier coordinates. Then the other transverse component
is~$\psi'$ up to a phase factor. Let~$\tau=(q\psi(10),\psi'(10))$. The energy of the
cubic extension with zero value and derivative at~$10+2/q$ is
\begin{equation*}
 \frac q{210}\,\tau^\top\begin{pmatrix}723&401\\401&548\end{pmatrix}\tau
 \le6q|\tau|^2\,.
\end{equation*}
Indeed, setting~$t=q(Y-10)$, we have
\begin{equation*}
 q\psi_{\rm lift}=\tau_1(1-3t^2/4+t^3/4)+\tau_2(t-t^2+t^3/4)
\end{equation*}
on~$[0,2]$ and zero elsewhere on the exterior interval. Dividing the energy by~$q$, we
obtain the integral of the sum of the squares of this polynomial and its first two
derivatives with weights~$1,2,1$, respectively, which gives the above matrix. Denoting
the normal component of the remainder by~$v_{\rm rem}$, by the Poincar\'e and Young
inequalities we have
\begin{equation*}
 S\left|\int_{10}^H\av{u\,v_{\rm rem}}\dd Y\right|
 \le \frac{S}{q^2}\norm{\nabla u}_2\sqrt{6q}\,|\tau|
 \le \tfrac12\norm{\nabla u}_2^2+\frac{3S^2}{q^3}|\tau|^2\,.
\end{equation*}
Thus for each of the six harmonics we include in~$P$ the two components of~$\tau$
multiplied by the first integer strictly greater than~$\sqrt{3S^2/q^3}$.

It remains to estimate the terms involving~$F$ in~$(Lh)[J_h]$. By~\eqref{c:L},
since~$J_h$ is transverse and independent of~$X$, only the transverse components of~$F$
and~$h$ occur. Using~$B\le0.000053$ on~$[10,H]$, the Poincar\'e inequality and the
gradient estimate for~$J_h$, we can bound these terms
by~$2(0.000053)S/(1.48^2\cdot0.74)<0.012$ times the energy on this interval. For~$m=0$,
after subtracting~$1/8$ for the right hand side of~\eqref{c:obs} and~$1/32$ and~$0.012$
for the above errors, the coefficient of the energy is still greater than~$0.8$.
For~$1\le n\le6$, this suffices to absorb both the term~$\tfrac12\norm{\nabla u}_2^2$
above and the remaining term with coefficient~$9G/8\le9(0.02)/8$. For~$n\ge7$ the
assertion follows directly from~$0.8(7b_0)^2>S/2+9(0.02)/8$.

Finally, for the horizontal mean~$d\ex$, by the Cauchy--Schwarz inequality we have
\begin{equation*}
 |d(Y)|^2\le2|d(10)|^2+2(Y-10)\int_{10}^H|d'|^2\dd Y\,.
\end{equation*}
Since~$\int_{10}^H G<0.044$ and~$\int_{10}^H(Y-10)G<0.06$, it follows
that~$(9/8)\int_{10}^H G |d|^2$ is bounded by~$|d(10)/2|^2$ plus~$0.14$ times the energy
of the mean on~$[10,H]$. We include~$d(10)/2$ as the thirteenth trace in~$P$. Thus to
prove~\eqref{c:obs} it remains to consider only the fixed intervals~$[0,3.5]$
for~$m\ne0$ and~$[0,10]$ for~$m=0$.

\subsection{Verification of the estimates for the approximate solution}\label{c:sec:finite}

We now prove the estimate for the residual at~$(a_0,b_0)$ and complete the proofs of
Lemmas~\ref{c:observations} and~\ref{c:adjoint}. Although we use only finitely many
coefficients in the calculations, in each case we need an estimate on the whole function
space. We explain this point in detail below. The coordinates used in the calculations
are given in Appendix~\ref{c:sec:coordinates} and the arithmetic estimates in Appendices~\ref{c:sec:arithmetic}--\ref{c:sec:columns}.

We first describe the expansion of a divergence-free vector field in an orthonormal
horizontal basis. For a nonzero horizontal frequency of length~$k$, let~$d$ be the
horizontal component perpendicular to the frequency and~$k\psi$ the normal component. By
the divergence-free condition the remaining component has modulus~$|\psi'|$. Thus the
energy in this mode is
\begin{equation}\label{c:modes}
 E_d+E_\psi=\halfint\big(|d'|^2+k^2|d|^2+
             |\psi''|^2+2k^2|\psi'|^2+k^4|\psi|^2\big)\dd Y\,,
\end{equation}
where~$E_d$ denotes the integral of the first two terms. For the mean we have only the
integral of~$|d'|^2$. Since a perturbation vanishes at the wall, for each nonzero mode
we have
\begin{equation}\label{c:tr}
 k|d|^2\le E_d,\qquad k\big(k^2|\psi|^2+|\psi'|^2\big)\le E_\psi\,.
\end{equation}
Indeed, it suffices to integrate the derivatives of~$|d|^2,|k\psi|^2,|\psi'|^2$ from the
wall and use~$2|ab|\le k|a|^2+|b|^2/k$. For the mean we use the vanishing of~$d$ at~$0$.

On each interval of radius~$r$ we introduce the affine coordinate~$\xi\in[-1,1]$. We
interpolate~$d$ linearly at the endpoints and~$\psi$ by the cubic Hermite polynomial
with prescribed endpoint values and derivatives with respect to~$Y$. Denote by~$I$
integration in~$\xi$ from~$-1$ and by~$\mathsf L_j$ the Legendre polynomial of
degree~$j$. To the two interpolants we add linear combinations of
\begin{equation*}
 \sqrt r\,\lceil\sqrt{2i+3}\rceil I\mathsf L_{i+1},\qquad
 r\sqrt r\,\lceil\sqrt{2i+5}\rceil I^2\mathsf L_{i+2}\quad(i\ge0)
\end{equation*}
for~$d$ and~$\psi$, respectively. The first derivatives in the first family and the
second derivatives in the second family are orthogonal within each family and to the
corresponding derivatives of the interpolants. Their squared~$L^2$ norms are at least
two. Moreover, by expanding~$d'$ and~$\psi''$ in Legendre series, we see that these
functions together with the interpolants give a complete expansion.

Consider a linear functional on~$E$ given by a finite sum of these coordinates with
prescribed coefficients. At a common endpoint the traces from the two intervals agree.
Thus we first add the two coefficients with their signs and then use~\eqref{c:tr}. For
each potential we sum the resulting bounds over the endpoints and take the Euclidean
norm of these sums over the potentials. By orthogonality the contribution of the
interior coefficients is bounded in the dual norm by their Euclidean norm divided
by~$\sqrt2$. We will use these estimates for both the residual and the errors in the
adjoint equations.

We first estimate the residual. The field~$W$ is given by~$548\,738$ dyadic coefficients
with common denominator dividing~$2^{88}$ on~$24$ intervals covering~$[0,26]$. In the
coefficient file the factor~$\sqrt r$ is omitted in the interior functions and the
horizontal functions are ordinary real sines and cosines. Thus for a nonzero mode with
indices~$(m,n)$ the factor by which we multiply the stored potentials is
\begin{equation*}
 \frac{k}{\sqrt{(1+\mathbf1_{m\ne0})(1+\mathbf1_{n\ne0})}}
\end{equation*}
to obtain the normalized potentials in~\eqref{c:modes} with the unscaled interior
functions. By checking the traces we obtain the symmetries at~$0$ and continuity at
every common endpoint. At~$26$ all fluctuations vanish and the mean is~$-C\ex$,
where~$85.48<C<85.49$. At~$0$ the two cosine coefficients in the proof of
Proposition~\ref{c:cell} are less than~$-10a_0$ and~$-34b_0$, respectively.

On an interval with~$l$ interior functions the degree of the velocity is at most~$l+3$.
Hence the degree of its quadratic stress is at most~$2l+6$, and its horizontal
frequencies are bounded by twice the corresponding cutoffs of the velocity. Since the
Legendre expansions of the interior test functions of index~$i$ and of their derivatives
occurring in~\eqref{c:weak} start at degree at least~$i$, the integrals vanish
for~$i\ge2l+7$. This also holds for the diffusion term. For~$Y>26$ only the axial stress
multiplied by an~$X$ derivative occurs and its horizontal average is zero. We still have
to include the trace at~$26$. Estimating the endpoint and interior contributions as
above and including the arithmetic error, we obtain
\begin{equation}\label{c:res}
 \norm{F_{a_0,b_0}}_{\Edual}\le
 2.766\cdot10^{-11}+6.098\cdot10^{-12}+1.245\cdot10^{-14}
 <3.4\cdot10^{-11}\,.
\end{equation}

We next prove the remaining estimate in Lemma~\ref{c:observations}. For~$h=(u,v,w)$ we
use a pointwise lower bound of the form
\begin{equation*}
 h^\top(\sym\nabla_0\base)h\ge-xu^2-yv^2-zw^2+2suv\,.
\end{equation*}
Here~$x,y,z,s$ are constants on each interval. To verify this inequality we write the
polynomials in~$Y$ in the Bernstein basis. By convexity it suffices to verify the matrix
inequality for each coefficient. For this purpose we use a~$64\times128$ grid in the two
angles and check the three leading principal minors after subtracting
\begin{equation*}
 5\left(M_{\theta\theta}/64^2+M_{\zeta\zeta}/128^2\right)+10^{-5}
\end{equation*}
from each diagonal entry. Here the~$M$'s are bounds for the second angular derivatives
obtained by summing the absolute values of the coefficients with weights~$m^2,n^2$,
respectively. The first term follows from the one-dimensional error estimate for linear
interpolation in each of the two angles and~$\pi^2/2<5$. The last term accounts for the
arithmetic error. The bounds on~$F$ used in Section~\ref{c:sec:shear} also follow by
summing absolute values of the coefficients.

Combining this pointwise estimate with those in Section~\ref{c:sec:shear}, it suffices
to consider the intervals up to~$3.5$ for the waves and up to~$10$ for the streamwise
average. Note that the weight in~\eqref{c:norms} vanishes for the waves on~$[0,3.5]$.
After subtracting the right hand side of~\eqref{c:obs}, the contribution of each mode on
each of these intervals is bounded from below by
\begin{equation}\label{c:compact}
 \int\big(\gamma|h'|^2+(\gamma k^2+\lambda_k)|h|^2
      -x|u|^2-(y+\ell_k)|v|^2-z|w|^2+2s\real(u\bar v)\big)\,,
\end{equation}
where~$\gamma=27/32$ for~$Y<1.5$ and~$3/4$ otherwise. In the transition region we
estimate~\eqref{c:lambda} on sixteen equal subdivisions of each interval. Taking the
minimum of the lower bounds for~$\lambda_k$ and the maximum of the upper bounds
for~$\ell_k$, we obtain constant coefficients on the whole interval. The matrix of the
terms of order zero is bounded from below by~$-\mu I$, where
\begin{equation*}
 \mu=\max(x+s,y+\ell_k+s,z)-\gamma k^2-\lambda_k\,.
\end{equation*}
For the frequencies outside the rectangle~$|m|\le32$, $|n|\le16$, we have~$k>24$
and~$\mu<0$. For instance, in the transition region~$z_k<0.70$, $d_k<1.06$, $\ell_k<1$
and~$(A,B,D_1,G)\le(28.1,3.1,0.91,65)$. Omitting the positive product
in~\eqref{c:lambda} we obtain~$\mu<321-(3/4)24^2<0$.

It remains to estimate the contribution of the higher degrees in~$Y$ for the finitely
many horizontal modes in the rectangle. Let~$h_j$ denote the orthogonal projection onto
the Legendre polynomial of degree~$j$ on the interval under consideration. Multiplying
the equation~$-((1-\xi^2)\Leg_j')'=j(j+1)\Leg_j$ by another Legendre polynomial and
integrating by parts, we see that the derivatives are orthogonal with respect to the
weight~$1-\xi^2$. Writing~$1=\xi^2+(1-\xi^2)$ and using the density of polynomials
in~$H^1$, we obtain
\begin{equation}\label{c:Leg}
 \int|h'|^2=\int|\xi h'|^2+
 r^{-2}\sum_{j\ge0}j(j+1)\norm{h_j}_2^2\,.
\end{equation}
We apply~\eqref{c:Leg} to one half of the derivative term in~\eqref{c:compact} and
choose~$J$ such that~$\gamma J(J+1)/(2r^2)\ge\mu$. On the successive sixteen intervals
up to~$10$, we take~$J=5$ on the first six, $7$ on the next five, $10$ on the next four
and~$16$ on the last interval. Thus the terms of degree at least~$J$ in the sum
in~\eqref{c:Leg} absorb all possibly negative terms of these degrees in the part of
order zero. It suffices to retain the degrees less than~$J$ in the latter part and
in~$\xi h'$. In the other half of the derivative term we keep the derivatives of the
interpolants and of the first~$J$ interior functions for~$d',\psi''$ and
project~$k\psi'$ onto the polynomials of degree at most~$J$.

These projections are determined entirely by the retained coefficients. Indeed, the
first omitted interior functions start at degree~$J$ for~$d,\psi$, at degree~$J+1$
for~$d',\psi'$ and at degree~$J+2$ for~$\psi''$. Multiplication by~$\xi$ lowers the
degree in the Legendre expansion by at most one.

We identify the traces at each common endpoint, impose the parities at~$0$ and leave the
trace at the last endpoint free. Let~$A_0$ denote the matrix of the resulting lower
bound in each block. For the proposed rows~$P_0$ and a triangular matrix~$Q$, the
calculation gives
\begin{equation}\label{c:matrix}
 \norm{A_0+P_0^\top P_0-QQ^\top-2^{-17}I}_{\rm F}<2^{-18}\,.
\end{equation}
For the blocks with nonempty~$P_0$ the largest upper bound is less
than~$1.84\cdot10^{-7}$. Since the operator norm is bounded by the Frobenius norm,
\eqref{c:matrix} implies that~$A_0+P_0^\top P_0$ is positive definite on each retained
block. Taking the~$944$ rows thus obtained together with the~$13$ traces in
Section~\ref{c:sec:shear}, we obtain Lemma~\ref{c:observations}.

Finally we prove Lemma~\ref{c:adjoint}. For each~$P_i$ we obtain an approximate
solution~$z_i$ of the adjoint equation numerically on~$[0,22]$. To
estimate~$P_i h-(Lh)[z_i]$ for arbitrary~$h$, we first truncate the correction to the
shear in~$\base$ to~$|m|\le15$, $|n|\le20$ and the first~$13$ interior functions,
keeping the traces of the retained modes. On~$[0,26]$ each product of a mean and a
fluctuation is bounded in~$L^2$ by~$\sqrt{26}/a_0$ times the two gradient norms. For the
product of two fluctuations we use~\eqref{c:product-est}, while the product of two means
gives zero in the integral. By the Cauchy--Schwarz inequality applied to the norms of
the means and fluctuations, the constant for the two orders together is at
most~$2(2.36+\sqrt{26}/a_0)<20$. The upper bound for the norm of the omitted field
multiplied by~$20$ is less than~$2.738\cdot10^{-6}$.

In~\eqref{c:L} the horizontal frequencies in the product of the symmetric test gradient
and the retained velocity are bounded by the sums of the corresponding cutoffs. For
interior orders~$l_z,l_v$, this product has degree less than~$J=l_z+l_v+7$. We therefore
project the trial functions onto the polynomials of degree less than~$J$ before applying
the~$J$-point Gauss quadrature formula. Indeed, the omitted terms have zero integral
against the product, and after projection the degree of the integrand is at most~$2J-2$.
We compute the diffusion term separately by orthogonality of the Legendre polynomials
and add the two contributions at each common endpoint as in the proof of~\eqref{c:res}.

For the rows in~\eqref{c:matrix} and the exterior traces we obtain the following bounds
for the square roots of the sums of squares over the~$957$ tests.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Gradient norm & Joint error & Interior error & Arithmetic error\\
\midrule
$<730$ & $<0.008710$ & $<0.010198$ & $<0.000428$\\
\bottomrule
\end{tabular}
\end{center}
Including the error due to the truncation of the velocity, we can bound the second
quantity in~\eqref{c:adj} by
\begin{equation*}
 0.008710+0.010198+0.000428+730(2.738\cdot10^{-6})<0.022\,.
\end{equation*}
This proves Lemma~\ref{c:adjoint}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{Couette}]
By~\eqref{c:res} and Lemmas~\ref{c:observations} and~\ref{c:adjoint}, we obtain
Lemma~\ref{c:uniform}, which together with Lemma~\ref{c:product} proves
Proposition~\ref{c:cell}. Here the finite estimates are made under the arithmetic
assumptions in Appendix~\ref{c:sec:arithmetic}. We explain how to reproduce these
estimates in Appendix~\ref{c:sec:replay}. With the choice of periods in
Section~\ref{c:periods}, we thus obtain a solution in the prescribed channel for all
sufficiently large~$R$. The estimates in~\eqref{estC} follow from~\eqref{c:drag}
and~\eqref{c:comparison} as shown in Section~\ref{c:sec:compare}.
\end{proof}

We conclude with the estimate on the concentration of the wave mentioned after
Theorem~\ref{Couette}. As in~\eqref{c:norms}, let~$V_{\wav}$ denote the part of~$V$
with zero streamwise average. Since~$f_*=0$ for~$Y\ge26$, by~\eqref{c:norms}
and~$\norm h_{\X}\le10^{-6}$, for~$26\le D_0<H$ we have
\begin{equation*}
 \int_{D_0}^H\av{|V_{\wav}|^2}\dd Y\le 1.1\cdot10^{-12}/D_0\,.
\end{equation*}
On the other hand, using~$2|w_1w_2|\le|\mathbf w|^2$, we obtain
\begin{equation*}
 \int_0^H\av{|V_{\wav}|^2}\dd Y
 \ge 2(a_0/a)|I_{\wav}(f_*+\tilde h,1)|>4
\end{equation*}
by~\eqref{c:worktable} and the error estimate in Section~\ref{c:sec:transfer}, shrinking
the neighbourhood of~$a_0$ if necessary. Thus the fraction of the energy of the wave
outside~$|Y|\le D_0$ tends to zero as~$D_0\to\infty$ uniformly in~$H>D_0$. Since~$y=Y/H$
and~$H/\sqrt R\to1/\sqrt{165}$, the assertion follows.

\section{Travelling waves near pipe Poiseuille flow}\label{p:sec:scaling}

We turn to the proof of Theorem~\ref{Poiseuille}. Let
$\Omega_L=\T_L\times\{x_\perp\in\R^2:|x_\perp|<1\}$. In the case of
Couette flow the laminar velocity vanishes on the midplane
of the channel. For Poiseuille flow the laminar velocity relative
to its value on the axis is $-r^2\ex$. Thus, on a circle of radius
$C R^{-1/3}$, the variation of the laminar velocity is of the
same order as the correction to the speed in~\eqref{estP}. We
will construct a travelling wave near this circle.

We have to determine the speed of the wave and, in the case of
prescribed flux, the pressure gradient as well. To determine the
speed we impose a phase condition, using the invariance of the
equation under axial translations. The correction of the pressure
gradient gives rise to a small quadratic term in the equation. The
notation for the cell and the function spaces in what follows
refers to the pipe.

\subsection{A change of variables}

Let $H=R^{1/3}$. We make the change of variables
\begin{equation*}
 \xi=H(x-c_R t),\qquad \rho=H r,\qquad
 V=H^2(U_R-\UP),\qquad \lambda=H^2(1-c_R) .
\end{equation*}
Denoting $\mathfrak b=R G_R/4-1$ and subtracting the equation for
$\UP$ from~\eqref{NS}, we obtain
\begin{equation}\label{p:scaled}
 -\Delta V+(\lambda-\rho^2)\partial_\xi V-2\rho V_\rho\ex
       +(\nabla V)V+\nabla(H^4p_R)=4\mathfrak b\,\ex,\qquad \divg V=0 ,
\end{equation}
in the pipe of radius $H$. Here $p_R$ is expressed in $(\xi,\rho,\theta)$
and $V_\rho$ denotes the outward radial component of the velocity. The dependence on
$R$ is through the radius of the pipe and the condition on the
flux or the pressure gradient.

It is convenient to take as the new radial variable the signed
distance to the circle $\rho=C$, positive in the direction of
the axis. More precisely, we choose
\begin{equation}\label{p:parameters}
 \eps=\frac3{22},\quad b=\frac32,\quad a_0=\frac{403}{512},\quad
 S=210,\quad \ell=(S\eps/2)^{1/3},\quad C=\ell/\eps .
\end{equation}
In units of $\ell$, the circle has radius $1/\eps$. We let
\begin{equation}\label{p:coordinate}
 X=\xi/\ell,\quad Y=(C-\rho)/\ell,\quad Z=\theta/\eps,\quad
 J=1-\eps Y=\rho/C,\qquad \phi=Y-\eps Y^2/2 .
\end{equation}
In the new coordinates the wall and the axis are given, respectively, by
\begin{equation*}
 Y_l=(1-T)/\eps,\qquad Y_u=1/\eps,\qquad T=H/C.
\end{equation*}
We assume $T>1$. Since $2\ell^3=S\eps$ by~\eqref{p:parameters},
we have
\begin{equation*}
 \ell(C^2-\rho^2)=S\phi\,.
\end{equation*}
Thus, up to the constant $\ell(\lambda-C^2)$, the coefficient
$\ell(\lambda-\rho^2)$ of the transport term is $S\phi$, which
has the same sign as $Y$. We will use this fact in the choice of
the test function in Section~\ref{p:sec:ext}.

Let $v_x,v_y,v_z$ denote the components of a vector field $v$ in
the orthonormal frame $(\ex,-e_\rho,e_\theta)$. Taking into
account the derivatives of the frame with respect to $Z$, we
obtain for the gradient in the new variables
\begin{equation}\label{p:grad}
 Gv=\left(\partial_Xv,\ \partial_Yv,\
       J^{-1}\big(\partial_Zv+\eps(0,v_z,-v_y)\big)\right).
\end{equation}
In particular, $v$ is divergence free if and only if
$\operatorname{tr}Gv=0$. We take $v$ to be periodic with periods
$2\pi/a$ in $X$ and $2\pi/b$ in $Z$, where $a$ is close to $a_0$.
Note that $b/\eps=11$, so that the period in $\theta$ is $2\pi/11$.
We further assume that
\begin{equation}\label{p:symmetry}
 v(X+\pi/a,Y,-Z)=(v_x,v_y,-v_z)(X,Y,Z).
\end{equation}
We denote by brackets the average in $X$ and $Z$ over one period
in each variable. Unless otherwise specified, we use the product
of this normalized measure and $J\,dY$ in all the norms on the cell.
In particular, $\norm{v}_2^2=\int J\av{|v|^2}\,dY$. As before,
$Gv:Gz$ denotes the Euclidean inner product of the two matrices.

\subsection{Function spaces}
At the axis the $H^1$ regularity of a vector field is understood
in Cartesian coordinates. For a divergence free vector field $v$
satisfying~\eqref{p:symmetry}, we write
\begin{equation}\label{p:decomp}
 v=u(Y)\ex+f,\qquad f=p+q\ex+w .
\end{equation}
Here $w$ is the part of $v$ with zero axial average, which we call
the wave. In the axial average, $p$ denotes the transverse velocity
(the roll), $u$ the angular average of the axial velocity and $q$
the remaining part of the axial velocity (the streak).

We point out that $p$ has zero angular average. Indeed, averaging
the divergence free condition in $X$ and $Z$, we see that
$J\av{v_y}$ is a constant. Since $v$ is square integrable near the
axis with respect to the above measure, this constant has to be
zero. On the other hand, $\av{v_z}=0$ by~\eqref{p:symmetry}.
Consequently, $\av{f}=0$. We impose the conditions
\begin{equation}\label{p:pin}
 f(Y_l)=0,\qquad u(0)=0 .
\end{equation}
The normalization of $u$ in~\eqref{p:pin} is possible since an
additive constant in $u$ can be absorbed in the constant axial
velocity in the moving frame. We leave $u$ free on the wall and
will subtract its wall value when we recover the physical velocity.
For the time being we do not prescribe the flux.

Since $\phi'=J$, the roll forces the streak through the shear
$SJ$. As $J$ can be arbitrarily large, we need more decay of $p$
than of $q$. For $w$, testing the transport term on either side of
the circle with a suitable multiple of a primitive in $X$ gives a
positive term involving $|\phi|$, which we include in the norm
of the wave.

Let $J_0=26/11$ and $W=\max(1,J/J_0)$. On the space of divergence
free vector fields satisfying~\eqref{p:symmetry} and~\eqref{p:pin}
we introduce the norms
\begin{align}
 \xt v^2={}&
 \norm{W^4 Gp}_2^2+\norm{W G(q\ex)}_2^2+
 \norm{W u'}_2^2+\norm{W^2 Gw}_2^2
 +\norm{\ind_{|Y|>4}W^2\sqrt{|\phi|}\,w}_2^2 ,
 \label{p:trial}\\
 \et v^2={}&
 \norm{W^{-4}Gp}_2^2+\norm{W^{-1}G(q\ex)}_2^2+
 \norm{W^{-1}u'}_2^2+\norm{W^{-2}Gw}_2^2 .\label{p:test}
\end{align}
We denote the corresponding spaces of variations and test functions
by $\X$ and $\E$, respectively, suppressing the dependence on $T,a$
when there is no confusion.

By the Poincar\'e inequality in $Z$, the angular spectral gaps for
$p$ and $q$ in $J G$ are $b-\eps$ and $b$, respectively. Indeed,
for $p$ we lose $\eps$ by the reverse triangle inequality in the last
column of~\eqref{p:grad}. Similarly, the spectral gap in $X$ for $w$
is $a$. As for $u$, by~\eqref{p:pin} and the Cauchy--Schwarz
inequality, we have
\begin{equation}\label{p:meantrace}
 |u(Y)|^2\le\norm{W u'}_2^2
     \left|\int_0^Y\frac{dy}{J(y)W(y)^2}\right| .
\end{equation}
The integral on the right-hand side grows only logarithmically
near the axis. Hence for each fixed $T$ both norms are equivalent
to the physical $H^1$ norm. By~\eqref{p:pin}, extending $f$ by zero
and $u$ by its wall value to a larger pipe preserves both norms.

\subsection{The speed and the pressure gradient}
We first consider the case of prescribed pressure gradient. In
view of the normalization of $u$, we denote the velocity in the
moving frame in the new units by $V_{\rm rel}=(s+S\phi)\ex+v$, where the
constant $s$ is to be determined. For $z\in\E$, we define
\begin{equation}\label{p:force}
 \F_0(v,s)z=\int J\av{Gv:Gz-(V_{\rm rel}\otimes V_{\rm rel}):Gz}\,dY .
\end{equation}
Here $(u\otimes v)_{ij}=u_i v_j$. Since $V_{\rm rel}$ is divergence free
and its normal component vanishes on the wall, we can integrate
by parts in the second term of~\eqref{p:force} to put the derivative
on $V_{\rm rel}$. Note that the contribution of the tensor square of the
axial mean velocity $(s+S\phi+u)\ex$ vanishes by periodicity in $X$.
Differentiating~\eqref{p:force} with respect to $s$, we obtain
$\partial_X w$, where here and in the sequel we identify a force
with its $L^2$ pairing with the test function in the cell.

In the case of prescribed flux we add a multiple of the Poiseuille
profile to compensate for the change of flux due to $u$. The
diffusion of this additional term cancels the change in the
pressure gradient. Its interaction with $v$ gives two terms, since
$\partial_Xv=\partial_Xw$ and $\phi'=J$. More precisely, letting
$\varkappa=1$ for prescribed flux and $\varkappa=0$ for prescribed
pressure gradient, we define
\begin{align}
 b_T(u)&=-\frac{4\eps\varkappa}{S T^4}
       \int_{Y_l}^{Y_u} J^2 u'\,dY,\nonumber\\
 \F_T(v,s)&=\F_0(v,s)+S b_T(u)
       \big(\phi\partial_X w+J(p_y+w_y)\ex\big).
 \label{p:finite}
\end{align}
We will verify the formula for $b_T$ and give the relation between
$s$ and $c_R$ when we recover the physical velocity in
Section~\ref{p:sec:limits}.

\begin{lemma}\label{p:pressurelemma}
On bounded subsets of $\X\times\R$ the perturbation
$\F_T-\F_0$ and its first derivative have norms $O(T^{-2})$ in
$\E^*$ and the corresponding operator space, uniformly near $a_0$.
\end{lemma}
\begin{proof}
By the Cauchy--Schwarz inequality and the fact that
$\int J^3W^{-2}\,dY=O(T^2)$, we have
$|b_T(u)|\le C_1 T^{-3}\norm{Wu'}_2$. It thus suffices to bound
the norm of the linear map multiplying $b_T(u)$ in~\eqref{p:finite}
by $O(T)$.

For the first term, we integrate by parts in $X$. On $|Y|>4$ we
use the last term of~\eqref{p:trial} and $\sup\sqrt{|\phi|}=O(T)$,
and on $|Y|\le4$ we use the Poincar\'e inequality in $X$. This
gives the desired bound for the transport term. Similarly, since
$J\lesssim\sqrt{|\phi|}$ outside $[-4,4]$, applying the Poincar\'e
inequality in $X$ to the wave part of the test function, we obtain
a uniform bound for $Jw_y\ex$.

It remains to estimate $Jp_y\ex$. Since $p_y$ is independent of
$X$ and has zero angular average, we only need to consider the streak
of the test function. Applying the two angular Poincar\'e inequalities
to $p$ and to this streak, respectively, we obtain for unit norms
a bound by a constant times $\sup J^3/W^3\le J_0^3$. Combining the
above estimates, we obtain the desired bound for the bilinear map
in~\eqref{p:finite}, which implies both assertions of the lemma.
\end{proof}

\subsection{Approximate solutions and the phase condition}\label{p:sec:reduction}

We first solve $\F_T(v,s)=0$ for $a=a_0$. In order to apply
Lemma~\ref{lem:correction}, we need an estimate of the inverse of
the linearized operator and a sufficiently accurate approximate
solution. For the former, we have to solve several thousand
adjoint equations approximately. It is therefore convenient to
linearize at a reference profile $(v_0,s_0)$, keeping the same
adjoint test functions when we improve the approximation to the
solution. In doing so we have to estimate the difference of the
linearized operators at $(v_0,s_0)$ and at the more accurate
profile $(v_*,s_*)$.

Both profiles are given explicitly on $-\infty<Y\le Y_u$. The
fluctuations and the derivatives of the means are compactly
supported, so that by restriction we obtain admissible functions
for all sufficiently large $T$. The same convention applies to
the test functions used in the numerical verification. We give
below the estimates needed for the application of
Lemma~\ref{lem:correction}. Their proofs are given in
Section~\ref{p:sec:ext} and
Appendix~\ref{ap:pipe}, with
the numerical bounds collected in Section~\ref{p:sec:checks}.

To fix the translation in $X$, we consider the first sine
coefficient of the angular average of the azimuthal velocity on
the circle $Y=0$. Namely, we let
\begin{equation}\label{p:phase}
 \Phi(v)=\av{v_z(X,0,Z)\sqrt2\sin(aX)} .
\end{equation}
We look for a solution satisfying $\Phi(v)=0$. To study the
linearized equation at $(v_0,s_0)$, we introduce
\begin{equation}\label{p:Adef}
 \A=D_v\F_0(v_0,s_0)+1000\,\Phi\otimes\Phi,\qquad
 \partial_s\F_0(v_0,s_0)=\partial_X w_0\,.
\end{equation}
Here $(\Phi\otimes\Phi)h$ acts on $z$ by $\Phi(h)\Phi(z)$.
We first invert $\A$ in~\eqref{p:Adef} on the whole space $\X$
with the speed fixed. We then vary the speed to impose the phase
condition in~\eqref{p:phase}, in which case the term added to the
derivative vanishes. By Lemma~\ref{lem:measure} we have the following
proposition.

\begin{proposition}\label{p:inverse}
Suppose $P_i$, $1\le i\le N$, are scalar measurements on $\X$ with
\begin{equation}\label{p:energy-inv}
 \frac1{16}\xt h^2
 \le 3804\,\dual{\A h}\xt h+3\dual{\A h}^2+\sum_i |P_i h|^2 .
\end{equation}
Suppose also that $z_i\in\E$ satisfy
\begin{equation}\label{p:allrows}
 \left(\sum_i\et{z_i}^2\right)^{1/2}<30000,\qquad
 \left(\sum_i\norm{P_i-\A^*z_i}_{\X^*}^2\right)^{1/2}<0.10\,.
\end{equation}
Then $\A$ is invertible and
$\norm{\A^{-1}}_{\E^*\to\X}\le K=300000$.
\end{proposition}
\begin{proof}
For any fixed $T$, by the equivalence of norms following
\eqref{p:meantrace}, the Riesz map associated with the Dirichlet
integral is an isomorphism from $\X$ to $\E^*$. By the compact
embedding of $H^1$ into $L^4$ on a bounded cylinder, the
linearization of the second term in~\eqref{p:force} is compact
from $\X$ to $\E^*$. Since the last term in $\A$ has rank one,
$\A$ is Fredholm of index zero. The proposition now follows from
Lemma~\ref{lem:measure} with $(\mathcal V,\mathcal W)=(\X,\E)$
and $K=300000$. Indeed, for~\eqref{eq:commonK} we have
\begin{equation*}
 \frac{3804}{K}+\frac3{K^2}
       +\left(0.10+\frac{30000}{K}\right)^2<0.052681<\frac1{16}\,.
\end{equation*}
\end{proof}

To determine the variation $\tau$ of the speed, we solve
$\A h+\tau\partial_X w_0=F$ for $h$ and impose $\Phi(h)=0$. For this we need
a lower bound for $|\Phi\A^{-1}\partial_X w_0|$. Since this quantity is only
of order $10^{-5}$ and the bound in Proposition~\ref{p:inverse} is large, we
use one more adjoint test to estimate $\Phi\A^{-1}$ directly.
Let $y$ and $g$ be approximate solutions of $\A y=\partial_X w_0$
and $\A^*g=\Phi$, respectively. We will verify that
\begin{equation}\label{p:pivotdata}
\begin{gathered}
 \xt y<6.686,\qquad \dual{\partial_X w_0-\A y}<3.67\cdot10^{-8},\\
 -1.02357\cdot10^{-5}<\Phi(y)<-1.02356\cdot10^{-5},\\
 \et g<0.023824,\qquad \norm{\Phi-\A^*g}_{\X^*}<2.5\cdot10^{-8}.
\end{gathered}
\end{equation}
Writing $\Phi=\A^*g+(\Phi-\A^*g)$ and using Proposition~\ref{p:inverse}, we have
\begin{equation*}
 \norm{\Phi\A^{-1}}_{(\E^*)^*}
 \le \et g+K\norm{\Phi-\A^*g}_{\X^*}
 <0.023824+300000\cdot2.5\cdot10^{-8}=0.031324\,.
\end{equation*}
Applying this estimate to $\partial_X w_0-\A y$, we obtain
\begin{equation*}
 |\Phi\A^{-1}\partial_X w_0|
 \ge|\Phi(y)|-0.031324\,\dual{\partial_X w_0-\A y}>1.0234\cdot10^{-5}\,.
\end{equation*}
Consequently, setting $\D=(\ker\Phi)\times\R$, we see that the operator
\begin{equation}\label{p:fullinverse}
 \Lp:\D\longrightarrow\E^*,\qquad
 \Lp(h,\tau)=\A h+\tau \partial_X w_0
\end{equation}
is invertible, with inverse at $F$ given by
\begin{equation*}
 \tau=\frac{\Phi\A^{-1}F}{\Phi\A^{-1}\partial_X w_0},\qquad
 h=\A^{-1}F-\tau\A^{-1}\partial_X w_0 .
\end{equation*}
Since $\xt{\A^{-1}\partial_X w_0}\le\xt y+K\dual{\partial_X w_0-\A y}$,
by~\eqref{p:pivotdata} we have
\begin{equation*}
 |\tau|\le3100\dual F,\qquad \xt h\le322000\dual F .
\end{equation*}
Thus, equipping $\D$ with the norm
$\norm{(h,\tau)}_{\D}=\max(\xt h,64|\tau|)$, we obtain
$\norm{\Lp^{-1}}_{\E^*\to\D}\le330000$.

\subsection{Estimates of the nonlinear terms}
In addition to the usual quadratic term in the velocity, we have a
mixed term due to the variation of the speed. We denote by $\B(v,v)$
the contribution of $-v\otimes v$ paired with $Gz$
in~\eqref{p:force}. The following estimates hold uniformly for
$a\ge25/32$.

\begin{lemma}\label{p:products}
For the two quadratic terms of the equation,
\begin{equation}\label{p:quad}
 \dual{\B(v,v)}\le17\xt v^2,\qquad
 \dual{\partial_X w}\le1.28\xt v .
\end{equation}
\end{lemma}
\begin{proof}
The second inequality follows by integration by parts in $X$ and the
Poincar\'e inequality, since $1/a\le1.28$. To prove the first one,
we first estimate the three parts of $f$ in~\eqref{p:decomp}. We claim that
\begin{equation}\label{p:l4}
 \norm{W^3p}_4\le2.58\norm{W^4Gp}_2,\quad
 \norm q_4\le2.46\norm{WG(q\ex)}_2,\quad
 \norm{W^2w}_4\le2.12\norm{W^2Gw}_2 .
\end{equation}
Since all the nonconstant harmonics vanish on the wall, we can
extend them by zero to the whole transverse plane. Observe that
for $j\ge0$, $W^j$ is subharmonic, as the jump of its radial
derivative at $J=J_0$ is nonnegative. Expanding the square of the
gradient and integrating by parts in the cross term, we obtain
$\norm{G(W^j f)}_2\le\norm{W^jGf}_2$. Here we can work with each
Cartesian component separately and then express the gradient in
the moving frame as in~\eqref{p:grad}.

For a function $f$ independent of $X$ and a function $g$ with zero
average in $X$, we will use the inequalities
\begin{equation}\label{p:conv}
 \norm f_4^2\le\sqrt{2/\eps}\norm f_2\norm{Gf}_2,\qquad
 \norm g_4^2\le\frac{\pi}{\sqrt{6\eps}\,a}\norm{Gg}_2^2 .
\end{equation}
To prove~\eqref{p:conv}, we first use the usual transverse area
measure in cell units and the normalized measure in $X$. For $f$
we take only the axial frequency $k=0$, and for $g$ all frequencies
$k\ne0$. Let $\omega_k(\xi)=(|\xi|^2+k^2a^2+\beta^2)^{-1}$ on the
corresponding frequencies and zero elsewhere. Here $\xi$ denotes
the transverse Fourier variable and $\beta$ an auxiliary parameter.

By Plancherel's theorem it suffices to estimate the $L^2$ norm of
the Fourier transform of the tensor square. Applying the
Cauchy--Schwarz inequality to the convolution, we bound the
square of its absolute value by $\omega*\omega$ times the convolution of
the squared Fourier amplitudes, each multiplied by $\omega^{-1}$ on
the indicated frequencies. By the Cauchy--Schwarz inequality
again, the first factor is bounded by the integral of $\omega^2$,
which, with measure $d\xi/(2\pi)^2$ and summation in $k$, is
$\sum_k 1/[4\pi(k^2a^2+\beta^2)]$. The integral of the second
factor is the square of $\norm{Gf}_2^2+\beta^2\norm f_2^2$ in
the above measure, and similarly for $g$.

Returning to our normalized measure in the transverse variables
introduces a factor $\sqrt{2\pi/\eps}$ in the constant for the
squared $L^4$ norm. Minimizing in $\beta>0$ for $k=0$ and
taking $\beta=0$ for $k\ne0$, we obtain~\eqref{p:conv}.
On the other hand, since $J\le J_0 W$, the angular Poincar\'e inequalities give
\begin{equation*}
 \norm{W^3p}_2\le\frac{J_0}{b-\eps}\norm{W^4Gp}_2,\qquad
 \norm q_2\le\frac{J_0}{b}\norm{WG(q\ex)}_2 .
\end{equation*}
Applying~\eqref{p:conv} to $W^3p$, $q$ and $W^2w$ and using the above
estimate for the gradient of a weighted function, we obtain~\eqref{p:l4}.

We next estimate the terms involving $u$. Since $u$ need not
vanish at the wall, we use~\eqref{p:meantrace} to obtain
\begin{equation*}
 \norm{u}_{\infty,J\ge1}\le
 \sqrt{(\log J_0+1/2)/\eps}\,\norm{Wu'}_2,\qquad
 \norm{u}_{4,J<1}\le(4\eps^3)^{-1/4}\norm{Wu'}_2 .
\end{equation*}
Here in the second inequality we have integrated the square of
$-\log J$ with respect to $J\,dJ$. On $J\ge1$ we use the first
inequality together with the $L^2$ estimates for $W^3p$ and $W^2w$,
the latter following from the Poincar\'e inequality in $X$. On
$J<1$ we use H\"older's inequality and~\eqref{p:l4}. Adding the
squares of the estimates on the two regions, we obtain
\begin{equation}\label{p:productmean}
 \norm{Wup}_2\le9.9\norm{Wu'}_2\norm{W^4Gp}_2,\qquad
 \norm{W^2uw}_2\le7.9\norm{Wu'}_2\norm{W^2Gw}_2 .
\end{equation}
For instance, the constant $9.9$ in the first inequality is an
upper bound for the Euclidean norm of
$\big(\sqrt{(\log J_0+1/2)/\eps}\,J_0/(b-\eps),
          2.58(4\eps^3)^{-1/4}\big)$.

We are now ready to estimate $\B(v,v)$. We first consider test
functions independent of $X$. In this case only the transverse
components of the advecting velocity contribute, and the mixed
terms between the axial average and the wave vanish after integration
in $X$. By H\"older's inequality, \eqref{p:l4} and~\eqref{p:productmean}, the
norms of the restrictions of $\B(v,v)$ to the transverse and axial test
functions are bounded, respectively, by
\begin{align*}
 &2.58^2\norm{W^4Gp}_2^2+2.12^2\norm{W^2Gw}_2^2\,,\\
 &\norm{W^4Gp}_2\big(2.58\cdot2.46\norm{WG(q\ex)}_2+9.9\norm{Wu'}_2\big)
       +2.12^2\norm{W^2Gw}_2^2\,.
\end{align*}
By~\eqref{p:trial}, the sum of the squares of the three gradient norms
of the axial average is precisely $\xt{v-w}^2$. Thus by the Cauchy--Schwarz
inequality the product in the second line is at most
$\tfrac12\sqrt{(2.58\cdot2.46)^2+9.9^2}\,\xt{v-w}^2$.
Thus the Euclidean norm of the two bounds is at most
$9(\xt{v-w}^2+\norm{W^2Gw}_2^2)\le9\xt v^2$.

For test functions of zero axial average, the tensor square of the
axial average of $v$ makes no contribution. Estimating the mixed terms
in both orders and the tensor square of $w$ as above, we obtain the bound
\begin{equation*}
 \begin{aligned}
 &2\sqrt{(2.58\cdot2.12)^2+(2.46\cdot2.12)^2+7.9^2}\,
               \xt{v-w}\norm{W^2Gw}_2+2.12^2\norm{W^2Gw}_2^2\\
 &\qquad \le 13.5\big(\xt{v-w}^2+\norm{W^2Gw}_2^2\big)\le13.5\xt v^2 .
 \end{aligned}
\end{equation*}
Since the two parts of the test function are orthogonal in $\E$,
the first inequality in~\eqref{p:quad} follows from $\sqrt{9^2+13.5^2}<17$.
\end{proof}

\subsection{Existence of a solution on the rescaled domain}
We now use the inverse obtained at $(v_0,s_0)$ to correct the
approximate solution $(v_*,s_*)$. The latter satisfies
$\Phi(v_*)=0$. For the residual and the differences of the
derivatives with respect to $v$ and $s$, respectively, we will
verify the following estimates
\begin{equation}\label{p:defects}
\begin{aligned}
 \dual{\F_0(v_*,s_*)}&<2.01\cdot10^{-18},\\
 \norm{D_v\F_0(v_*,s_*)-D_v\F_0(v_0,s_0)}_{\X\to\E^*}
        &<5.69\cdot10^{-8},\\
 \dual{\partial_X(w_*-w_0)}&<1.12\cdot10^{-8}.
\end{aligned}
\end{equation}
We emphasize that in the second inequality we have varied $s$ as
well as $v$. All terms involving the unbounded shear of the laminar
flow cancel in the difference.

\begin{proposition}\label{p:fixedpoint}
Under~\eqref{p:energy-inv}, \eqref{p:allrows}, \eqref{p:pivotdata} and
\eqref{p:defects}, at $a_0$ and for all sufficiently large $T$, either
choice in~\eqref{p:finite} has a solution in the ball
\begin{equation}\label{p:ball}
 \Phi(v)=0,\qquad
 \norm{(v-v_*,s-s_*)}_{\D}\le r_0=10^{-12}.
\end{equation}
The distance to the boundary of this ball is bounded below uniformly.
On the ball one has the stability inequality
\begin{equation}\label{p:stability}
 \norm{(v_1-v_2,s_1-s_2)}_{\D}
   \le C_2\dual{\F_T(v_1,s_1)-\F_T(v_2,s_2)}
\end{equation}
with $C_2$ independent of $T$.
\end{proposition}
\begin{proof}
We apply Lemma~\ref{lem:correction} on $\D$ equipped
with the norm~$\norm{\cdot}_{\D}$, taking
\begin{equation*}
 F(h,\tau)=\F_T(v_*+h,s_*+\tau),\qquad A=\Lp\,.
\end{equation*}
We first consider $\F_0$. Since $\Phi(h)=0$, the rank-one term
in~\eqref{p:Adef} vanishes. By~\eqref{p:defects}, the norm of the
constant term is less than $2.01\cdot10^{-18}$. Since
$64|\tau|\le\norm{(h,\tau)}_{\D}$, the norm of the difference between
the derivative at the origin and $\Lp$ is at most
\begin{equation*}
 5.69\cdot10^{-8}+\frac{1.12\cdot10^{-8}}{64}=5.7075\cdot10^{-8}.
\end{equation*}

By the first inequality in~\eqref{p:quad} and polarization in
the Hilbert space $\X$, the symmetric bilinear form in the two
velocities has norm at most $17$. The remaining quadratic term is
$\tau\partial_X w_h$, where $w_h$ denotes the wave part of $h$.
By the second inequality in~\eqref{p:quad}, its symmetrization
has norm at most $1.28/64$. Thus the bilinear term has norm at most
$17+1.28/64=17.02$. Recalling that $\norm{\Lp^{-1}}\le330000$ and
$r_0=10^{-12}$, we obtain~\eqref{eq:commonball} since
\begin{equation}\label{p:newtonbounds}
 \begin{aligned}
 330000\big(2.01\cdot10^{-18}+5.7075\cdot10^{-8}r_0+17.02r_0^2\big)
    &<6.83\cdot10^{-13}<r_0,\\
 330000\big(5.7075\cdot10^{-8}+2\cdot17.02r_0\big)&<0.019 .
 \end{aligned}
\end{equation}
Finally, for prescribed flux, the additional term in~\eqref{p:finite}
is the product of two linear maps. By the proof of
Lemma~\ref{p:pressurelemma}, the product of their norms is
$O(T^{-2})$. Since the norm of the approximate solution is
independent of $T$ for $T$ sufficiently large, expanding this
product about $(v_*,s_*)$ changes the bounds for the constant,
linear and bilinear terms by $O(T^{-2})$. In view of the strict
inequalities in~\eqref{p:newtonbounds}, for either choice of
$\varkappa$ the solution stays a uniform positive distance from
the boundary of the ball for all sufficiently large $T$. For such $T$
the contraction constant is less than $0.019$, so by~\eqref{eq:commonstability}
we may take $C_2=330000/(1-0.019)$ in~\eqref{p:stability}.
\end{proof}

\section{Estimates for the linearized equation in the pipe}\label{p:sec:ext}

In this section we prove~\eqref{p:energy-inv}. Let us first consider the term
$S\phi\partial_X v$ in the linearized equation. If we take $v$ as a
test function, this term vanishes upon integration in $X$. On the
other hand, testing against an axial primitive of the wave, with a
suitable choice of the sign on either side of the circle, we obtain a
positive term containing $|\phi||w|^2$. This is particularly useful
near the wall, since $|\phi|$ is of the order of $J^2$ for large $J$.

For the axial average the difficulty comes from the term $SJp_y\ex$.
In fact, the shear enters only the axial component of the equation
for the average. We shall first use the transverse components to
obtain a weighted estimate of $p$ and then estimate the term
$SJp_y\ex$ in the axial equation. In doing so, we shall need a
finite number of Fourier coefficients of $p$ on the circle $Y=-10$.

As in~\eqref{p:decomp}, we write the reference velocity in the moving frame as
\begin{equation*}
 V_0=A\ex+f_0,\qquad A=S\phi+s_0+u_0,\qquad f_0=p_0+q_0\ex+w_0 .
\end{equation*}
We denote the axial average by a bar. Thus $\bar V_0=V_0-w_0$ and for
$v\in\X$ we have $\bar v=v-w=p+(q+u)\ex$. For any interval
$I\subset[Y_l,Y_u]$ we introduce
\begin{equation}\label{p:localI}
 \mathcal I_I(v,z)=\int_I J\av{
 Gv:Gz+((GV_0)v)\cdot z+((Gv)V_0)\cdot(z-v)}\,dY .
\end{equation}
Since $V_0$ is divergence free and its normal component vanishes on the
wall, the integral of $((Gv)V_0)\cdot v$ over the whole pipe is zero.
Thus $\mathcal I_{[Y_l,Y_u]}(v,z)=(\A v)z-1000\Phi(v)\Phi(z)$.
We have subtracted this integral before dividing the pipe into
subdomains to avoid the boundary integrals at their interfaces.

Let $K_X=-\partial_X^{-1}$ on the waves, i.e., the Fourier multiplier
$\ii/k$ at the axial frequency $k\ne0$. Then the integral in $X$ of
$\partial_Xw\cdot K_Xw$ is equal to that of $|w|^2$. Accordingly,
we take $z=v-K_Xw/2$ on $[-10,-4]$ and $z=v+K_Xw/2$ on
$[4,Y_u]$. On $[-4,4]$ we keep $\bar v$ unchanged and join the two wave
parts by a divergence-free field such that $\Phi(z)=\Phi(v)$. We
give the construction in Section~\ref{p:sec:compact}.

We shall estimate the wave for $|Y|\ge4$ and the axial average for
$Y\notin[-10,6]$. To specify the terms left over, we denote
$I_0=[-10,-4]\cup[4,6]$ and
\begin{equation}\label{p:compactform}
\begin{aligned}
 \CP(v)={}&\mathcal I_{[-4,4]}(v,z)+1000\Phi(v)^2\\
 &+\int_{I_0} J\av{\tfrac{15}{16}|G\bar v|^2+
                ((G\bar V_0)\bar v)\cdot \bar v-.002|\bar v|^2}\,dY .
\end{aligned}
\end{equation}
We denote by $X_c^2$ the sum of the integrals of $|G\bar v|^2$ on
$[-10,6]$ and $|Gw|^2$ on $[-4,4]$ with respect to the usual measure
in the cell. On these intervals $W=1$. Let $p^{(n)}$ be the complex
Fourier coefficient of $p$ at the angular frequency $nb$. The
measurements $P_e$ needed in the following proposition are given by
\begin{equation}\label{p:exteriorrows}
 t^2=\sum_{1\le |n|\le40}
      \frac{|p_y^{(n)}(-10)|^2+|p_z^{(n)}(-10)|^2}{|n|^3},\qquad
 |P_e v|^2=7500^2t^2+\frac{|u(-10)|^2}{16}+\frac{|u(6)|^2}{256}.
\end{equation}
In view of~\eqref{p:symmetry}, each positive $n$ gives two real
coefficients. Together with the two values of $u$, we have $82$
measurements.

\begin{proposition}\label{p:exteriorbound}
Under the bounds in Table~\ref{p:tab:ext} and~\eqref{p:extfourier}, for
$a\ge25/32$ and all sufficiently large $T$, the test extends through
$\Om=[Y_l,-10]$ so that
\begin{equation}\label{p:extprop}
 (\A v)z+|P_e v|^2
 \ge \CP(v)+\tfrac1{16}(\xt v^2-X_c^2)-3800\,\dual{\A v}\xt v-3\dual{\A v}^2 .
\end{equation}
The test norm on the exterior portions is bounded by $2.2$ times the
corresponding trial norm.
\end{proposition}

\begin{table}[htbp]
\centering
\caption{Upper bounds on the reference velocity.}\label{p:tab:ext}
\setlength{\tabcolsep}{4pt}

\begin{tabular}{lrrrrrrr}
\toprule
$Y$ & $|s_0+u_0|$ & $|u_0'|$ & $|q_0|$ & $|p_0|$ & $|G(p_0+q_0\ex)|$ & $|w_0|$ & $|Gw_0|$\\
\midrule
$[-10,-4]$ &130&10&70&.35&75&.125&.25\\
$[4,6]$ &130&10&10&.35&10&.125&.25\\
$[6,Y_u]$&130&.1&10&.35&.01&.125&.01\\
$\Om$&130&.15&12&.025&12&.00005&.0002\\
\bottomrule
\end{tabular}
\end{table}

In addition to Table~\ref{p:tab:ext}, on $\Om$ we shall use the
following estimates. Denoting by a superscript $(j)$ the $j$th
complex Fourier coefficient in $Z$, we have
\begin{equation}\label{p:extfourier}
\begin{gathered}
 J|p_0|\le .03,\qquad J\sum_j(1+|j|)|p_0^{(j)}|\le.055,\qquad
 W^2|w_0|\le .00005,\qquad W^4 |Gw_0|\le .0002,\\
 \sum_j(1+|j|)|(G(q_0\ex))^{(j)}|\le24,\qquad
 \sum_j |j|\,|(G(q_0\ex))^{(j)}|\le12 .
\end{gathered}
\end{equation}
Here $G(q_0\ex)$ includes the angular derivative of $q_0$. All these
estimates are for the full reference field. We refer to
Section~\ref{p:sec:checks} for their verification.

\subsection{Estimate of the wave on the adjacent intervals}
We first consider $[-10,-4]$ and $[4,Y_u]$, where $z=\bar v+B_0w$ with
$B_0=I+\eta K_X$ and $\eta=\sgn(Y)/2$. Since the nonzero axial
frequencies have modulus at least $25/32$, the norms of $B_0$ and
$\eta K_X$ on each such harmonic are bounded by $1.19$ and $.64$,
respectively. We claim that for each $Y$
the horizontal average in~\eqref{p:localI} is bounded from below by
\begin{equation}\label{p:middle}
 \av{\tfrac{15}{16}|G\bar v|^2+((G\bar V_0)\bar v)\cdot \bar v-.002|\bar v|^2}
 +\av{\tfrac{15}{16}|Gw|^2+4|\phi||w|^2}.
\end{equation}
Indeed, by the skew symmetry of $K_X$, the integral of
$Gw:\eta K_XGw$ in $X$ is zero. Since $A+q_0$ is independent of $X$,
integrating by parts in $X$ we obtain
$\eta\av{(A+q_0)|w|^2}$ from the axial transport. By our choice of
$\eta$, the coefficient of $|w|^2$ is bounded from below by
$(S|\phi|-130-\norm{q_0}_\infty)/2$.

Let us estimate the remaining terms. In the following calculation
the norms without subscripts are in the horizontal variables.
By the Cauchy--Schwarz inequality applied to $w_x$ and $w_y$, the
absolute value of the term containing $A'w_y$ is bounded by
$.595|A'|\norm w^2$. The other terms in $\av{((GV_0)w)\cdot B_0w}$
are bounded by $1.19(\norm{G(p_0+q_0\ex)}_\infty+\norm{Gw_0}_\infty)\norm w^2$. As $w$ has zero axial
average, only $Gw_0$ enters the two terms containing both $\bar v$ and $w$
in $\av{((GV_0)v)\cdot z}$. By Table~\ref{p:tab:ext} their sum is
bounded in absolute value by $2.19\norm{Gw_0}_\infty\norm{\bar v}\norm w\le
.002\norm{\bar v}^2+38\norm w^2$. Similarly, in the transport by $p_0+w_0$
against $\eta K_Xw$, the term containing $G\bar v$ involves only $w_0$.
By Young's inequality we can bound this transport by
$(\norm{G\bar v}^2+\norm{Gw}^2)/16$ plus a multiple of $\norm w^2$
with coefficient
\begin{equation*}
 4(.64)^2\big(\norm{w_0}_\infty^2+(\norm{p_0}_\infty+\norm{w_0}_\infty)^2\big)<.4 .
\end{equation*}
It follows that, after subtracting $4|\phi|$, the coefficient of
$\norm w^2$ is at least
\begin{equation*}
 101|\phi|-\tfrac12(130+\norm{q_0}_\infty)
        -.6(210J+10)-1.2(\norm{G(p_0+q_0\ex)}_\infty+.25)-39 .
\end{equation*}
Using the bounds on the respective intervals, we see that this
quantity is positive at $Y=-4$ and $Y=4$. Since
$|\phi|=|1-J^2|/(2\eps)$, it increases as we move away from
$[-4,4]$ on either side. This proves~\eqref{p:middle}.

For $6\le Y\le Y_u$, we can also estimate the axial average in
\eqref{p:middle}. Indeed, $J\le2/11$ and the squares of the angular
gaps for both $p$ and $q$ are at least $56.25$. Since $p_y$ has zero
angular average, $A'p_y$ pairs only with $q$, and this term is
bounded by $(210J+.1)(|p|^2+q^2)/2$ upon averaging. The remaining
negative terms are bounded by $.012|\bar v|^2$. Since $J(6)=2/11$, we have
\begin{equation*}
 \int_6^{Y_u}J |u|^2\,dY
 \le \frac{J(6)^2}{\eps}|u(6)|^2+
      \frac{J(6)^2}{2\eps^2}\int_6^{Y_u}J |u'|^2\,dY .
\end{equation*}
In fact, writing $u(Y)=u(6)+\int_6^Y u'$, we obtain the factor
$\eps^{-1}\log(J(6)/J)$ for the square of the integral by the
Cauchy--Schwarz inequality. Integrating against $J\,dY$ gives the
above estimate. Thus, adding $|u(6)|^2/256$ in~\eqref{p:exteriorrows},
we obtain at least half the Dirichlet integral of $\bar v$ on $[6,Y_u]$.

\subsection{A weighted estimate for the exterior roll}
It remains to consider $\Om=[Y_l,-10]$, whose length tends to
infinity with $T$. Until the end of the proof of Proposition~\ref{p:exteriorbound}
the norms $\xt v$ and $\dual{\A v}$ are taken on the whole pipe. Unless otherwise
specified, the $L^2$ norms are taken on $\Om$. We shall also use the norm
\begin{equation*}
 P_-=\left(\sum_{n\ne0}|n|^{-4}\norm{W^4 Gp^{(n)}}_2^2\right)^{1/2}.
\end{equation*}
Here and below $Gp^{(n)}$ includes the derivatives of the angular
exponential and of the moving frame. To see the reason for introducing
$P_-$, consider the integral of $SJp_y W^2q$. In estimating $p_y$
and $q$ by their angular derivatives, we gain two factors of
$|n|^{-1}$ at the expense of two factors of $J$. Since $J=J_0W$
on $\Om$, this gives a bound in terms of $P_-$ and
$\norm{WG(q\ex)}_2$. In particular, for large $|n|$ we can estimate
the contribution of the boundary values at $Y=-10$ without measuring
them separately.

\begin{lemma}\label{p:roll}
For large $T$ one has
\begin{equation}\label{p:rollineq}
 \begin{aligned}
 \norm{W^4Gp}_2&\le1.94\dual{\A v}+1.86\norm{Gp}_2+.00005\norm{W^2\sqrt{|\phi|}\,w}_2,\\
 1500 P_-&\le3140\dual{\A v}+6400 t+1.06\norm{Gp}_2+.08\norm{W^2\sqrt{|\phi|}\,w}_2 .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
We first prove a weighted inequality for the diffusion term when
both boundary values vanish. Let $h$ be a transverse solenoidal
field of zero angular mean vanishing at both ends of $\Om$. Writing
$h_y=J^{-1}\partial_Z\psi$, $h_z=-\partial_Y\psi$, we have
$\psi=\psi'=0$ at the two ends for each nonzero angular harmonic.
In order to obtain the weight $W^8$ in the Dirichlet integral and
keep the test function divergence free, we multiply the
streamfunction by $W^8$. For the field $z$ corresponding to
$W^8\psi$, we claim that
\begin{equation}\label{p:clamp}
 \int_{\Om}J\av{Gh:Gz}\,dY
 \ge .56\norm{W^4Gh}_2\norm{W^{-4}Gz}_2 .
\end{equation}
To prove this, let $m=11|n|\ge11$ be the physical angular order.
In the variable $t_0=\log(J/\eps)$ we set $g=W^4\psi/(J/\eps)$.
Since both traces vanish, we may extend $g$ by zero to the whole
line. The gradient of $h$ is a rotation of the Hessian of $\psi$.
For positive angular order, including the weight and the change of
measure, the three entries of this Hessian are proportional to
\begin{equation*}
 (\partial_{t_0}-4)(\partial_{t_0}-3)g,\quad
 \ii m(\partial_{t_0}-4)g,\quad (\partial_{t_0}-3-m^2)g .
\end{equation*}
For $W^{-4}Gz$ the same expressions hold with $-4,-3$ replaced by
$4,5$, respectively. Taking the Fourier transform in $t_0$, counting
the mixed entry twice, we obtain for
$\norm{W^4Gh}_2^2$, $\norm{W^{-4}Gz}_2^2$ and the real part of the
pairing the respective multipliers, up to a common positive factor,
\begin{equation*}
 \begin{aligned}
 X(\xi)&=\xi^4+(2m^2+26)\xi^2+m^4+38m^2+153,\\
 E(\xi)&=\xi^4+(2m^2+42)\xi^2+m^4+22m^2+425,\\
 D(\xi)&=\xi^4+(2m^2-94)\xi^2+(m^2-9)(m^2-25).
 \end{aligned}
\end{equation*}
The last expression can also be obtained by integrating by parts
twice and taking the product of the two Laplacians, since the
streamfunctions and their first derivatives vanish at the endpoints.
For $m\ge11$ we have
$D-.28(X+E)\ge .44\xi^4-6.56\xi^2+350>0$. By Plancherel's identity and
the arithmetic-geometric mean inequality, this gives~\eqref{p:clamp}
for a single harmonic as well as for their sum.

We next take care of the boundary values of $p$ at $Y=-10$. It is
convenient to extend them first to the whole exterior of this circle.
We choose the extension to be orthogonal in the Dirichlet inner
product to the fields with zero boundary values. Thus it will give
no contribution to the diffusion term when tested against such
fields. For $m=11|n|$, we denote $l=m-1$, $j=m+1$, $r=J/J_0$ and
\begin{equation*}
 a_1=p_y^{(n)}(-10)/(\ii\sgn n),\quad a_2=p_z^{(n)}(-10),\qquad
 \alpha=a_1+a_2,\quad \beta_0=a_1-a_2 .
\end{equation*}
The desired extension $p_\infty$ is given by the decaying biharmonic
streamfunction
\begin{equation*}
 \psi=(J_0/\eps)\big[(a_1/m-\alpha/2)r^{-m}
                             +(\alpha/2)r^{2-m}\big]
\end{equation*}
Indeed, its velocity at $r=1$ has the prescribed values. For any
compactly supported solenoidal field vanishing at $r=1$, the
orthogonality follows by integration by parts twice. By a cutoff
argument as below, it holds also for decaying fields with zero
boundary values, in particular for the difference of $p_\infty$
and $p$ extended by zero past the wall.

To compute the energy of $p_\infty$, we take the sum and difference
of its components in the convention of $a_1,a_2$. They are
$\alpha r^{-l}$ and $(\beta_0-l\alpha)r^{-j}+l\alpha r^{-l}$,
respectively. In these variables the angular derivative including
the frame rotation is diagonal, with gaps $l,j$. For two powers
$r^{-d_1},r^{-d_2}$ with gap $k$, the gradient inner product with
weight $r^s$ on each gradient is
$(d_1d_2+k^2)/(d_1+d_2-2s)$ up to the factor $\eps/2$. Hence for
$s=0$ we obtain, by the above orthogonality,
\begin{equation}\label{p:extensionE}
 E_n=\frac\eps2(3l|\alpha|^2+j|\beta_0|^2)
 \le3b|n|\big(|a_1|^2+|a_2|^2\big),\qquad
 \sum_n E_n\le \norm{Gp}_2^2 .
\end{equation}
For $s=4$, omitting the same factor $\eps/2$, the matrix in
$(\alpha,\beta_0)$ is given by
\begin{equation*}
 \begin{pmatrix}
 \dfrac{l^2(3l^2-7l+34)}{(l-2)(l-3)(l-4)}
    &\dfrac{4l(l+2)}{(l-2)(l-3)}\\[5pt]
 \dfrac{4l(l+2)}{(l-2)(l-3)}&\dfrac{(l+2)^2}{l-2}
 \end{pmatrix}.
\end{equation*}
Dividing the two row sums by $3l$ and $j$, respectively, we obtain
two decreasing functions of $l$ for $l\ge10$. For instance, the
first one is $1+(24z^2+140z+216)/(3z(z+1)(z+2))$ with $z=l-4$.
Both are less than $1.71^2$ at $l=10$ and $1.011^2$ at $l=450$.
Thus by~\eqref{p:extensionE}, on the whole exterior of the circle, we have
\begin{align*}
 \norm{W^4Gp_\infty}_2&\le 1.71\norm{Gp}_{2,\Om},\\
 \left(\sum_{n\ne0}|n|^{-4}\norm{W^4G(p_\infty)^{(n)}}_2^2\right)^{1/2}
 &\le1.71\sqrt{3b}\,t+\frac{1.011}{41^2}\norm{Gp}_{2,\Om}.
\end{align*}
In the second estimate we used the definition of $t$
in~\eqref{p:exteriorrows} for $1\le|n|\le40$ and the fact that
$m-1\ge450$ for $|n|\ge41$.

To obtain an extension vanishing at the wall, we multiply the
streamfunction by a smooth function of $J/T$ equal to one for
$J/T\le1/2$ and zero for $J/T\ge3/4$. Since its first two derivatives
with respect to $r$ are $O(r^{-1})$ and $O(r^{-2})$, the weighted
Dirichlet integral of the difference on each harmonic is bounded by
\begin{equation*}
 C_3\eps m^4(|\alpha|^2+|\beta_0|^2)
 \int_{T/(2J_0)}^\infty r^{8-2(m-1)}\frac{dr}{r}.
\end{equation*}
Dividing by $E_n$ in~\eqref{p:extensionE}, we see that the quotient
tends to zero uniformly in $m\ge11$. Thus the two bounds for the
extension change by at most $o(1)\norm{Gp}_2$. By orthogonality the diffusion
term of the modified extension against a test with zero boundary
values is bounded by $o(1)\norm{Gp}_2$ times the weighted test norm.

We can now apply~\eqref{p:clamp} to the difference of $p$ and the
modified extension. Extending the corresponding test function by
zero outside $\Om$, we have $\Phi(z)=0$. Since $z$ is transverse
and independent of $X$, only the products of $p_0,p$ and of $w_0,w$
remain in the convection terms of $(\A v)z$. Integrating by parts
to put the derivative on $z$, we can bound the contribution of
$w_0,w$ for a unit test by $2\norm{W^4 |w_0|\,|w|}_2\le .000025 \norm{W^2\sqrt{|\phi|}\,w}_2$,
where we used~\eqref{p:extfourier} and $|\phi|\ge16 W^2$ on $\Om$.

By~\eqref{p:extfourier} and the angular gap $(b-\eps)|n|/J$, the contribution
of $p_0,p$ is at most $2(.03)\norm{W^4Gp}_2/(b-\eps)$, where $b-\eps=15/11$.
To obtain the estimate for $P_-$, we multiply the
inequality for the $k$th harmonic by $|k|^{-2}$ before taking the
square sum. For the product of $p^{(n)}$ and $p_0^{(k-n)}$, after using the
angular gap for $p^{(n)}$ and taking out the weight $|n|^{-2}$, we are
left with $|n|/|k|^2\le1+|k-n|$ for $n,k\ne0$. Thus by Young's
inequality in the angular index at each $Y$ and~\eqref{p:extfourier},
the bound becomes $2(.055)P_-/(b-\eps)$. The test functions belonging to
different angular harmonics are orthogonal in $\E$. Hence the square
sum of the norms of the restrictions of $\A v$ to these harmonics is
bounded by $\dual{\A v}^2$, with or without the multiplier. Combining
the above estimates with those of the extension, we have
\begin{equation*}
 \begin{aligned}
 \left(.56-\frac{.06}{b-\eps}\right)\norm{W^4Gp}_2
 &\le\dual{\A v}+.000025 \norm{W^2\sqrt{|\phi|}\,w}_2+(.56\cdot1.71+o(1))\norm{Gp}_2,\\
 \left(.56-\frac{.11}{b-\eps}\right)P_-
 &\le\dual{\A v}+.000025 \norm{W^2\sqrt{|\phi|}\,w}_2
   \\
 &\quad +.56\big(1.71\sqrt{3b}\,t+1.011 \norm{Gp}_2/41^2\big)+o(1)\norm{Gp}_2 .
 \end{aligned}
\end{equation*}
Since there is a strict margin in both estimates, we
obtain~\eqref{p:rollineq} for all sufficiently large $T$.
\end{proof}

\subsection{The estimate on the outer interval}
\begin{proof}[Proof of Proposition~\ref{p:exteriorbound}]
We return to the construction of the test function on $\Om$. To estimate
the axial component of the average we put
\begin{equation*}
 U_1^2=\norm{WG(q\ex)}_2^2+\norm{Wu'}_2^2+|u(-10)/4|^2 .
\end{equation*}
We would like to obtain the first two terms from the diffusion.
For $q$ we can estimate the term arising from
differentiating $W^2$ by the angular Poincar\'e inequality. For $u$
we have no such inequality, but we are free to prescribe the
derivative of the test function since its value at the wall is
arbitrary. Thus we take
\begin{equation*}
 \bar z=p+(W^2 q+z_u)\ex,\qquad z_u(0)=0,\qquad z_u'=W^2u'.
\end{equation*}
Here $z_u'=W^2u'$ also holds between $-10$ and $0$, where $W=1$.
In view of $u(0)=0$, we have $\bar z=\bar v$ at $Y=-10$. Using the
angular gap $b/J$ for $q$ and $2\eps/b<.182$, we see that the norm
of $\bar z$ in~\eqref{p:test} is at most $1.19$ times that of $\bar v$
in~\eqref{p:trial}.

Let us first estimate the part $\mathcal I_{\Om}^{\rm mean}$
of~\eqref{p:localI} obtained by replacing $v,z,V_0$ by
$\bar v,\bar z,\bar V_0$, respectively. The diffusion term for $p$ is
$\norm{Gp}_2^2$. Integrating $((Gp_0)p)\cdot p$ by parts and using
\eqref{p:extfourier}, we bound the integral in the interior by
$.03\norm{Gp}_2^2/(b-\eps)$. The same bound holds for the boundary integral.
Indeed, since $p(Y_l)=0$, we have
\begin{equation*}
 \av{|p(-10)|^2}\le 2\int_{\Om}\av{|p||\partial_Yp|}\dd Y
      \le \norm{Gp}_2^2/(b-\eps) .
\end{equation*}
In the last inequality we used the angular gap and twice the
product of the norms of the radial and angular derivatives.

Similarly, estimating the term containing $W'$ by the two derivatives
of $q$, we find that the diffusion term for $q$ is bounded from
below by $(1-\eps/b)\norm{WG(q\ex)}_2^2$. The one for $u$ is precisely $\norm{Wu'}_2^2$.
Our choice of $z_u$ also gives a cancellation in the transport
term. In fact, integrating $(p_0\cdot\nabla q)(z_u-u)$ by parts and
using $(z_u-u)'=(W^2-1)u'$, we obtain the opposite of the other
term containing both $q$ and $u$. There is no boundary contribution
since $z_u=u$ at $-10$ and $(p_0)_y=0$ at the wall. For the term
quadratic in $q$, integration by parts gives $-W W'(p_0)_y q^2$, whose
integral is bounded in absolute value by $\eps\cdot.03 \norm{WG(q\ex)}_2^2/b^2$.

We now use Lemma~\ref{p:roll} to estimate the remaining term
\begin{equation*}
 \int_{\Om} J\av{(A'p_y+p\cdot\nabla q_0)(W^2q+z_u)}\dd Y .
\end{equation*}
Using the angular gaps for both $p$ and $q$ as explained before
Lemma~\ref{p:roll}, we bound the part containing $W^2q$ by
\begin{equation*}
 \frac{S J_0^3+J_0^2(.15+24)}{(b-\eps)b}P_- \norm{WG(q\ex)}_2 .
\end{equation*}
Indeed, for $A'$ we use $|A'|\le SJ+.15$. In the term containing
$\nabla q_0$, the $n$th harmonic of $p$ can pair with the $j$th
harmonic of $q$. We use $|n|/|j|\le1+|j-n|$ and the bound for
$G(q_0\ex)$ in~\eqref{p:extfourier}. For the part containing $z_u$,
the integral of $A'p_yz_u$ vanishes by angular averaging. Since
$z_u'=W^2u'$, the Cauchy--Schwarz inequality gives
\begin{equation*}
 |z_u|\le |u(-10)|+W \norm{Wu'}_2/\sqrt{2\eps},\qquad
 \int_{\Om}J^3 W^{-6}\dd Y\le J_0^4/(2\eps).
\end{equation*}
Now $p^{(n)}$ pairs only with the harmonic of index $-n$ in $\nabla q_0$.
Thus by the last inequality in~\eqref{p:extfourier} we can bound this
part by
\begin{equation*}
 \frac{12J_0^2}{(b-\eps)\sqrt{2\eps}}\,
       P_-\left(|u(-10)|+\norm{Wu'}_2/\sqrt{2\eps}\right).
\end{equation*}
The Euclidean norm of the three coefficients multiplying
$P_-\norm{WG(q\ex)}_2$, $P_-\norm{Wu'}_2$ and $P_-|u(-10)|/4$
is less than $1500$. Putting these estimates together, we obtain
\begin{equation}\label{p:outermean}
 \mathcal I_{\Om}^{\rm mean}\ge
 .95\norm{Gp}_2^2+.90 \norm{WG(q\ex)}_2^2+\norm{Wu'}_2^2-1500 P_- U_1 .
\end{equation}

Next, for the wave, we would like to multiply the test $B_0w$ at
$Y=-10$ by $W^4$. This introduces a nonzero divergence, which we can
cancel by adding an axial component. In order that this component
vanish at $Y=-10$, we need the derivative of the weight to vanish
there. Recall that $W=J/J_0$ on $\Om$. We modify this weight near $-10$ by taking
\begin{equation*}
 \widetilde W=
 \begin{cases}
   1+2(W-1)^2,&1\le W\le5/4,\\
   W-1/8,&W\ge5/4 .
 \end{cases}
\end{equation*}
With $B_0=I-K_X/2$ as on $[-10,-4]$, we take
\begin{equation*}
 z_w=\widetilde W^4 B_0w-\ex\partial_X^{-1}(\widetilde W^4)' B_0 w_y .
\end{equation*}
Indeed, the divergence of the first term is $(\widetilde W^4)'B_0w_y$.
The second term cancels it and vanishes both at $-10$ and at the
wall. Thus $z=\bar z+z_w$ agrees with the previous test at $-10$.
Since $\widetilde W$ is $C^1$ and piecewise smooth, we have
\begin{equation*}
 .89W\le \widetilde W\le W,\qquad
 |(\widetilde W^4)'|\le.231\widetilde W^4,\qquad |(\widetilde W^4)''|\le.094\widetilde W^4 ,
\end{equation*}
where we used $|\widetilde W'|\le 3/52$ and $|\widetilde W''|\le4(3/52)^2$. It follows
that for each $Y$ we have, in the horizontal variables,
\begin{equation}\label{p:wavetest}
 \begin{aligned}
 \norm{z_w}&\le1.55\widetilde W^4\norm w,\qquad
 \norm{z_w-w}\le2.55\widetilde W^4\norm w ,\\
 \norm{Gz_w-\widetilde W^4 B_0 Gw}
   &\le \widetilde W^4(.355\norm{Gw}+.45\norm w).
 \end{aligned}
\end{equation}
In the last inequality we used $\norm{\partial_X^{-1} B_0}\le1.53$.
Also, by~\eqref{p:grad}, the gradient of the scalar $w_y$ differs
from the corresponding row of $Gw$ by at most $\eps |w_z|/J$,
where $\eps/J\le 3/52$. Therefore, by the Poincar\'e inequality in
$X$, we have $\norm{W^{-2}Gz_w}_2\le2.2 \norm{W^2Gw}_2$.

We now estimate~\eqref{p:localI} with $v=w$, $z=z_w$ and $V_0$
unchanged. By the skew symmetry of $K_X$ and~\eqref{p:wavetest}, the
diffusion term is bounded from below by
$.54\norm{\widetilde W^2 Gw}_2^2-.51\norm{\widetilde W^2 w}_2^2$. Since $A<0$ on $\Om$,
testing $A\partial_Xw$ against $\widetilde W^4B_0w$ gives
$\widetilde W^4|A|\norm w^2/2$ at each $Y$. For the correction in $z_w$, we
integrate by parts in $X$ and obtain an upper bound
$.231(1.19)\widetilde W^4|A|\norm{w_x}\norm{w_y}$ in absolute value.
Consequently the contribution of $A\partial_Xw$ is at least
$.362\widetilde W^4|A|\norm w^2$.

By the same calculation, the coefficient of $\widetilde W^4\norm w^2$ due
to $q_0\partial_Xw$ is bounded in absolute value by $.638\norm{q_0}_\infty$,
where we use Table~\ref{p:tab:ext}. For $A'w_y\ex$ the corresponding
bound is $(.595+.231\cdot1.53)|A'|\le.95|A'|$, and for the remaining
terms in $\av{((GV_0)w)\cdot z_w}$ it is $1.55(\norm{G(p_0+q_0\ex)}_\infty+\norm{Gw_0}_\infty)$. Finally,
by~\eqref{p:wavetest} and Young's inequality the transport by $p_0+w_0$
is bounded by $.04\norm{\widetilde W^2 Gw}_2^2+.03\norm{\widetilde W^2 w}_2^2$.

Thus the coefficient of $\widetilde W^4\norm w^2$ is bounded from below by
\begin{equation*}
 .362(210|\phi|-130)-.638\cdot12-.95(210J+.15)-1.55(12+.0002)-.54 .
\end{equation*}
At $J=J_0$ this is greater than $10|\phi|$, and the difference is
increasing for $J\ge J_0$. Recalling that $\widetilde W^4\ge.89^4 W^4$, we
obtain the following lower bound for the wave
\begin{equation*}
 .30\norm{W^2Gw}_2^2+6\norm{W^2\sqrt{|\phi|}\,w}_2^2\,.
\end{equation*}

It remains to estimate the terms containing both the axial average
and the wave. Since $\bar V_0$ is independent of $X$, only $w_0$ enters
these terms. Their sum has integrand
\begin{equation*}
 \begin{aligned}
 &((Gw_0)\bar v)\cdot z_w+((G\bar v)w_0)\cdot(z_w-w)
      +((Gw_0)w)\cdot \bar v\\
 &\hspace{50pt}+\big((Gw_0)w+(Gw)w_0\big)\cdot(\bar z-\bar v).
 \end{aligned}
\end{equation*}
In the last term we integrate by parts so that the derivative falls
on $\bar z-\bar v$. The boundary integrals vanish since $\bar z-\bar v=0$ at
$-10$ and the normal components vanish at the wall. By the angular
gaps and $|u|\le |u(-10)|+\norm{Wu'}_2/\sqrt{2\eps}$ we have
\begin{equation*}
 \begin{aligned}
 \norm{W^{-3}\bar v}_2&\le1.74\norm{Gp}_2+14.5U_1,\\
 \norm{W^{-1}G\bar v}_2&\le \norm{Gp}_2+U_1,\qquad
 \norm{W^{-1}G(\bar z-\bar v)}_2\le1.56 U_1 .
 \end{aligned}
\end{equation*}
Here we also used $\norm{W^{-3}}_2\le J_0/(2\sqrt\eps)$ in the first
inequality. Since $\sqrt{|\phi|}\ge4W$, it follows
from~\eqref{p:extfourier} and~\eqref{p:wavetest} that the absolute
value of the integral of the mixed terms is bounded by
\begin{equation*}
 \begin{aligned}
 &\bigg(\frac{2.55\cdot.0002}{4}\big(1.74\norm{Gp}_2+14.5U_1\big)
 +\frac{2.55\cdot.00005}{4}\big(\norm{Gp}_2+U_1\big)\\
 &\qquad +\frac{2\cdot.00005}{4}\,1.56U_1\bigg)\norm{W^2\sqrt{|\phi|}\,w}_2
 \le .003\big(\norm{Gp}_2+U_1\big)\norm{W^2\sqrt{|\phi|}\,w}_2\,.
 \end{aligned}
\end{equation*}

We now add the preceding estimates and the terms
$|u(-10)/4|^2+7500^2t^2$ in~\eqref{p:exteriorrows}. To estimate
$1500P_-U_1$ in~\eqref{p:outermean}, we use the second inequality
in~\eqref{p:rollineq} together with
\begin{equation*}
 \begin{aligned}
 1.06 \norm{Gp}_2 U_1&\le .60\norm{Gp}_2^2+.47U_1^2,\\
 6400t U_1&\le7500^2t^2+.20U_1^2,\\
 .08\norm{W^2\sqrt{|\phi|}\,w}_2 U_1&\le.16 \norm{W^2\sqrt{|\phi|}\,w}_2^2+.01 U_1^2 .
 \end{aligned}
\end{equation*}
The mixed terms are bounded by $.005(\norm{Gp}_2^2+U_1^2+\norm{W^2\sqrt{|\phi|}\,w}_2^2)$.
Moreover, by~\eqref{p:meantrace},
$|u(-10)|\le\sqrt{\log J_0/\eps}\,\xt v$, which gives
$3140\dual{\A v} U_1\le 3800\dual{\A v}\xt v$. Finally, by the first
inequality in~\eqref{p:rollineq} we have
\begin{equation*}
 \norm{W^4Gp}_2^2/16\le .26\norm{Gp}_2^2+3\dual{\A v}^2+.001\norm{W^2\sqrt{|\phi|}\,w}_2^2.
\end{equation*}
After subtracting $.26\norm{Gp}_2^2+.001\norm{W^2\sqrt{|\phi|}\,w}_2^2$,
the remaining positive terms are still bounded from below by
\begin{equation*}
 \tfrac1{16}\big(\norm{WG(q\ex)}_2^2+\norm{Wu'}_2^2+
          \norm{W^2Gw}_2^2+\norm{W^2\sqrt{|\phi|}\,w}_2^2\big).
\end{equation*}
Combining this with~\eqref{p:middle} and the estimate on $[6,Y_u]$, we
obtain~\eqref{p:extprop}.
\end{proof}

\subsection{The estimate near \texorpdfstring{$Y=0$}{Y=0}}\label{p:sec:compact}

In view of Proposition~\ref{p:exteriorbound}, it suffices to estimate
the form $\CP$ in~\eqref{p:compactform}. Near the circle $S\phi$ changes
sign, and we can no longer use the transport term to control the wave
as in~\eqref{p:middle}. Moreover, the dependence of $V_0$ on $X,Z$
couples the different Fourier modes of $v$. We shall first bound
$\CP$ from below by a sum of quadratic forms, each involving only one
pair of horizontal wave numbers. The Dirichlet integral then controls
all but finitely many of these forms. For each of the remaining ones
we use an expansion in Legendre polynomials in $Y$ to reduce the
estimate to a matrix inequality.

In the remainder of this section we take $a=a_0=403/512$. The measurements
are given in \file{pipe-analysis/measurements.npz}. We verify the
inequality for these measurements directly, so that no estimate of
the error in the numerical computation of eigenvectors is needed.

\begin{proposition}\label{p:compactbound}
Under the coefficient and matrix checks in this section the $3283$
real measurements $P_c$ satisfy
\begin{equation}\label{p:ineqcompact}
 \CP(v)+|P_c v|^2\ge X_c^2/16 .
\end{equation}
The complete solenoidal test has $\et z\le4\xt v$. In particular, with
the $82$ rows in~\eqref{p:exteriorrows} added, the energy
estimate~\eqref{p:energy-inv} holds.
\end{proposition}

Let us complete the construction of the test function $z$. On
$|Y|\le4$ we write $z=v+Z_v$, where $Z_v$ has zero axial average.
To join $-K_Xw/2$ and $K_Xw/2$, we first consider $\chi K_Xw$ with
$\chi=0$ for $|Y|\le3/2$ and, for $3/2<|Y|\le4$,
\begin{equation*}
 t=(|Y|-3/2)/(5/2),\qquad \chi=\sgn(Y)t^2(3/2-t).
\end{equation*}
We correct the divergence by adding a horizontal gradient. For a harmonic
with signed indices $m,n$ and $m\ne0$, let $\kappa=(ma,0,nb/J)$ and
$k=|\kappa|$. Writing $v$ for its Fourier coefficient, we take
\begin{equation}\label{p:soltest}
 Z_v=\frac{\ii\chi}{ma}v-\frac{\chi'}{ma\,k^2}\kappa v_y .
\end{equation}
Indeed, the divergence of the first term is $\ii\chi'v_y/(ma)$, and
that of the second is its opposite. Since $\chi'$ vanishes at both
ends of each transition interval, the correction vanishes there.
Thus the test agrees with the one on the adjoining intervals. It
also satisfies~\eqref{p:symmetry} and $\Phi(z)=\Phi(v)$, since
$z=v$ in a neighbourhood of $Y=0$.

We claim that on each harmonic
\begin{equation}\label{p:derZ}
 \begin{aligned}
 |Z_v|&\le\frac{|\chi|+|\chi'|/k}{|m|a}\,|v|,\\
 |GZ_v-(\ii\chi/(ma))Gv|&\le
   \frac{|\chi'|(2+3\eps/(Jk))+|\chi''|/k}{|m|a}\,|v| .
 \end{aligned}
\end{equation}
The first inequality follows immediately from~\eqref{p:soltest}.
To see the second one, we use the identities
$|(\kappa/k^2)'|=|\kappa'|/k^2\le\eps/(Jk)$ and
$v_y'=-\ii\kappa\cdot v+(\eps/J)v_y$. In differentiating the correction
in~\eqref{p:soltest}, the term coming from $-\ii\kappa\cdot v$ and
the horizontal Fourier derivatives together are bounded by
$|\chi'||v|/(|m|a)$, since
$|\kappa\cdot v|^2/k^2+|v_y|^2\le |v|^2$. The other three terms
containing $\eps/J$ come from differentiating $\kappa/k^2$, the
second term in $v_y'$ and the rotation of the frame. This
proves~\eqref{p:derZ}.

When $n=0$ and $m$ is odd, by~\eqref{p:symmetry} we have
$v_x=v_y=0$. In this case we can replace $1/k$ by zero in
\eqref{p:derZ}. In all other cases
$k\ge\min(2a,\sqrt{a^2+(b/J)^2})>1.24$ on the transition intervals.
Using $|\chi'|\le.3$, $|\chi''|\le.48$ and $\eps/J\le.3$, we see
that the second coefficient in~\eqref{p:derZ} is at most $1.55$.
Thus, by the Poincar\'e inequality in $X$,
$\norm{GZ_v}_2\le(.64+1.55/(25/32))\norm{Gw}_2$ on $[-4,4]$.
Together with Proposition~\ref{p:exteriorbound}, this gives the
desired estimate $\et z\le4\xt v$.

We next estimate $\CP(v)$. For the part obtained by testing against
$v$ itself, we need a lower bound for the strain which is independent
of $X,Z$. On each interval $[l,r]$ of \file{pipe-analysis/compact.dat}
we verify that for every $h\in\R^3$ we have pointwise
\begin{equation}\label{p:strain}
 h\cdot(GV_0)h\ge-x h_x^2-yh_y^2-z_1 h_z^2+2s_1 h_x h_y .
\end{equation}
On $I_0$ we use $\bar V_0$ in place of $V_0$ and apply the inequality
only to $\bar v$. For the terms containing $Z_v$ we use the decomposition
$V_0=A(Y)\ex+f_0$ on the two transition intervals. The columns following
$l,r$ give $x,y,z_1,s_1$ and the seven bounds
\begin{equation}\label{p:compacttable}
 \begin{gathered}
 |(f_0)_x|\le A_1,\quad |(f_0)_\perp|\le B_1,\quad
 |\partial_X(f_0)_x|\le D_1,\quad |Gf_0|\le G_1,\\
 A_-\le A\le A_+,\qquad |A'|\le D_A .
 \end{gathered}
\end{equation}
Here the subscript $\perp$ refers to the $y,z$ components. We use
these last seven columns only on the two transition intervals.

We subtract $X_c^2/16$ from $\CP(v)$ and denote by $\alpha$ the
coefficient of the Dirichlet integral left in our lower bound.
For $|Y|\le3/2$ we have $\alpha=15/16$, and on $I_0$ we have
$\alpha=14/16$ with the additional term $-.002|\bar v|^2$
in~\eqref{p:compactform}.

Consider now a transition interval. By skew symmetry the term
$(\ii\chi/(ma))Gv$ in $GZ_v$ gives zero when paired with $Gv$. Denoting
by $D_0$ an upper bound for the second coefficient
in~\eqref{p:derZ}, we can estimate the remaining term on each wave
by $|Gv|^2/16+4D_0^2|v|^2$. For the terms involving $f_0$, we first
use Young's inequality in the horizontal variables before separating
the harmonics. The transport by $(f_0)_\perp$ against $Z_v$ is
bounded by $\norm{Gv}^2/32+8B_1^2\norm{Z_v}^2$, and the term
$\av{((Gf_0)v)\cdot Z_v}$ by
$G_1\norm v^2/8+2G_1\norm{Z_v}^2$. Thus on the transition intervals
we can take $\alpha=1-3/32-1/16$.

For $Y\in[l,r]$, we denote $J_-=J(r)$, $J_+=J(l)$ and
$k_0=\min(2a,\sqrt{a^2+(b/J_+)^2})$. Let $c_0,c_1$ be lower and
upper bounds for $|\chi|$, and $d_1,e_1$ upper bounds for
$|\chi'|,|\chi''|$, respectively. We obtain these bounds by
evaluating at the endpoints and, for $|\chi'|$, also at $t=1/2$
if it belongs to the interval. Since $\partial_Xv=\partial_Xw$,
we integrate the term containing $(f_0)_x\partial_Xv$ by parts
in $X$. According as the derivative falls on $(f_0)_x$ or $Z_v$,
we use the bound $D_1$ or $A_1$ in~\eqref{p:compacttable}. By
\eqref{p:derZ}, the sum is bounded by
\begin{equation*}
 (A_1+D_1/a)(c_1+d_1/k_0)\norm w^2 ,
\end{equation*}
where we used the fact that the factor $|m|a$ from the derivative
of $Z_v$ cancels the denominator in~\eqref{p:derZ}.

For the transport by $A$ we can take advantage of the divergence
equation once more. Indeed, the pairing of $A\partial_X v$ with
the first term in~\eqref{p:soltest} gives $\chi A|v|^2$ on each
wave. Its pairing with the second term contains $\kappa\cdot v$,
and hence is equal to
\begin{equation*}
 \frac{A\chi'}{k^2}\operatorname{Re}
       \big((v_y'-\eps v_y/J)\overline{v_y}\big).
\end{equation*}
Integrating the term containing $v_y'$ by parts in $Y$ with measure
$J\,dY$ and adding the pairing of $A'v_y\ex$ with the second term
in~\eqref{p:soltest}, we obtain
\begin{equation*}
 -\frac{A\chi''+3A'\chi'+(\eps/J-2k'/k)A\chi'}{2k^2}|v_y|^2 .
\end{equation*}
Here we integrate over each entire transition interval before
estimating the coefficients on $[l,r]$. The boundary terms at the
interior knots cancel, and $\chi'=0$ at the two ends. Since
$k'/k=(\eps/J)(nb)^2/(J^2 k^2)$, we have
$|\eps/J-2k'/k|\le\eps/J$. The pairing of $A'v_y\ex$ with the first
term in~\eqref{p:soltest} is bounded in absolute value by
$D_A c_1 |v|^2/(2|m|a)$.

Collecting the terms of order zero in addition to~\eqref{p:strain},
we obtain a lower bound of the form
$\lambda_1 |v|^2-\lambda_2 |v_y|^2$ on each harmonic. For the axial
average on the transition intervals we have $\lambda_1=-G_1/8$,
$\lambda_2=0$. For the waves, $A$ has the sign of $\chi$ and
$k(Y)\ge k(l)=\sqrt{(ma)^2+(nb/J_+)^2}$. Thus by~\eqref{p:derZ}
and~\eqref{p:compacttable} we can take
\begin{equation}\label{p:coeffcompact}
\begin{aligned}
 D_0&=\frac{d_1(2+3\eps/(J_-k(l)))+e_1/k(l)}{|m|a},\\
 \lambda_1&=-G_1/8+c_0\min(|A_-|,|A_+|)-(A_1+D_1/a)(c_1+d_1/k_0)\\
 &\quad-\frac{D_A c_1}{2|m|a}
 -(2G_1+8B_1^2)\left(\frac{c_1+d_1/k(l)}{|m|a}\right)^2-4D_0^2,\\
 \lambda_2&=\frac{\max(|A_-|,|A_+|)(e_1+d_1\eps/J_-)+3D_A d_1}{2k(l)^2}.
\end{aligned}
\end{equation}
For $n=0$ and $m$ odd we set $1/k(l)$ equal to zero in these formulas,
as in~\eqref{p:derZ}. Outside the transition intervals $\lambda_2=0$,
with $\lambda_1=0$ for $|Y|\le3/2$ and $\lambda_1=-.002$ on $I_0$.

\subsection{A one-dimensional lower bound}
To keep the divergence constraint independent of $J$, for each
nonconstant horizontal harmonic we introduce the flat components
\begin{equation*}
 (\tilde v_x,\tilde v_y,\tilde v_z)=(Jv_x,Jv_y,v_z).
\end{equation*}
Indeed, by~\eqref{p:grad}, the divergence equation becomes
$\partial_X\tilde v_x+\partial_Y\tilde v_y+\partial_Z\tilde v_z=0$. From now on we take
$m,n$ nonnegative. The square of the horizontal gap is at least
$(ma)^2+((nb-\eps)_+/J)^2$. In estimating the derivatives of $\tilde v_x/J$ and $\tilde v_y/J$, we use
\begin{equation*}
 |F'+(\eps/J)F|^2\ge
 \tfrac{15}{16}|F'|^2-15(\eps/J)^2|F|^2\,.
\end{equation*}
The mixed term in~\eqref{p:strain}, after including the factor $J$
from the measure, has coefficient $2s_1/J$ in the new variables.
To replace $s_1/J$ by a constant on $[l,r]$, we denote by $s_2$ and
$e_2$ the midpoint and half the length of its range, respectively, i.e.,
\begin{equation*}
 s_2=s_1(J_-^{-1}+J_+^{-1})/2,\qquad
 e_2=|s_1|(J_-^{-1}-J_+^{-1})/2 .
\end{equation*}
Estimating the error in the mixed term by $e_2(|\tilde v_x|^2+|\tilde v_y|^2)$
and using the bounds $J_-\le J\le J_+$ in the other terms, we
obtain the lower bound
\begin{equation}\label{p:oneD}
 \int_l^r\left(\sum_{i=x,y,z}
       (d_i|\tilde v_i'|^2+b_i|\tilde v_i|^2)+2s_2\operatorname{Re}(\overline{\tilde v_x} \tilde v_y)
        \right)\dd Y ,
\end{equation}
where the overline denotes complex conjugation. With
$H_1=\alpha\big((ma)^2+((nb-\eps)_+/J_+)^2\big)$, the coefficients are
\begin{equation*}
 \begin{aligned}
 d_x=d_y&=\frac{15\alpha}{16J_+},\qquad d_z=\alpha J_-,\\
 b_x&=\min_{\pm}\frac{\lambda_1-x+H_1-15\alpha(\eps/J_-)^2}{J_\pm}-e_2,\\
 b_y&=\min_{\pm}\frac{\lambda_1-y+H_1-\lambda_2-15\alpha(\eps/J_-)^2}{J_\pm}-e_2,\\
 b_z&=\min_{\pm}(\lambda_1-z_1+H_1)J_\pm .
 \end{aligned}
\end{equation*}
For the horizontal mean we take $\tilde v_x=u$ itself,
$d_x=\alpha J_-$ and $b_x=(\lambda_1-x)J_+$, omitting the other
components. We keep the term $1000\Phi(v)^2$ separately.

In order to estimate the number of harmonics and radial coefficients
that we need to consider, we introduce
\begin{equation*}
 \mu=\max\left(0,\frac{|s_2|-b_x}{d_x},
                 \frac{|s_2|-b_y}{d_y},\frac{-b_z}{d_z}\right)
\end{equation*}
where for the horizontal mean we take $s_2=0$ and only the first
two entries in the maximum. For any other harmonic we include all
three components even if one of them vanishes by symmetry. By
$2|\overline{\tilde v_x} \tilde v_y|\le |\tilde v_x|^2+|\tilde v_y|^2$, the matrix of the terms of
order zero in~\eqref{p:oneD} is bounded from below by
$-\mu\operatorname{diag}(d_i)$. In computing these lower bounds we
use rational arithmetic, rounding the positive square roots in the
denominators down to multiples of $2^{-40}$.

If $\mu=0$ on every interval for a given harmonic, its contribution
is nonnegative. To see that only finitely many harmonics remain, we
observe that $\mu$ is nonincreasing in either index with the other
one fixed in each of the four cases
\begin{equation*}
 \begin{array}{ll}
 m=0,\ n\ge1, & m\ge1,\ n\ge1,\\
 m>0\ \text{even},\ n=0, & m>0\ \text{odd},\ n=0 .
 \end{array}
\end{equation*}
Indeed, $d_i$ are fixed, $H_1$ is nondecreasing and the negative
contributions in~\eqref{p:coeffcompact} decrease in absolute value.
Rounding the square roots as above preserves this monotonicity.
Consequently, to choose common orders for the radial expansion, it
suffices to consider the first pair of indices in each case and the
horizontal mean. To bound the horizontal indices, we check that
$\mu=0$ on every relevant interval for $(40,0),(41,0),(40,1)$.
For each smaller $m$ we check $n=0$ separately and then let $n$
increase from $1$ until $\mu=0$ on every interval. In this way we
are left with $245$ blocks.

We next estimate the higher order terms in the radial expansion.
Let $h=(r-l)/2$, $\xi=(Y-(l+r)/2)/h$, and denote by $F_j$ the
component of a scalar function $F$ of degree $j$ in the Legendre
expansion in $\xi$. In the following identity the norms are the
unweighted $L^2$ norms on $[l,r]$. By the Legendre differential
equation we have
\begin{equation*}
 \norm{F'}_2^2=\norm{\xi F'}_2^2+
        h^{-2}\sum_{j\ge0} j(j+1)\norm{F_j}_2^2 .
\end{equation*}
For polynomials this follows by integration by parts, and the general
case follows by density in $H^1$. We choose $N$ so that
$N(N+1)/(2h^2)>\mu$ and apply this identity to half of the Dirichlet
integral in~\eqref{p:oneD}. By the definition of $\mu$, the terms
with $j\ge N$ in the sum suffice to control all the negative terms
of these degrees. Indeed, the coefficients in~\eqref{p:oneD} are
constant on $[l,r]$, so that different degrees are orthogonal in
the terms of order zero. Denoting by $\Pi_j$ the projection onto
degrees strictly less than $j$, we bound $\norm{F'}_2^2$
from below, after this subtraction, by
\begin{equation}\label{p:retain}
 \tfrac12\left(
 \norm{\Pi_{N+1}F'}_2^2+\norm{\Pi_N(\xi F')}_2^2+
 h^{-2}\sum_{j<N}j(j+1)\norm{F_j}_2^2\right).
\end{equation}
The terms of order zero are evaluated on $\Pi_NF$. On the successive
intervals in increasing order of $Y$ we use the values
\begin{equation*}
 \begin{gathered}
 26,12,12,12,11,7,8,8,8,7,4,4,4,4,4,\\
 4,4,4,4,4,4,4,5,5,4,4,4,6,4,4 .
 \end{gathered}
\end{equation*}

\subsection{Choice of the linear functionals}\label{p:measurements}
We describe the coordinates in which the measurements are given. In $X$ we use
the orthonormal basis
\begin{equation*}
 e_0=1,\qquad e_m=\sqrt2\cos(maX),\qquad e_{-m}=\sqrt2\sin(maX)\quad(m>0).
\end{equation*}
By~\eqref{p:symmetry}, the first two components have the same parity in $Z$
and the last component has the opposite parity. For $n>0$ we denote by $c$
the normalized cosine of frequency $nb$ for $m$ even and the normalized sine
for $m$ odd, and by $\tilde c$ the function of opposite parity.

For $n>0$ we decompose $(\tilde v_x,\tilde v_z)$ into
the parts perpendicular and parallel to the horizontal frequency.
The latter is determined by $\tilde v_y$ through the divergence equation.
Writing $k_f=\sqrt{(ma)^2+(nb)^2}$ for the length of the flat frequency and using
$\partial_X e_{\pm m}=\mp ma\,e_{\mp m}$, we obtain
\begin{equation}\label{p:potentials}
 \begin{array}{c|ccc}
       & \tilde v_x&\tilde v_y&\tilde v_z\\ \hline
 \text{toroidal}&(nb/k_f)D e_{\pm m} c&0&
      \pm(-1)^m(ma/k_f)D e_{\mp m}\tilde c\\
 \text{poloidal}&\mp(ma/k_f)\psi' e_{\mp m} c&
        k_f\psi e_{\pm m} c&-(-1)^m(nb/k_f)\psi'e_{\pm m}\tilde c .
 \end{array}
\end{equation}
For $m>0$, the upper and lower signs correspond to $e_m$ and $e_{-m}$,
respectively. For $m=0$ we take only $e_0$. When $n=0$ and $m$ is positive
and even, only the poloidal part with $c=1$ remains. For $m$ odd and $n=0$
we have only the toroidal component $\tilde v_z=D e_{\pm m}$. For $m=n=0$ we take
$D=u$. In particular, $\Phi(v)$ is the trace $D(0)$ for the toroidal
mode $e_{-1}$ with $n=0$.

Since $D\in H^1$ and $\psi\in H^2$ on each interval, we can take
the values of $D,\psi,\psi'$ at the endpoints as part of our
coordinates. We identify the traces at a common endpoint and impose
$u(0)=0$. For a lower bound we need no other conditions at the
outer endpoints. Subtracting the linear interpolant of $D$ and
the cubic Hermite interpolant of $\psi$, we expand the remainders
in the functions given by
\begin{equation}\label{p:shapes}
 D_j'=\frac{1+\lfloor\sqrt{2j+2}\rfloor}{\sqrt h}\Leg_{j+1}(\xi),\qquad
 \psi_j''=\frac{1+\lfloor\sqrt{2j+4}\rfloor}{\sqrt h}\Leg_{j+2}(\xi),
 \qquad j\ge0 .
\end{equation}
Here $\Leg_j$ is the usual Legendre polynomial and the constants of
integration are chosen to give zero traces. These systems are
complete. Indeed, for the remainders, $D'$ has zero mean and
$\psi''$ has zero moments of orders zero and one. Thus all the
remaining Legendre polynomials occur in~\eqref{p:shapes}.

It is important that the projections used above can be computed
exactly from finitely many of these coordinates. In fact, the lowest
possible Legendre degrees of $D_j,\psi_j,\psi_j'$ are $j,j,j+1$,
respectively, and those of $D_j',\psi_j',\psi_j''$ are $j+1,j+1,j+2$.
Since multiplication by $\xi$ lowers the degree by at most one,
none of the coefficients with $j\ge N$ enters~\eqref{p:retain} or
the terms of order zero evaluated on $\Pi_NF$. Hence the lower
bound in the endpoint data and the first $N$ interior coefficients
holds for every field in the original space.

For each mode and each type of potential, the coordinates in
\file{compact_observations.py} are indexed by a knot and an integer.
The integers $0,1$ denote the value and the poloidal derivative at
the knot, respectively, and $j+2$ at the left endpoint denotes the
$j$th interior coefficient. In particular, for each positive $n$ the
two exterior traces at $-10$ are $(nb/J_0)\psi$ and $-\psi'$ in
this basis. On substituting~\eqref{p:potentials} into~\eqref{p:oneD},
the square root in $k_f$ cancels in each nonzero product.

\subsection{Lower bounds for the matrices}
For each of the $245$ blocks, let $A_c$ be the matrix obtained
from~\eqref{p:oneD} by the preceding projections and~\eqref{p:retain}.
We include $1000\Phi(v)^2$ in the block containing the phase.
Denoting by $P$ the matrix of the proposed measurements in the
coordinates just described, it remains to prove
\begin{equation}\label{p:grampos}
 A_c+P^T P\ge0.
\end{equation}
We give the details of the error estimates for this calculation,
using the arithmetic conventions of Appendix~\ref{ap:arith}.
We first enclose each entry of $A_c$ by an interval with midpoint
and radius given by the corresponding entries of $A_m$ and $R_m$
in \file{compact_observations.py}.

For the functions in~\eqref{p:shapes}, we use the integrated rational
Legendre coefficients in \file{rational.py} and restore the common
factor $\sqrt h$ on each interior function. We check that the absolute
values of the rational numerators and denominators are less than
$2^{200}$. With $\epsilon_{\mathrm{mach}}=2^{-52}$, we allow relative errors of
$8\epsilon_{\mathrm{mach}}$ for the coefficients of these functions and
$10\epsilon_{\mathrm{mach}}$ for the mass entries. The former bound accounts for
integer conversion, division, square root and multiplication, and the
latter for the evaluation of $2h/(2j+1)$ and the weighted derivative
masses. For each product of a rational coefficient of~\eqref{p:oneD}
and an angular multiplier we check in rational arithmetic that the
conversion error is bounded by $\epsilon_{\mathrm{mach}}$ times the absolute
value after conversion. For the short matrix products we use the
interval operations in \file{roll.py}.

At each addition to a local matrix we increase the radius by the
radius of the product and $4\epsilon_{\mathrm{mach}}$ times the absolute value of
the current sum. Upon completing the matrix, we multiply the radii
by $1+32000\epsilon_{\mathrm{mach}}$ and add $10^{-280}$. Each entry of the full
matrix involves at most two neighboring intervals and possibly the
exact diagonal entry $1000$. We take the sum of the radii plus
$8\epsilon_{\mathrm{mach}}$ times the absolute value of the final sum, including
an additional $1000$ in the diagonal allowance, and increase the
radii as above.

To prove~\eqref{p:grampos} it is convenient to rescale the coordinates.
We take a positive diagonal matrix $\widetilde D$ whose entries are powers
of two between $1$ and $2^{20}$, and set
$\widetilde A=\widetilde D^{-1}A_m \widetilde D^{-1}$, $\widetilde R=\widetilde D^{-1}R_m \widetilde D^{-1}$ and
$\widetilde H=P \widetilde D^{-1}$. We check that the binary scaling of the rows
of $P$ is reversible. For a proposed square
matrix $\widetilde L$ we verify
\begin{equation}\label{p:gramtest}
 \norm{\widetilde A+\widetilde H^T \widetilde H-\widetilde L \widetilde L^T-2^{-16}I}_{\frob}
     +\norm{\widetilde R}_{\frob}+\text{arithmetic allowance}<2^{-17} .
\end{equation}
Here $\frob$ denotes the Frobenius norm. For a block of size
$N_b\le1500$ the error allowed for products and additions is
\begin{equation*}
 16N_b\epsilon_{\mathrm{mach}}
 \big(\norm{\widetilde A}_{\frob}+\norm{\widetilde H}_{\frob}^2+
      \norm{\widetilde L}_{\frob}^2+N_b\big),
\end{equation*}
with the increases in the scalar and norm bounds specified in the
code. Indeed, the error of a dot product of length at most $N_b$
is bounded by $4N_b\epsilon_{\mathrm{mach}}$ times the sum of the absolute values
of the products plus an allowance for underflow. The above estimate
then follows from
$\norm{|\widetilde L||\widetilde L|^T}_{\frob}\le\norm{\widetilde L}_{\frob}^2$
and the analogous inequality for $\widetilde H$. Since the Frobenius norm
dominates the operator norm, by~\eqref{p:gramtest} the rescaled
matrix in~\eqref{p:grampos} is bounded from below by
$\widetilde L \widetilde L^T+2^{-17}I$. This proves~\eqref{p:grampos} by congruence.
The numerical diagonalization and Cholesky factorization are used
only to obtain candidates for $P$ and $\widetilde L$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{p:compactbound}]
The estimates for the strain and the amplitudes in
Appendix~\ref{p:sub:envelopes} give~\eqref{p:strain}
and~\eqref{p:compacttable}. The largest upper bound for the left
hand side of~\eqref{p:gramtest} is less than $1.82\cdot10^{-7}$.
Thus~\eqref{p:grampos} holds in all $245$ blocks. Summing over the
blocks and using the estimates for the remaining horizontal harmonics
and Legendre degrees, we obtain~\eqref{p:ineqcompact}. For the exterior
traces we round the factors outwards and check their squares against
the exact constants in~\eqref{p:exteriorrows}. Combining
\eqref{p:ineqcompact} with Proposition~\ref{p:exteriorbound} and
using $|(\A v)z|\le\dual{\A v}\et z\le4\dual{\A v}\xt v$, we
obtain~\eqref{p:energy-inv}.
\end{proof}

\section{Existence and asymptotic behaviour of the travelling waves}\label{p:sec:limits}

Assuming for the moment the estimates in Section~\ref{p:sec:checks},
we have proved the existence of a solution of~\eqref{p:finite} for
$a=a_0$ and all sufficiently large $T$. In the original variables
the period of this solution is $2\pi\ell/(a_0H)$, which in general
does not divide $L$. We shall show that we can vary $a$ in a
neighbourhood of $a_0$ independent of $T$. We then prove that the
solutions so obtained converge in the norm~\eqref{p:trial} as
$T\to\infty$ and $a\to a_0$. It is this convergence that will give
both the concentration of the perturbations and the independence of
the constants in~\eqref{estP} of $L$ and of the choice of driving.

\subsection{Choice of the axial period}
We identify the cells corresponding to $a$ and $a_0$ by setting
$aX=a_0X_0$. In order to preserve the divergence equation, we also
multiply the axial component of $f$ in~\eqref{p:decomp} by $a_0/a$,
leaving the transverse components and $u$ unchanged. We denote this
map by $\Pi_a$. It preserves the symmetry and the phase condition.
Since the rotation of the frame in~\eqref{p:grad} involves only the
transverse components, both $\Pi_a$ and its inverse change the norms
in $\X$ and $\E$ by factors $1+O(|a-a_0|)$ uniformly in $T$.

\begin{lemma}\label{p:wavenumber}
For all sufficiently large $T$ and all $a$ sufficiently close to
$a_0$, Proposition~\ref{p:fixedpoint} holds with the proposals
transported by $\Pi_a$ and a common stability constant.
\end{lemma}
\begin{proof}
The difficulty in applying a perturbation argument directly to the
linearized operator is that the norm of $\phi\partial_X$ from
$\X$ to $\E^*$ is unbounded as $T\to\infty$. We therefore consider
separately the estimates used in the proof of
Proposition~\ref{p:fixedpoint}. We apply $\Pi_a$ to the two
approximate profiles, the response to a change of speed and the
adjoint test functions, and take $P_i\Pi_a^{-1}$ as measurements.

We first consider~\eqref{p:energy-inv}. The bounds on the reference
field in Section~\ref{p:sec:ext} hold with strict inequalities on
finitely many intervals, beyond which the mean is constant and the
fluctuations vanish. These bounds therefore continue to hold for $a$
close to $a_0$. The proof of Proposition~\ref{p:exteriorbound}
applies uniformly for $a\ge25/32$.

On $[-4,4]$ we construct the test function by~\eqref{p:soltest}
with the new wave number $a$. We claim that, after identifying the
cells, the change in the test function in $H^1$ on this interval is
bounded by a constant times $|a-a_0|\xt v$. Indeed,
$|\partial_a\kappa|\le|\kappa|/a$ and
$|\partial_Y\kappa|\le(\eps/J)|\kappa|$. Differentiating
$\kappa/k^2$ in $a$ and $Y$, we see that its derivatives, including
the mixed derivative, are bounded by a constant times $1/k$ on the
transition intervals. The horizontal derivatives introduce at most
a factor of order $k$. Since $1/(ma)$ is uniformly smooth in $a$ for
$m\ne0$, we obtain the claim for both terms of~\eqref{p:soltest}.

By the Poincar\'e inequalities in the horizontal variables and
$u(0)=0$, the change in $\CP(v)-X_c^2/16$ is thus bounded by
$O(|a-a_0|)\xt v^2$. The exterior traces are unchanged. Combining
the two estimates, we obtain~\eqref{p:energy-inv} with $1/16$
replaced by $1/16-o(1)$ and the other constants changed by $o(1)$.

Next we show that the functionals $P_i-\A^*z_i$, $\Phi-\A^*g$,
$\partial_X w_0-\A y$, $\F_0(v_*,s_*)$ and the difference of the speed derivatives
in~\eqref{p:defects} depend continuously on $a$ in their respective
dual norms, uniformly for large $T$. In the convection terms we can
put the derivative on the test function by integration by parts.
Outside a fixed disk all the prescribed test functions have zero
gradient and the prescribed velocities are purely axial. An axial
tensor depending only on $Y$ gives zero upon integration in $X$.
Hence in each of these comparisons we need only the local $H^1$
norms on a fixed disk, which are controlled by the global norms.
This argument also applies at the axis since $\Pi_a$ acts separately
on the axial component.

For the difference of the two velocity derivatives in~\eqref{p:defects},
the terms containing the imposed shear cancel. Outside the fixed
disk the only remaining term on an arbitrary input $h$ is a constant
multiple of $\partial_X w_h$. Integration by parts in $X$ and the
axial gap give a uniform bound for this term and a bound of order
$|a-a_0|$ for its change under the identification. Since the
inequalities used to bound the inverse and those in
\eqref{p:newtonbounds} are strict, we can increase the bounds by
arbitrarily small amounts and still obtain a solution uniformly
inside the ball, with a common constant in~\eqref{p:stability}.
\end{proof}

We can now choose $n_R$ to be a nearest integer to
$a_0 HL/(2\pi\ell)$ and take
\begin{equation}\label{p:period}
 a_R=\frac{2\pi n_R\ell}{HL}.
\end{equation}
Then $n_R>0$ for all sufficiently large $R$ and $a_R\to a_0$.
By~\eqref{p:period} the period $L$ contains exactly $n_R$ cells.
We do not need smooth dependence of this choice on $R$.

\subsection{Convergence to a common limiting profile}
To compare solutions on different disks we extend $f$ by zero and
$u$ by its value at the wall. On $0<J<\infty$ we consider solenoidal
fields satisfying~\eqref{p:symmetry} and $u(0)=0$, belonging locally
to the physical $H^1$ space and having finite norm~\eqref{p:trial}.
This is a Hilbert space. Indeed, the horizontal gaps
and~\eqref{p:meantrace} control the $H^1$ norm on each fixed disk.
The same holds for the space defined by~\eqref{p:test}. The above
extensions preserve both norms.

\begin{proposition}\label{p:strong}
The roots given by Proposition~\ref{p:fixedpoint} and
Lemma~\ref{p:wavenumber} converge after extension and identification
to one pair $(v_\infty,s_\infty)$ in $\D$ as $T\to\infty$ and
$a\to a_0$. This limit is common to both pressure conventions.
\end{proposition}
\begin{proof}
Let us first fix $a=a_0$ and either choice of the driving. For a
sequence $T\to\infty$, by the uniform bound in~\eqref{p:ball} we
may assume, after passing to a subsequence, that the extended
velocities converge weakly in $\X$ to $v_\infty$ and the speeds
converge to $s_\infty$. By weak lower semicontinuity and the uniform
distance from the boundary in Proposition~\ref{p:fixedpoint}, the
limit belongs to a strictly smaller closed ball. Moreover,
$\Phi(v_\infty)=0$ by continuity of the trace. By compact embedding
we have strong convergence in $L^4$ on every fixed disk. If $z$ has
compactly supported fluctuations and compactly supported mean
derivative, only the integral on a fixed disk enters~\eqref{p:force}.
Passing to the limit in~\eqref{p:finite} and using
Lemma~\ref{p:pressurelemma}, we obtain
\begin{equation}\label{p:limitweak}
 \F_0(v_\infty,s_\infty)z=0
 \quad\text{for every such test}.
\end{equation}

So far the convergence of the velocities is only local in $L^4$.
To obtain strong convergence in $\X$, we shall use the stability
inequality~\eqref{p:stability} on the finite disks. For this purpose
we need to modify $v_\infty$ near infinity so that it satisfies the
boundary condition on each sufficiently large disk and the error
in the equation is small in the full dual norm. The same
modification will serve for all the solutions we wish to compare.

Let $M>J_0+1$ and $\chi(Y)=\chi_0(J/M)$, where $\chi_0$ is a
smooth cutoff equal to one on $[0,1]$ and zero on $[2,\infty)$.
Multiplication by $\chi$ introduces a divergence in $p$ and $w$.
Since $p_y$ has zero angular mean and $w_y$ has zero axial mean,
we can correct these two terms by taking primitives in $Z$ and
$X$, respectively. For the mean we cut off the derivative.
More precisely, for a field as in~\eqref{p:decomp} we define
$C_M v$ by
\begin{equation}\label{p:cut}
 \begin{aligned}
 u_M(Y)&=\int_0^Y\chi(t)u'(t)\dd t,\qquad q_M=\chi q,\\
 p_M&=\chi p-J\chi'\partial_Z^{-1}p_y\, e_z,\\
 w_M&=\chi w-\chi'\partial_X^{-1}w_y\,\ex .
 \end{aligned}
\end{equation}
Here each primitive has zero mean in the variable of integration.
By~\eqref{p:grad} the two corrections cancel the terms $\chi'p_y$
and $\chi'w_y$ in the divergence. This construction preserves
$u(0)=0$, the symmetry and the phase, and leaves the field unchanged
near the axis.

We claim that $C_M$ is uniformly bounded on both $\X$ and $\E$.
It suffices to estimate the terms on $M\le J\le2M$, where
$\chi'=O(M^{-1})$ and $\chi''=O(M^{-2})$. For $p_M$ we have
$J\chi'=O(1)$ and $(J\chi')'=O(M^{-1})$. At each radius the
horizontal $L^2$ norm of $p/J$ is bounded by $(b-\eps)^{-1}$
times that of $Gp$. Also, $\partial_Z^{-1}$ has norm $1/b$ and
is canceled by the angular derivative. For $q_M$ we use the gap
$b/J$ in the same way.

For $w_M$ we use the axial gap and the bound $1/a_0$ for
$\partial_X^{-1}$. In differentiating the correction in $Z$,
the rotation of the frame in~\eqref{p:grad} gives
$|\partial_Z w_y|/J\le |Gw|+\eps |w|/J$. In the last term
of~\eqref{p:trial} we need only the bounds for the primitive and
$\chi'$. Since all weights depend only on $Y$, this proves the
claim, also for test functions extended from disks with $T>2M$.
In particular, the norm of $C_M v_\infty-v_\infty$ in $\X$ tends
to zero, since the integrals in~\eqref{p:trial} over $J\ge M$
tend to zero.

We next estimate the error in the equation for $C_M v_\infty$.
The preceding convergence alone does not suffice for the term
$S\phi\partial_Xw$. We write
$\F_0(v,s)=\mathcal D_0(v,s)+S\phi\partial_Xw$, where
$\mathcal D_0$ consists of diffusion, $SJ(p_y+w_y)\ex$,
$s\partial_Xw$ and the quadratic convection of $v$. By the
estimates for $J(p_y+w_y)\ex$ in the proof of
Lemma~\ref{p:pressurelemma} and the estimates in
Lemma~\ref{p:products}, $\mathcal D_0$ is uniformly Lipschitz
from bounded subsets of $\D$ into $\E^*$ on the half-line. Indeed,
we can first apply these estimates to the cutoff fields and then
use density.

For $M>2N$ we have
$\mathcal D_0(C_N v_\infty,s_\infty)(I-C_M)z=0$. In fact, where
$(I-C_M)z$ is nonzero, $C_N v_\infty$ is a constant axial field
and its axial tensor integrates to zero. Approximating $v_\infty$
by $C_N v_\infty$ and using the uniform bound on $C_M$, we obtain
\begin{equation*}
 \sup_{\et z\le1}
 |\mathcal D_0(v_\infty,s_\infty)(I-C_M)z|\longrightarrow0 .
\end{equation*}

For the remaining term we compare the transport of $C_M w_\infty$
tested against $z$ with that of $w_\infty$ tested against $C_M z$,
where $z$ is extended from a disk with $T>2M$. Since $\chi$
commutes with $\partial_X$, only the two corrections in
\eqref{p:cut} enter the difference. Integrating by parts in $X$,
we find that this difference is
\begin{equation*}
 -S\int J\phi\chi'
       \av{(w_\infty)_y z_x+(w_\infty)_x z_y}\dd Y .
\end{equation*}
Only the wave part of $z$ contributes. The derivative of the cutoff
is essential here, since $|\phi\chi'|\lesssim\sqrt{|\phi|}$ on
$M\le J\le2M$. Thus the absolute value is bounded by
\begin{equation*}
 C_3\norm{\ind_{J\ge M}W^2\sqrt{|\phi|}\,w_\infty}_2\et z
     =o(1)\et z
\end{equation*}
by the axial gap for $z$. Taking $C_M z$ as a test function in
\eqref{p:limitweak}, using the preceding estimates and the convergence
of $\mathcal D_0(C_M v_\infty,s_\infty)$ in $\E^*$, we conclude that
\begin{equation}\label{p:uniformcut}
 \sup_{T>2M}
 \norm{\F_0(C_M v_\infty,s_\infty)}_{\E^*(T)}\longrightarrow0
 \qquad(a=a_0).
\end{equation}

We now compare this one pair with the solutions on all sufficiently
large disks. For $M$ fixed and sufficiently large, the pair
$(\Pi_a C_M v_\infty,s_\infty)$ lies strictly inside the ball of
Lemma~\ref{p:wavenumber} for $a$ close to $a_0$. Since the
fluctuations and the derivative of the mean have fixed support,
the change in the residual is $o(1)$ as $a\to a_0$, uniformly in
$T>2M$. By Lemma~\ref{p:pressurelemma} the contribution of the
pressure correction tends to zero as $T\to\infty$ for either
choice of driving.

We apply~\eqref{p:stability} to this pair and the solution of
\eqref{p:finite}. As $a\to a_0$ and $T\to\infty$, the upper limit
of their distance in $\D$ is therefore bounded by $C_2$ times the
supremum in~\eqref{p:uniformcut}. Letting
$M\to\infty$ and recalling that $C_M v_\infty\to v_\infty$ in
$\X$, we obtain the asserted strong convergence. In particular,
the limit is independent of the subsequence and of the driving
chosen at the beginning of the proof. Since we have used only
$a\to a_0$, the choice~\eqref{p:period} gives the same limit for
every $L$.
\end{proof}

\subsection{The velocity, the flux and the pressure gradient}
Recall that we imposed $u(0)=0$ and left the value of $u$ at the
wall free. To recover the physical velocity we subtract this wall
value and compensate for the change of frame in the wave speed.
When the flux is prescribed we also have to add a multiple of the
Poiseuille profile. More precisely, for a solution of~\eqref{p:finite}
we let $\mathfrak b=b_T(u)$ and set
\begin{equation}\label{p:restore}
 \begin{aligned}
 v^{\rm phys}&=f+
 \big[u(Y)-u(Y_l)+S\mathfrak b(\phi(Y)-\phi(Y_l))\big]\ex,
       \qquad V=\ell^{-1}v^{\rm phys},\\
 \lambda&=C^2+\frac{s+u(Y_l)+S\mathfrak b\phi(Y_l)}{\ell},\\
 U_R&=\UP+H^{-2}V,\qquad c_R=1-\lambda/H^2,\qquad
 G_R=4(1+\mathfrak b)/R .
 \end{aligned}
\end{equation}
Clearly $U_R$ is divergence free and vanishes on the wall. To see
why the choice of $b_T$ in~\eqref{p:finite} gives the prescribed
flux, we observe that
\begin{equation*}
 \int J(u-u(Y_l))\dd Y=\frac1{2\eps}\int J^2u'\dd Y,\qquad
 \int J(\phi-\phi(Y_l))\dd Y=\frac{T^4}{8\eps^2}.
\end{equation*}
Both identities follow by integration by parts, using~\eqref{p:meantrace}
at $J=0$. Since the flux is independent of $X$ by the divergence
equation, we may average it in $X$. Thus $f$ gives no contribution
to the flux, and by the two identities the contributions of the
two remaining terms in $v^{\rm phys}$ cancel when $\varkappa=1$.
For $\varkappa=0$ we have $\mathfrak b=0$ and the pressure gradient
is the prescribed one.

Taking a test function of the form $d(Y)\ex$ in~\eqref{p:finite},
we also obtain $u'=\av{f_y f_x}$. Indeed, the pressure correction
vanishes on such tests and, on a finite disk, every function in
$L^2(J\,dY)$ is the derivative of an admissible $d$ obtained by
integration from zero.

To verify the momentum equation, we note that our choice of
$\lambda$ gives
\begin{equation*}
 \ell(\lambda-\rho^2)\ex+v^{\rm phys}
       =\big(s+S(1+\mathfrak b)\phi\big)\ex+v .
\end{equation*}
After multiplying~\eqref{p:scaled} by $\ell^3$ and passing to the
cell coordinates, we obtain the diffusion of $v^{\rm phys}$ and
the convection by the above velocity relative to the wave. Since
$-\Delta\phi=2\eps$ in these coordinates and $2S\eps=4\ell^3$, the
diffusion of $S\mathfrak b\phi\ex$ cancels the forcing
$4\ell^3\mathfrak b\ex$. The change in the convection due to
$S\mathfrak b\phi\ex$ is precisely the additional term
in~\eqref{p:finite}.

In the weak formulation we first make this cancellation for
solenoidal test functions vanishing on the wall and having the
symmetries of the velocity. We can then subtract from each test
function the value of its horizontal mean at $Y=0$, which is axial. The resulting test
satisfies the condition at the circle,
and the subtraction leaves its gradient unchanged. A constant axial
test gives zero in the reduced equation. Finally, averaging a
solenoidal test function on the physical period over the finite
group generated by the repetitions of the cell, the rotations and
the reflected shift, we obtain the equation for arbitrary solenoidal
tests.

By Section~\ref{sec:regularity}, there exists a mean-zero periodic
pressure $p_R$, and both profiles are smooth. Here the axis is
interior to the domain in Cartesian coordinates. The full pressure
is obtained by adding $-G_R x$ to $p_R$.

Let us relate the dissipation to the pressure gradient and the
flux. Taking $U_R$ as a test function in the physical equation gives
$\norm{\nabla U_R}_2^2=R G_R Q_R L$. For the laminar velocity we have
$\norm{\UP}_2^2=\pi/3$ and $\norm{\nabla\UP}_2^2=2\pi$ per unit
axial length. Since $U_R-\UP$ vanishes on the wall, integration
by parts gives
\begin{equation*}
 \int_{\Omega_L}\nabla\UP:\nabla(U_R-\UP)
     =4L(Q_R-\pi/2).
\end{equation*}
Expanding the square in the definition of $B_R$, we obtain
$B_R=R G_R/4-1=\mathfrak b$ when $Q_R=\pi/2$ and
$B_R=1-2Q_R/\pi$ when $R G_R=4$. In the scaled disk the transverse
area element is $(\ell^2/\eps)J\,dY\,d\theta$ up to orientation.
Consequently, in both cases we have
\begin{equation}\label{p:actualnorm}
 R A_R=\sqrt{6/\eps}\,\norm{v^{\rm phys}}_2,\qquad
 R^{4/3}B_R=\frac{\norm{Gv^{\rm phys}}_2^2}{\eps\ell^2}.
\end{equation}
In the case of prescribed flux, the estimate
$\mathfrak b=O(T^{-3})$ in Lemma~\ref{p:pressurelemma} already
implies that $\norm{Gv^{\rm phys}}_2$ is bounded, since
$\norm{G\phi}_2=O(T^2)$. For the velocity itself we need a better
estimate, as $\norm{\phi-\phi(Y_l)}_2=O(T^3)$. Using
$B_R=\mathfrak b$ in the second identity of~\eqref{p:actualnorm}
we now obtain $\mathfrak b=O(T^{-4})$. Thus the terms containing
$\mathfrak b$ tend to zero in the norms of both the velocity and
its gradient. The same holds for the correction to the speed since
$|\phi(Y_l)|=O(T^2)$.

\subsection{Asymptotics of the velocity, the dissipation and the speed}
It remains to account for the subtraction of the wall value of $u$
on disks of increasing radius. For a profile on the half-line, we
denote $u_l=\lim_{Y\to-\infty}u(Y)$ and
$\widehat v=f+(u-u_l)\ex$. In fact, the integral of $1/(JW^2)$
from $-\infty$ to zero is finite. Thus by the Cauchy--Schwarz
inequality as in~\eqref{p:meantrace}, $u_l$ exists and
\begin{equation*}
 |u_l|\le\sqrt{\frac{\log J_0+1/2}{\eps}}\,\norm{Wu'}_2
 \le3.16\norm{Wu'}_2\,.
\end{equation*}
We claim that
\begin{equation}\label{p:hardy}
 \norm{\widehat v}_2\le (J_0/\eps)\xt v,\qquad
 \norm{G\widehat v}_2\le\xt v .
\end{equation}
The second inequality follows from~\eqref{p:trial}. For the first
one, let $D(J)=u(Y)-u_l$. Integrating by parts and applying the
Cauchy--Schwarz inequality, we have
\begin{equation*}
 \int_0^\infty J D^2\dd J\le
        \int_0^\infty J^3 |D'(J)|^2\dd J .
\end{equation*}
To justify the integration by parts, the boundary term at zero
vanishes by~\eqref{p:meantrace}, and at infinity we have
\begin{equation*}
 J^2 D(J)^2\le\tfrac12\int_J^\infty t^3 |D'(t)|^2\dd t\longrightarrow0 .
\end{equation*}
Here we applied the Cauchy--Schwarz inequality to the integral of $D'$.
We can therefore first integrate on finite intervals and then pass
to the limit. Since $J\le J_0 W$, this proves the estimate for the
mean. The angular gaps for $p,q$ and the axial gap for $w$, together
with orthogonality in the velocity and gradient norms, give
\eqref{p:hardy}.

For a field extended from a finite disk we have $u_l=u(Y_l)$.
Hence by Proposition~\ref{p:strong} and~\eqref{p:hardy}, after
identifying the periods and extending by zero, $v^{\rm phys}$
converges to $\widehat v_\infty$ in both the velocity and gradient
norms. Here we used the preceding estimates for the terms containing
$\mathfrak b$. In view of~\eqref{p:restore} and~\eqref{p:actualnorm},
we obtain~\eqref{estP} with
\begin{equation}\label{p:constants}
 \begin{aligned}
 A_\infty&=\sqrt{6/\eps}\,\norm{\widehat v_\infty}_2,\qquad
 B_\infty=\frac{\norm{G\widehat v_\infty}_2^2}{\eps\ell^2},\\
 \lambda_\infty&=C^2+\frac{s_\infty+(u_\infty)_l}{\ell}.
 \end{aligned}
\end{equation}
The two nonzero harmonics of Appendix~\ref{p:sec:profiles} persist
in the limit, so that $A_\infty$ and $B_\infty$ are positive. Since
$r>D R^{-1/3}$ corresponds to $J>D/C$, for each fixed $D$ the same convergence shows
that the two fractions
in Theorem~\ref{Poiseuille} tend to the corresponding fractions for
$\widehat v_\infty$ on $J>D/C$.
These tend to zero as $D\to\infty$.

Finally, let $A_*,B_*,\lambda_*$ be the values in~\eqref{p:constants}
for the refined profile $(v_*,s_*)$. By~\eqref{p:hardy}, the estimate
of $u_l$ and~\eqref{p:ball} with $r_0=10^{-12}$, we have
\begin{equation}\label{p:errorsconstants}
 \begin{aligned}
 |A_\infty-A_*|&\le\sqrt{6/\eps}\,(J_0/\eps)r_0<116r_0,\\
 |B_\infty-B_*|&\le(2\norm{Gv_*}_2+r_0)r_0/(\eps\ell^2)<562r_0,\\
 |\lambda_\infty-\lambda_*|&\le(\sqrt{(\log J_0+1/2)/\eps}+1/64)r_0/\ell<1.32r_0 .
 \end{aligned}
\end{equation}
In the second inequality we used $\norm{Gv_*}_2^2=\eps\ell^2 B_*$ and
$B_*<63000$, which follows from the exact integration below.

\subsection{Verification of the estimates for the approximate solutions}\label{p:sec:checks}

It remains to verify the hypotheses of Proposition~\ref{p:fixedpoint} and to estimate
the three constants in~\eqref{p:constants}. We give here the bounds used in the proof.
The data, the arithmetic assumptions and the details of the computations are given in Appendix~\ref{ap:pipe}.

For the reference field the integer calculations give all the
bounds in Table~\ref{p:tab:ext}, \eqref{p:extfourier},
\eqref{p:strain} and~\eqref{p:compacttable} with strict inequalities.
The verification of~\eqref{p:gramtest} for the given measurement
matrices includes all $245$ blocks, with a total of $3283$ rows.
Adding the two traces of $u$ and the $80$ traces of $p$, we obtain
$3365$ measurements.

For the refined profile and the response to a change of speed,
\file{pipe-compute/verify.py} gives $\Phi(v_*)=0$ and
\begin{equation*}
 \begin{aligned}
 \dual{\F_0(v_*,s_*)}
   &\le2925334886075170996940756003695\,2^{-160},\\
 \dual{\A y-\partial_X w_0}
   &\le53630963407534431406188710745221279847035\,2^{-160}.
 \end{aligned}
\end{equation*}
The two upper bounds are less than $2.01\cdot10^{-18}$ and
$3.67\cdot10^{-8}$, respectively. The same calculation gives
$\xt y<6.686$, the bounds for $\Phi(y)$ in~\eqref{p:pivotdata}
and both derivative estimates in~\eqref{p:defects}. For the refined
profile we obtain $224<\xt{v_*}<225$, $-6<a_1<-5$,
$-50<b_1<-49$ and
\begin{equation}\label{p:proposalconstants}
 \begin{aligned}
 2704.2303954185&<A_*<2704.2303954187,\\
 62882.24341074&<B_*<62882.24341076,\\
 368.7160795617&<\lambda_*<368.7160795618 .
 \end{aligned}
\end{equation}

We next verify~\eqref{p:allrows}. Among the $3365$ measurements,
the axial average accounts for $450$ rows with $n<12$ and, for
$n\ge12$, another $200$ rows on the compact intervals and $58$
exterior traces. The remaining $2657$ rows correspond to $m>0$.
We also need the adjoint test for $P=\Phi$ in~\eqref{p:pivotdata},
for which we obtain $\et g<.023824$ and
$\norm{\Phi-\A^*g}_{\X^*}<2.5\cdot10^{-8}$. In \file{combine.py}
we check that each measurement occurs exactly once and that the
extra phase row is counted once. We evaluate the two sums
in~\eqref{p:batch} by rational arithmetic, rounding the square roots
upwards.

The following table gives the upper bounds from the first complete
calculation. We have rounded outwards and listed the test for the
speed separately.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Group & Batches & Rows & Test norms & Residual norms\\
\midrule
Low angular averages & 57 & 450 & $14200.18284$ & $.01680950$\\
High angular averages & 25 & 200 & $41.47669$ & $.00056226$\\
Remaining traces & 8 & 58 & $79.65188$ & $.00089033$\\
Axial waves & 333 & 2657 & $76.43061$ & $.00120134$\\
\midrule
All measurements & 423 & 3365 & $14200.67249$ & $.01688524$\\
Speed & 1 & 1 & $.02382327$ & $.000000024839$\\
\bottomrule
\end{tabular}
\end{center}
Each entry in the last two columns is the square root of a sum of
squares over the indicated group. The last two rows give the required
bounds in~\eqref{p:allrows} and those for $g$ in~\eqref{p:pivotdata}.

We repeated the calculation in a separate directory with the same
candidate columns, this time evaluating the angular transforms
without pairing reflections. We also repeated all the analytic and
profile checks. For the $3365$ measurements the second calculation
gave the upper bounds $14200.672481128$ and $.016885109078$, respectively,
for the two quantities in~\eqref{p:allrows}. For
the phase row the upper bounds for the norm and the residual were
$.023823261$ and $2.4837\cdot10^{-8}$, respectively. In both
calculations we obtained the upper bounds $6.82141\cdot10^{-13}$
and $.018845984$ for the radius of the image of the ball and the
Lipschitz constant in the contraction argument, respectively.

\subsection{Dependence of the pressure on the axial and angular variables}\label{p:pressure}
The two traces $a_1$ and $b_1$ show that the velocity depends on
both $x$ and $\theta$. To obtain the same conclusion for the pressure,
we shall show that the right hand side of its Poisson equation has
a nonzero Fourier coefficient involving both variables. In the
orthonormal frame of Section~\ref{p:sec:scaling}, the gradient of the
velocity relative to the wave in cell units is
\begin{equation*}
 M_R=Gv+S(1+\mathfrak b)J\ex\otimes e_y\,.
\end{equation*}
Indeed, $\phi'=J$ by~\eqref{p:coordinate}. Taking the divergence of
the momentum equation, we have
\begin{equation*}
 -\Delta_{\rm cell}(\ell^2 H^4p_R)=\operatorname{tr}(M_R^2)\,.
\end{equation*}
Here the Laplacian of the linear part of the pressure is zero.
Since the coefficients of the scalar Laplacian are independent
of $X$ and $Z$, each Fourier harmonic on the right hand side must
come from the same harmonic of $p_R$.

We first compute one such coefficient for the refined profile and
then estimate its change on passing to the exact solution. Let
$M_*=Gv_*+SJ\ex\otimes e_y$ and, for $Y\in I=[4,5]$, set
\begin{equation*}
 H_*(Y)=\av{\sin(a_0X)\sin(bZ)\operatorname{tr}(M_*^2)}\,.
\end{equation*}
For this calculation we need only the coefficients on $I$ in
\file{int34.npz}, described in Appendix~\ref{p:sec:profiles}.
The two Fourier cutoffs are $9$ and $10$, and there are $24$
interior shapes. By the formula for the columns of $Gf/J$ following
\eqref{p:triple}, $Gf$ has degree at most $31$ in $Y$. The derivative of the
mean has smaller degree. It follows that $H_*$ is a polynomial of
degree at most $62$ on $I$.

The degree bound allows us to estimate the integral of $|H_*|$
from below in terms of its value at a single point. Let $C_{mn}$ be the
matrix coefficients of $M_*(4^+)$ in the ordinary real trigonometric
basis, where positive and negative indices stand for the cosine
and sine of the absolute frequency, respectively, and zero stands
for the constant. We evaluate the Legendre polynomials at the left
endpoint by $\Leg_j(-1)=(-1)^j$ and add $SJ(4)$ to the $xy$ entry of
$C_{00}$. Denoting by $d_{ij}=d_{ji}$ the average of the product
of the $i$th and $j$th basis functions against the first sine, we have
\begin{equation*}
 d_{k,-l}=(l-k)(1+\ind_{k=0})/4
 \quad(k\ge0,\ l\ge1,\ |k-l|=1)
\end{equation*}
and all the other entries are zero. Substituting the dyadic data,
we obtain
\begin{equation*}
 0.0932<
 H_*(4^+)=\sum_{m,n,k,l}d_{mk}d_{nl}
       \operatorname{tr}(C_{mn}C_{kl})<0.0933\,.
\end{equation*}
Expanding $H_*$ in shifted Legendre polynomials on $I$ and using
$|\Leg_j|\le1$ in the formula for each coefficient, we have
\begin{equation*}
 |H_*(4^+)|\le\sum_{j=0}^{62}(2j+1)\int_I|H_*|\dd Y
 =63^2\int_I|H_*|\dd Y\,.
\end{equation*}
Since $J\ge7/22$ on $I$, it follows that
$\int_I J|H_*|\dd Y>7\cdot10^{-6}$.

The advantage of the integral estimate is that we need only an
$L^2$ estimate of the difference of the velocity gradients. Indeed,
identifying the phases as in Section~\ref{p:sec:limits}, we have
$\norm{M_R-M_*}_{2,I}\le10^{-12}+o(1)$ by~\eqref{p:trial},
\eqref{p:ball} and~\eqref{p:restore}. Here the norm is taken with
weight $J$, and we used $a_R\to a_0$, $\mathfrak b\to0$ and the
fact that $I$ is fixed. Also, $\norm{M_*}_{2,I}<225+210$ by the
above bound for $\xt{v_*}$. Denoting by $H_R$ the corresponding
coefficient for $M_R$ with wave number $a_R$, we obtain by the
Cauchy--Schwarz inequality
\begin{equation*}
 \int_I J|H_R-H_*|\dd Y
 \le \norm{M_R-M_*}_{2,I}\big(\norm{M_R}_{2,I}+\norm{M_*}_{2,I}\big)<10^{-8}
\end{equation*}
for all sufficiently large $R$. Hence $\int_I J|H_R|\dd Y>0$.
By the Poisson equation the periodic pressure of the exact solution
depends on both $x$ and $\theta$.

\begin{proof}[Proof of Theorem~\ref{Poiseuille}]
By Propositions~\ref{p:exteriorbound} and~\ref{p:compactbound} we
have~\eqref{p:energy-inv}. Together with~\eqref{p:allrows} this
gives Proposition~\ref{p:inverse}. The estimates for the response
to a change of speed and the additional phase row
give~\eqref{p:pivotdata}, hence the invertibility of~\eqref{p:fullinverse}.
The scalar inequalities verified in \file{combine.py} include the
energy estimate at $K=300000$, the lower bound for
$|\Phi\A^{-1}\partial_X w_0|$ and both inequalities in~\eqref{p:newtonbounds}.

We can therefore apply Proposition~\ref{p:fixedpoint} and
Lemma~\ref{p:wavenumber} with $a=a_R$ given by~\eqref{p:period}
for every sufficiently large $R$. By~\eqref{p:restore} we obtain
smooth travelling waves in the prescribed pipe, with the prescribed
flux for $\varkappa=1$ and the prescribed pressure gradient for
$\varkappa=0$. The nonzero traces $a_1,b_1$ in
Appendix~\ref{p:sec:profiles} give the dependence of the velocity on
$x$ and $\theta$. By uniqueness, the normalized pressure inherits
the rotational symmetry of the velocity. Section~\ref{p:pressure}
gives its dependence on both variables. Finally,
Proposition~\ref{p:strong} and~\eqref{p:actualnorm}--\eqref{p:constants}
give the concentration and the three limits in~\eqref{estP}.
Combining~\eqref{p:errorsconstants} with~\eqref{p:proposalconstants}
gives the stated bounds for the three constants.
\end{proof}

\appendix

\section{Computer-assisted estimates for plane Couette flow}\label{ap:channel}

\subsection{The comparison field and its moments}\label{c:sec:coordinates}

We first give the representation of the comparison field used in the proof of
Theorem~\ref{Couette}. We keep track of the normalization of the potentials, since the
corresponding factors for a velocity field and for a linear functional of the velocity
are reciprocal. Throughout this appendix we integrate in~$Y$ over the upper half of the channel.

\subsubsection*{Horizontal phases}
Let~$\phi_0=1$, $\phi_j(t)=\cos(jt)$ and~$\phi_{-j}(t)=\sin(jt)$ for~$j>0$. With this
convention $\phi_j'=-j\phi_{-j}$ for any signed integer~$j$. We use the
abbreviation~$(A,m,j)$ for~$A(Y)\phi_m(\theta)\phi_j(\zeta)$. For signed~$m$ and
$n\ge0$, let
\begin{equation*}
 p=a_0|m|,\quad q=b_0n,\quad k^2=p^2+q^2,\quad
 j=(-1)^m n,\quad \mathfrak m=(1+\ind_{m\ne0})(1+\ind_{n\ne0})\,.
\end{equation*}
For~$n>0$, the velocity corresponding to the two unnormalized scalar potentials~$d,\psi$
is the sum of the two columns in the following table.
\begin{equation}\label{c:phases}
\begin{array}{c|cc}
 &d&\psi\\ \hline
 X &(qd,m,j)&(-p\,\operatorname{sgn}(m)\psi',-m,j)\\
 Y &0&(k^2\psi,m,j)\\
 Z &(p\,\operatorname{sgn}(mj)d,-m,-j)&(-q\,\operatorname{sgn}(j)\psi',m,-j)
\end{array}
\end{equation}
For~$n=0$ there are three cases. For~$m=0$ the mean is~$d\ex$. For odd~$m$ only the
spanwise component~$(pd,m,0)$ occurs, and for even nonzero~$m$ we keep only the second
column of~\eqref{c:phases}. By the differentiation rule above, each column is divergence
free. Conversely, the normal velocity determines~$\psi$ and hence the longitudinal
velocity. The remaining horizontal component is transverse and determines~$d$. The
restriction on the phases and the exceptional cases for~$n=0$ follow from the
shift-reflection symmetry.

By~\eqref{c:symmetry}, the parity in~$Y$ of each potential is~$(-1)^{n+1}$ for~$m\ge0$
and the opposite for~$m<0$. The exceptional spanwise component for~$n=0$ and odd~$m$ is
even in~$Y$ for~$m>0$ and odd for~$m<0$. Thus at zero the values of the odd potentials
and the slopes of the even ones are omitted. The two columns are orthogonal in the
energy after summing across phases. In particular, their energies before normalization
are~$\kb^2/\mathfrak m$ times~\eqref{c:modes}, where~$\kb=k$ for~$k>0$ and~$\kb=1$ for
the mean.

\subsubsection*{Height data}
Table~\ref{c:tab:mesh} gives, in order from the centre to the upper wall, the horizontal
cutoffs~$(M,N)$ for the profile and the corresponding cutoffs and interior orders for
the adjoint tests. For the profile we use~$18$ interior functions per potential on each
interval. The last column gives the order~$J$ in~\eqref{c:Leg}. A dash indicates that
the corresponding calculation is unnecessary.

\begin{table}[ht]
\caption{Mesh in the wide channel. Each range of left endpoints runs up to the next row's first endpoint, with the step indicated. The last interval ends at~$26$.}\label{c:tab:mesh}
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Left endpoints & Step & Profile $(M,N)$ & Tests $(M,N,l)$ & $J$\\
\midrule
$0,\,0.25,\ldots,1.25$ & $0.25$ & $(26,32)$ & $(18,17,11)$ & 5\\
$1.5$ & $0.5$ & $(22,27)$ & $(18,17,11)$ & 7\\
$2$ & $0.5$ & $(16,21)$ & $(18,17,11)$ & 7\\
$2.5$ & $0.5$ & $(12,16)$ & $(18,17,11)$ & 7\\
$3$ & $0.5$ & $(11,14)$ & $(18,17,11)$ & 7\\
$3.5$ & $0.5$ & $(10,12)$ & $(14,11,11)$ & 7\\
$4$ & 1 & $(9,10)$ & $(11,10,11)$ & 10\\
$5$ & 1 & $(8,9)$ & $(8,10,11)$ & 10\\
$6$ & 1 & $(7,7)$ & $(6,10,11)$ & 10\\
$7$ & 1 & $(6,6)$ & $(4,10,11)$ & 10\\
$8$ & 2 & $(5,5)$ & $(3,10,16)$ & 16\\
$10$ & 2 & $(4,4)$ & $(3,10,12)$ & ---\\
$12$ & 2 & $(4,4)$ & $(3,7,12)$ & ---\\
$14$ & 2 & $(3,3)$ & $(3,6,12)$ & ---\\
$16$ & 2 & $(3,3)$ & $(3,5,12)$ & ---\\
$18,\,20$ & 2 & $(3,3)$ & $(3,4,12)$ & ---\\
$22,\,24$ & 2 & $(3,3)$ & --- & ---\\
\bottomrule
\end{tabular}
\end{table}

We order the indices~$m$ as~$0,1,-1,2,-2,\ldots$. For each~$m$ the potential for~$n=0$
comes first, followed by~$d,\psi$ for each positive~$n$ in increasing order. At each
joint we store all the values in this order and then the poloidal slopes in the same
order. Between two consecutive joints the interior coefficients are ordered by
potential, with the index of the interior function varying fastest.

At a change of resolution only the traces common to the two intervals are retained. The
modes which disappear are clamped to zero. At the last joint only the mean value is
free. We verify these conditions on the given field by reconstructing the traces
independently on the two sides of each joint.

For an interval of radius~$r$ the unnormalized interior functions are
\begin{equation*}
 \lceil\sqrt{2i+3}\rceil I\Leg_{i+1},\qquad
 r\lceil\sqrt{2i+5}\rceil I^2\Leg_{i+2}\quad(i\ge0)\,.
\end{equation*}
All polynomial coefficients are rational since
\begin{equation*}
 I\Leg_j=\frac{\Leg_{j+1}-\Leg_{j-1}}{2j+1}\quad(j\ge1)\,.
\end{equation*}
The endpoint polynomials interpolate~$d$ and~$(\psi,\partial_Y\psi)$, so that the
polynomial corresponding to a unit slope contains the length factor. Multiplying an
interior function by~$\sqrt r$ gives the normalization used for the tests. The squared
masses of the top derivatives are then~$2\lceil\sqrt{2i+3}\rceil^2/(2i+3)$
and~$2\lceil\sqrt{2i+5}\rceil^2/(2i+5)$, respectively.

Let us explain how we evaluate a functional on this space. Consider, for instance, the
joint at~$Y=2$. The adjacent intervals have radii~$1/4$ and cutoffs~$(22,27)$
and~$(16,21)$. For a poloidal test, denote by~$(b_-,c_-)$ the values of the functional
on the right endpoint value and slope functions of the left interval, and by~$(b_+,c_+)$
the corresponding values from the right interval. Since the poloidal potential~$\psi$
and its derivative~$\psi'$ are continuous across the joint, the contribution in
normalized coordinates is
\begin{equation*}
 (b_-+b_+)\psi(2)+(c_-+c_+)\psi'(2)\,.
\end{equation*}
Its norm is bounded by~$k^{-1/2}((b_-+b_+)^2/k^2+(c_-+c_+)^2)^{1/2}$ by~\eqref{c:tr}. If
the force vanishes on one side, the corresponding load is zero. We emphasize that the
test trace is still free when a harmonic of the comparison field disappears. For a load
evaluated on the unnormalized functions the conversion factor
is~$\sqrt{\mathfrak m}/\kb$ at a joint and~$\sqrt{r\mathfrak m}/\kb$ in the interior.
These factors are reciprocal to the potential normalization, since the load is a functional.

\subsubsection*{Rational calculation of the work}
We subtract the horizontal mean from the velocity given by~\eqref{c:phases}. For a fixed
real horizontal phase, let~$u_i,v_i$ be the Legendre coefficients of order~$i$ of the
streamwise and normal velocities, respectively, and let~$A_k$ be those of~$1$
or~$S+d_*'$. By orthogonality in the horizontal variables, the contribution of this
phase to~\eqref{c:worktable} on a given interval is
\begin{equation}\label{c:gaunt}
 -\frac{2r}{\mathfrak m}\sum_{i,j,k} u_i v_j A_k
 \left(\frac12\int_{-1}^1\Leg_i\Leg_j\Leg_k\dd\xi\right).
\end{equation}
Here~$\mathfrak m$ is computed as in~\eqref{c:phases} from the indices of the velocity
after differentiation of the potentials. We sum separately over phases of zero and
nonzero streamwise frequency.

To compute the triple integrals, we expand the Legendre polynomials by the recurrence
using integer numerators and common denominators. The average of a monomial of
degree~$t$ is zero for odd~$t$ and~$1/(t+1)$ otherwise. When~$k=0$ we check the
resulting table against~$\delta_{ij}/(2i+1)$. Applying the same diagonal mass to the
squares of the three components gives~$\norm{f_*}_2^2<1600$. In this way all the
comparisons with the endpoints in~\eqref{c:worktable} are rational and independent of
the samples plotted in Figure~\ref{c:fig:comparison}.

\subsection{Arithmetic and the residual}\label{c:sec:arithmetic}

The smallness of the residual in~\eqref{c:res} is due to cancellation between relatively
large terms. For this reason we use integer arithmetic with a fixed absolute error in
the quadratic flux. For the energy and adjoint estimates it suffices to bound the errors
about the computed binary64 values.

\subsubsection*{Arithmetic assumptions}
We use exact integers and rational operations, with checked ranges for fixed-width
products. For binary64 we assume round to nearest, gradual underflow, correctly rounded
elementary operations and square roots, and no overflow. Inner products are sums of the
indicated real products with no reduction of precision. A fused multiply-add is allowed.
The proof requires no assumption on the accuracy of the computed eigenvectors or on the
stopping criterion of an iterative solver.

The machine epsilon~$\epsilon_{\mathrm{mach}}=2^{-52}$ is twice the unit roundoff. In an
inner product of length~$l\le10^6$, the accumulated factor multiplying any one summand
differs from one by at most~$2l\epsilon_{\mathrm{mach}}/(1-2l\epsilon_{\mathrm{mach}})<4l\epsilon_{\mathrm{mach}}$.
This bounds the absolute error by~$4l\epsilon_{\mathrm{mach}}$ times the sum of absolute
products, with a separate underflow allowance. Thus, for centres~$A,B$ and nonnegative
entry radii~$R_A,R_B$, a radius for a product about its computed centre is obtained by
rounding up
\begin{equation}\label{c:radius}
 (|A|+R_A)R_B+R_A|B|+4l\epsilon_{\mathrm{mach}}\,|A||B|\,.
\end{equation}
Here absolute values are entrywise. The first two terms account for the perturbations of
the factors in exact arithmetic. For a scalar sum we add the radii
and~$\epsilon_{\mathrm{mach}}$ times the magnitude of the computed sum. For a square
root at~$x>2r>0$ we use~$r/\sqrt x+2\epsilon_{\mathrm{mach}}\sqrt x$, by rationalizing
the difference.

For positive sums and radii the programs enlarge a computed upper estimate~$x$
to~$x(1+32n\epsilon_{\mathrm{mach}})+10^{-280}$. The argument~$n$ accounts for the
length of the sum or dot product, with larger fixed allowances for the short
combinations below. Indeed, a product of at most~$8n$ relative factors with errors at
most~$\epsilon_{\mathrm{mach}}$ changes a positive contribution by at
most~$8n\epsilon_{\mathrm{mach}}/(1-8n\epsilon_{\mathrm{mach}})$ for~$n\le10^8$. This
also allows for rounding in the enlargement of the bound. We include the absolute
allowance before the square root in norm sums that may vanish. Even~$10^8$ errors of one
minimum normal number are smaller than~$10^{-280}$. Input arrays for the comparisons are
finite binary numbers regarded as exact. Norms of arrays use the Euclidean norm of all
entries, denoted~$\norm{\cdot}_{\rm F}$ for matrices.

\subsubsection*{Gauss nodes and Fourier phases}
For the normalized Legendre quadrature of order~$K$ we enclose the roots of~$\Leg_K$ in
disjoint intervals~$[(a-2)/2^{144},(a+2)/2^{144}]$ contained in~$(-1,1)$. We use
Newton's method to choose~$a$ and verify the sign change at the two endpoints exactly.
Indeed, for~$s=2^{144}$, by the formula for the Legendre polynomials,
$(2s)^j\Leg_j(x/s)$ is an integer for every integer~$x$. We evaluate these integers by
the three-term recurrence and check each division. Since there are~$K$ sign changes, all
the roots are accounted for.

The bound~$\norm{\Leg_j'}_\infty\le j^2$ follows from Markov's inequality. Thus at a
bracket endpoint the error in a value used by the table is at most~$4K^2/2^{144}$. The
weight for the \emph{average} on~$[-1,1]$ at a root~$\xi_i$ is
\begin{equation*}
 w_i=\frac{1-\xi_i^2}{K^2\Leg_{K-1}(\xi_i)^2}\,.
\end{equation*}
We estimate the numerator and denominator separately and check that the latter is
positive. The binary64 tables have radii~$2\epsilon_{\mathrm{mach}}|P|+2^{-118}$ for
values~$P$ and~$2\epsilon_{\mathrm{mach}} w_i$ for weights after checking the two
rational endpoints. The fixed-point tables below enclose both values and weights within
two integer units and the product~$w_i\Leg_j(\xi_i)$ within five.

When the size of the angular grid is a power of two, we use the cosine half-angle
formula from~$0,\pm1$, enclosing square roots by adjacent integers in units
of~$2^{-160}$ and assigning signs by quadrant. Rounding real and imaginary parts to the
fixed-point scale below gives error at most two units in complex modulus, checked
against the bracketing endpoints. For the other grid sizes occurring in the adjoint
calculation, we use symmetry to reduce the angle to~$[0,\pi/2]$ and approximate the
cosine by its Taylor polynomial of degree~$34$ with remainder at
most~$(\pi/2)^{36}/36!<10^{-26}$. The enclosure of~$\pi$
uses~$16\arctan(1/5)-4\arctan(1/239)$ with~$25$ alternating terms in each series. A
radius~$2^{-51}$ includes the rational Taylor error and the last rounding.

\subsubsection*{A bound for the fixed-point flux}
On an interval with cutoffs~$M,N,l$, we take~$\omega=2^{-100}$ as the integer unit. A
signed~$128$-bit word represents an integer times~$\omega$. Multiplication uses a split
product, discarding fractional units towards zero and checking the output range. For a
real angular phase containing~$s$ sines the coefficient in the nonnegative complex
quadrant is its real amplitude times~$(-\mathrm i)^s/\mathfrak m$. We add the shear
exactly and then round down the real and imaginary parts separately. The remaining
quadrants follow by conjugation and shift-reflection. Let~$A$ be the ceiling of four
times the sum of the absolute real and imaginary Legendre coefficients in the quadrant
over all three components. This bounds the sums of absolute complex coefficients on the
full grid.

We take~$K=2l+7$ Gauss nodes and choose the horizontal transform lengths~$N_x,N_z$ to be
the first powers of two strictly larger than~$4M,4N$, respectively. Thus the quadratic
frequencies are distinct on the grid and the Gauss rule integrates the product of the
stress and any Legendre polynomial of degree below~$K$ exactly.

We measure the error in units of~$\omega$. In evaluating a velocity coefficient at a
Gauss node, the error is at most~$4(l+4)+2A$ by input rounding, the Legendre table bound
and one truncation per real product. At an unnormalized transform stage the exact
partial sum is at most~$A$ in modulus. If the entering error is~$e$ with~$e\omega<1$,
the next error is at most
\begin{equation*}
 2e+2(A+1)+3\,.
\end{equation*}
Here the second term bounds the error in the Fourier phase factor, and truncating the
four real products in a complex multiplication gives an error at most~$2\sqrt2<3$.
Iterating over~$\log_2(N_xN_z)$ stages bounds the error of a velocity sample by
\begin{equation*}
 E=N_xN_z\big(4(l+4)+6A+6\big)\,.
\end{equation*}

The error in the product of two velocity samples is at most~$AE+(A+1)E+1$. The return
transform divides each butterfly by two. Exact intermediate magnitudes are at
most~$A^2$. Thus the error from the preceding stage is multiplied by at most one, and
the additional error per stage is at most~$2A^2+8$ including the two real halvings. A
bound for each output is
\begin{equation*}
 Z=AE+(A+1)E+1+(2A^2+8)\log_2(N_xN_z)\,.
\end{equation*}
The checks~$\omega\max(E,Z)<1$ justify the bounds on intermediate magnitudes by induction.

Let~$n=(4M+1)(4N+1)$. The root mean square error in the horizontal variables for the
three-by-three tensor is at most~$3\sqrt n\,Z\omega$ by Parseval. Exact projection on
the height polynomials cannot increase it, by discrete orthogonality at the Gauss nodes.
Rounding the weighted Legendre table and its multiplication adds at most~$K(5(A^2+1)+1)$
units per real moment. To pass from the moments to squared norms we use the inverse
masses~$2j+1$, whose sum is~$K^2$. A bound in the normalized tensor norm is therefore
\begin{equation}\label{c:fluxloss}
 3\omega\left((1+\lfloor\sqrt n\rfloor)Z+
 (1+\lfloor\sqrt{2n}\rfloor)K^2(5(A^2+1)+1)\right)\,.
\end{equation}
Here the integer bounds round strictly upwards even at a perfect square. For an interval
of length~$2r$ we allow eight times~\eqref{c:fluxloss} times~$\sqrt{2r}$, allowing even
for reflected and transposed copies. Pairing with the gradient of a unit test and
applying the Cauchy--Schwarz inequality gives the corresponding estimate in the dual norm.

\subsubsection*{Assembly of the residual}
We calculate the nine entries of the gradient from~\eqref{c:phases}. Horizontal
differentiation replaces~$\phi_m$ by~$-ma_0\phi_{-m}$ or~$\phi_j$ by~$-jb_0\phi_{-j}$.
For a real test with~$s$ sines, we take the real part of~$\mathrm i^s$ times the
matching complex flux coefficient, with the minus sign of~\eqref{c:weak}. The symmetry
in the spanwise phase and reality give this rule also when both frequencies are nonzero.
For the diffusion term we use~\eqref{c:modes} by polarization with the
factor~$\kb^2/\mathfrak m$ on raw coordinates and height masses~$2r/(2j+1)$. All these
operations on the stored moments and test polynomials use common integer denominators.

As in Appendix~\ref{c:sec:coordinates}, at each joint we add the two signed
contributions before division. We then apply~\eqref{c:tr} to the resulting loads, the
bound~$\sqrt Y$ to the axial mean and the factor~$1/\sqrt2$ to the normalized array of
interior loads. Adding the losses in~\eqref{c:fluxloss} over the intervals gives the
desired estimate. The contribution of the last joint alone is at
most~$4.475\cdot10^{-12}$ and is included in the first term of~\eqref{c:res}.

\subsection{Pointwise estimates and lower bounds for the quadratic forms}\label{c:sec:strain}

\subsubsection*{From polynomials to pointwise inequalities}
On each height interval we use~$t=(1+\xi)/2$ and the Bernstein
polynomials~$B_i^j(t)=\binom ji t^i(1-t)^{j-i}$. The identity
\begin{equation*}
 \Leg_j(2t-1)=\sum_{i=0}^j(-1)^{j-i}\binom ji B_i^j(t)
\end{equation*}
follows by differentiating~$t^j(t-1)^j/j!$ a total of~$j$ times. We multiply
by~$(t+1-t)^{21-j}$ to pass to degree~$21$. Thus the coefficients in the Bernstein basis
are obtained using integers and common denominators. Since the Bernstein polynomials are
nonnegative and sum to one, the field at any fixed angle is a convex combination of its
control values.

For each Bernstein coefficient of~$(F,\nabla F)$ we sum the absolute values of the
horizontal coefficients of each entry and take the Euclidean norm of the resulting
vector. The computed maximum is below~$1000$. Allowing for arithmetic, the resulting
bounds are less than~$1001$. Removing a horizontal mean only decreases the
horizontal~$L^2$ norm. This proves the two supremum bounds used
after~\eqref{c:worktable}, since~$S+1001<1200$.

\begin{table}[ht]
\centering
\caption{Constants in the strain and transport estimates. Each row starts at~$Y_l$ and ends at the next endpoint in Table~\ref{c:tab:mesh}. The last row applies on all four indicated intervals.}\label{c:tab:bounds}
\small
\begin{tabular}{@{}r rrrr rrrr@{}}
\toprule
&\multicolumn{4}{c}{Strain in~\eqref{c:compact}}&\multicolumn{4}{c}{Bounds for the correction~$F$}\\
\cmidrule(lr){2-5}\cmidrule(l){6-9}
$Y_l$ & $x$ & $y$ & $z$ & $s$ & $A$ & $B$ & $D_1$ & $G$\\
\midrule
0 &81&24&60&26\\
0.25 &77&29&58&36\\
0.5 &73&45&49&52\\
0.75 &69&58&34&60\\
1 &64&64&20&61\\
1.25 &40&40&13&80\\
\addlinespace
1.5 &28&23&15&81&28&3.1&0.91&65\\
2 &20&8&20&81&28.1&1.4&0.16&45\\
2.5 &19&5&20&80&25.5&0.82&0.028&37\\
3 &17&6&17&79&20&0.47&0.007&31\\
3.5 &12&5&13&82&14&0.27&0.005&23\\
4 &9&5&10&82&9.3&0.15&0.003&16\\
\addlinespace
5 &&&&&3.6&0.043&0.0006&6.5\\
6 &&&&&1.3&0.012&0.00014&2.3\\
7 &&&&&0.41&0.0032&0.00003&0.76\\
8 &&&&&0.14&0.00082&0.00001&0.24\\
10 &&&&&0.023&0.000053&0.000001&0.02\\
12 &&&&&0.014&0.000004&0.000001&0.0015\\
14 &&&&&0.013&0.000001&0.000001&0.00011\\
16 &&&&&0.013&0.000001&0.000001&0.000008\\
$18,20,22,24$ &&&&&0.013&0.000001&0.000001&0.000001\\
\bottomrule
\end{tabular}
\end{table}

For~$5\le Y<10$ we take~$s=S/2$ and~$x=y=z=\lceil4G\rceil/4$. Beyond~$10$ we use~$G$
itself for all three entries. Above~$26$ the four exterior bounds are~$(0.02,0,0,0)$. In
particular Table~\ref{c:tab:bounds} gives
\begin{equation*}
 \int_{10}^H G\dd Y=0.043244,\qquad
 \int_{10}^H(Y-10)G\dd Y=0.050308\,.
\end{equation*}

We give the error estimates for the pointwise bounds. The integer ratios have relative
error below~$10^{-14}$ for nonzero entries and the trigonometric values have absolute
error below~$10^{-15}$. There are at most~$5265$ terms per positive sum, and each of the
two angular matrix products has inner length below~$100$. With the coefficient bound
above, the summation estimate in Appendix~\ref{c:sec:arithmetic} gives errors
below~$10^{-8}$ both in each matrix entry and in the interpolation loss. In estimating
the latter we include the weights~$5m^2/64^2,5n^2/128^2$ inside the sums. For the
exterior bounds the sums themselves are below~$100$. Using unit
roundoff~$\epsilon_{\mathrm{mach}}/2$, the summation error here is bounded
by~$100(5265\epsilon_{\mathrm{mach}}/2)/(1-5265\epsilon_{\mathrm{mach}}/2)<6\cdot10^{-11}$.
The allowance~$10^{-10}$ also covers the ratios and Euclidean norms.

For the rounded matrix after the diagonal subtraction in Section~\ref{c:sec:finite}, we
require the three computed leading minors to exceed~$10^{-6},10^{-5},10^{-3}$
respectively. Its entries are bounded by~$1200$. The errors in expanding the two
determinants are at most~$10\epsilon_{\mathrm{mach}}(1200)^2$
and~$100\epsilon_{\mathrm{mach}}(1200)^3<10^{-4}$, respectively. Thus the rounded matrix
is positive definite. The extra diagonal subtraction~$10^{-5}$ covers the entry errors
in operator norm and the error in interpolation loss. This proves the stated lower bound
throughout each interval.

\subsubsection*{From the lower form to observations}
On the four transition intervals, the sixteen equal subdivisions have length~$1/64$ in
the cutoff variable~$t$ of~\eqref{c:Z}. We use the left endpoint for the positive
product in~\eqref{c:lambda}, the right endpoint for the other occurrences of~$\chi,U$,
and the larger endpoint values for~$\chi',|\chi''|,(\chi'')_+$. The maximum of~$\chi'$
occurs at a joint. On each of the four intervals we round the minimum of the sixteen
lower bounds for~$\lambda_k$ down to a multiple of~$1/4$ and the maximum of the sixteen
upper bounds for~$\ell_k$ up to a multiple of~$1/4$. To allow for rounding, we subtract
a further~$1/4$ from the first bound and add~$1/4$ to the second. On replay we check
both inequalities again with rational arithmetic, replacing~$1/k$ in the costs
by~$j/10^{12}$, where~$j$ is the least positive integer satisfying~$j^2k^2>10^{24}$.
When~$v$ is absent, we keep~$\ell_k=0$. For~$m=0$ above~$1.5$ we
use~$-(\lceil G/2\rceil+1)/4$ for~$\lambda_k$.

In the finite rectangle no matrix is needed for a block if~$\mu\le0$ on each relevant
interval. For every other block we check the tail inequality following~\eqref{c:Leg} on
all such intervals. All comparisons after the rounding to quarters are dyadic. Of
the~$33\cdot17$ blocks, $124$ require a matrix. In the skipped blocks~$-\mu\ge2.75$. In
the retained ones~$\gamma J(J+1)/(2r^2)-\mu\ge18.75$. For~$k>0$ we use the normalized
potentials of~\eqref{c:modes} with~$q=b_0n\ge0$. Since~$\partial_X=a_0\partial_\theta$
differentiates the streamwise phases in~\eqref{c:phases},
\begin{equation*}
 u=(qd+\partial_X\psi')/k,\qquad v=k\psi,\qquad
 |h|^2=|d|^2+k^2|\psi|^2+|\psi'|^2
\end{equation*}
after summing the squared amplitudes over phases. The mean has only~$u=d$. It is
convenient to subtract~$z|h|^2$ and add the terms~$(z-x)|u|^2+(z-y-\ell_k)|v|^2+2s\real(u\bar v)$.
We perform the multiplication by~$\xi$ by means of the three-term Legendre recurrence.
We use the masses~$2r/(2j+1)$ and the interior factor~$\sqrt r$ of
Appendix~\ref{c:sec:coordinates}. We enclose these factors and the shape entries with
relative radius~$8\epsilon_{\mathrm{mach}}$ and the polarization coefficients
with~$32\epsilon_{\mathrm{mach}}$. The numerators of the latter after clearing~$k^2$ are
small dyadics. Applying~\eqref{c:radius} to the projected forms and adding shared
entries gives the centre~$A$ and radius~$R_A$ of~$A_0$.

Let~$M$ be the projected mass matrix plus~$10^{-4}$ times the full vertical derivative
matrix on the retained space. For each negative generalized eigenvalue
of~$(A+A^\top)/2-3\cdot2^{-18}I$ relative to~$M$ we take an~$M$-normalized eigenvector~$v$
and form the row~$\sqrt{-\lambda}\,v^\top M$ for eigenvalue~$\lambda$. We obtain a
candidate for~$Q$ in~\eqref{c:matrix} by a Cholesky factorization.

To verify the two resulting binary arrays, we compute the discrepancy
in~\eqref{c:matrix} with~$A$ and add to its Frobenius norm
\begin{equation*}
 \norm{R_A}_{\frob}+16W\epsilon_{\mathrm{mach}}\big(\norm A_{\frob}+
 \norm{P_0}_{\frob}^2+\norm Q_{\frob}^2+W\big)
\end{equation*}
with the positive sum allowances of Appendix~\ref{c:sec:arithmetic}. Here~$W$ is the
block dimension. The factor~$16W\epsilon_{\mathrm{mach}}$ covers two products and the
additions by~\eqref{c:radius}. We check the inequality for every required block,
including those for which no rows were chosen.

\subsection{Estimates for the adjoint equation}\label{c:sec:columns}

We now estimate~$L^\top z_i-P_i$ on the full energy space. We distinguish the errors in
the force, which is paired with a velocity field, from those in the moments, which are
paired with the coordinates of this field. We will thus need two different consequences
of the energy bound.

\subsubsection*{Moments of the stress}
For the field discarded in Section~\ref{c:sec:finite}, we integrate the squared
gradients at~$l+4$ Gauss points using~\eqref{c:radius}. Above the joint at~$4$ we bound
the weight in~\eqref{c:norms} by its right endpoint value on each interval. Multiplying
the square root of the sum by~$20$ bounds the operator error by~$2.738\cdot10^{-6}$.

On each interval the product of the retained field and the gradient of a test has
frequencies in the rectangle~$(M,N)$ obtained by adding their respective cutoffs in each
angle. We keep this rectangle with the~$J$ interior rows of Section~\ref{c:sec:finite}
and all the value and slope rows. We multiply the trial velocity and the symmetric test
gradient by the square root of the physical Gauss weight, leaving the base field
unweighted. In forming~$\nabla_0 z_i+(\nabla_0 z_i)^\top$, we double the diagonal
entries and use each stored off-diagonal sum in both positions.

We take~$4(\lfloor M/2\rfloor+1)$ equally spaced streamwise angles and~$N+1$ equally
spaced midpoint angles on~$(0,\pi)$ in the spanwise direction. Reflection with a
half-period streamwise shift supplies the other half of the spanwise grid. The paired
products have frequencies at most~$2M,2N$, strictly below the corresponding full grid
sizes. Dividing the horizontal averaging factors equally between the two sides, we
obtain an isometry on the allowed trigonometric polynomials. Its transpose gives the projection.

To see how the symmetry enters the horizontal transforms, consider the derivative in
direction~$j$ of component~$i$. We associate with it the two parities
\begin{equation*}
 o=m+\ind_{i=3}+\ind_{j=3}\pmod2,\qquad
 f=\ind_{i=2}+\ind_{j=2}\pmod2\,.
\end{equation*}
For an undifferentiated component we take~$o=m+\ind_{i=3}\pmod2$ and~$f=\ind_{i\ne2}$.
An odd value of~$o$ corresponds to a sine in the spanwise direction. The real streamwise
evaluation uses the cosine and negative sine columns after multiplication
by~$\mathrm i^{o+f}$ on the pair of real coordinates. We invert this signed permutation
to store the amplitudes of~\eqref{c:phases}. The transpose returns them to their
original positions. Differentiation and multiplication by wave numbers therefore require
only signed partial permutations and diagonal multipliers. The code checks that each
such term has distinct sources and distinct destinations.

For the stiffness term we use the Legendre masses in~\eqref{c:modes}. We subtract
interior observations locally. Since a joint observation is to be subtracted only once,
we assign it to the interval on the right. There is no observation on the last free
mean. As before, we add neighbouring loads before applying~\eqref{c:tr}. This includes
the joint at~$22$, where the trial velocity may be nonzero.

\subsubsection*{Arithmetic error as a dual norm}
For a wall matrix with centre~$A$, entry radius~$R_A$ and inner length~$l$, let
\begin{equation*}
 e_A=\norm{R_A}_{\frob}+4l\epsilon_{\mathrm{mach}}\,\norm{|A|+R_A}_{\frob}\,.
\end{equation*}
By~\eqref{c:radius}, the error on an input array~$c$ is at most~$e_A\norm c_{\frob}$.
For stiffness the error matrix on a block is bounded entrywise
by~$R_A+4l\epsilon_{\mathrm{mach}}|A|$, since only the centre enters the dot products.
We multiply its Frobenius norm by the norm of that block of input coefficients and sum
the squares over the angular blocks. To estimate the gradient norm we pair the computed
action~$g$ with~$c$ and add the action error times~$\norm c_{\frob}$
and~$8l\epsilon_{\mathrm{mach}}\norm c_{\frob}\norm g_{\frob}$, now with~$l$ the number
of scalar products in the sum.

For each angular term in the symmetric gradient, we multiply
\begin{equation*}
 e_A\norm c_{\frob}+128\epsilon_{\mathrm{mach}}\norm{\widehat{Ac}}_{\frob}
\end{equation*}
by an upper bound on its largest absolute multiplier. The hat denotes the computed
array. The factor~$128\epsilon_{\mathrm{mach}}$ covers the polarization square root and
division, scalar multiplications and at most fifteen additions. In the projection we
apply the angular map first. Per unit norm of the force, we therefore
multiply~$e_A+128\epsilon_{\mathrm{mach}}\norm{|A|+R_A}_{\frob}$ by the same multiplier
bound. We sum over the terms in each direction.

Let~$\epsilon_{\mathrm{ang}}<10^{-7}$ bound the error of each horizontal transform by
the matrix estimate above. Let~$B$ bound the base components in absolute value and~$e$
their evaluation error. The grid error is bounded by the norm of the computed symmetric
gradient times
\begin{equation*}
 3e+4B(5\epsilon_{\mathrm{ang}}+64\epsilon_{\mathrm{mach}})\,.
\end{equation*}
Indeed, the accumulated operator error of the four transforms is at
most~$(1+\epsilon_{\mathrm{ang}})^4-1<5\epsilon_{\mathrm{ang}}$. Each contraction has
three terms and operator norm at most~$3B$ on the six stored entries. Hence the
contribution of the error in forming the gradient is at most~$3B$ times the norm of that error.

On an interval~$[Y_l,Y_r]$, the local velocity norm per unit energy is at most
\begin{equation*}
 \max\big(1.36,\sqrt{(Y_r^2-Y_l^2)/2}\big)
\end{equation*}
by horizontal Poincar\'e and~$|d(Y)|\le\sqrt Y\norm{d'}_2$ for the mean. Orthogonal
projection preserves this upper bound, which multiplies the errors on the grid and in
the symmetric gradient. For the stiffness, projection and assembly errors, we use
instead the bound on the norm of the coordinates
\begin{equation*}
 \big(1/2+\max(1.36,Y_l)+\max(1.36,Y_r)\big)^{1/2}
\end{equation*}
from the interior mass and the two trace bounds. We allow~$16\epsilon_{\mathrm{mach}}$
times the sum of the input norms for adding stiffness and subtracting the observations,
and again for combining neighbouring traces with their trace bounds. All positive sums
use the allowances of Appendix~\ref{c:sec:arithmetic}.

Taking the Euclidean norm over the batches gives four bounds, for the gradient, the
joints, the interiors and the arithmetic errors, respectively. Thus by the triangle
inequality in~\eqref{c:adj}, we add the last three bounds to the product of the first
one and the norm bound for the discarded operator.

\subsection{Reproducing the computations}\label{c:sec:replay}

The directory \href{\codetree/NagataPCF}{\file{NagataPCF}} contains the verification
programs and the original records for plane Couette flow. The data for
Figure~\ref{c:fig:comparison} are in \href{\codetree/figures/data}{\file{figures/data}}.
The mesh, cutoffs and dyadic coefficients of Appendix~\ref{c:sec:coordinates} are
in~\file{core.npz}, with SHA-256 digest
\begin{center}\small\ttfamily
3adca5093cb7fc2cc9ac41b4126bf10a\\
909871d73093406ff06bcfda2a9944f5
\end{center}
The calculation requires Python, NumPy, SciPy and a C11 compiler supporting signed
128-bit integers on a little-endian machine. The versions used are listed in the
repository.

We ran~\file{python3 -B replay.py} in~\file{NagataPCF}. This command verifies the
manifest, runs four consistency tests and recomputes
the residual, pointwise bounds, moments~\eqref{c:worktable}, lower matrices and
discarded operator bound. The errors in~\eqref{c:lamwork} and the transition
coefficients in Appendix~\ref{c:sec:strain} are checked by rational comparisons. For the
adjoint estimates this command sums the saved entries with a relative rounding allowance
of~$10^{-7}$, without recomputing the adjoint actions.

The original calculation used~$60$ batches, $59$ of size~$16$ and one of size~$13$. The
original gradient and defect bounds round up to~$729.561$ and~$0.021331$, respectively.
Summing the rounded entries with the truncation allowance of Section~\ref{c:sec:finite}
gives the slightly larger defect bound~$0.021332$, still below~$0.022$. To repeat the
full calculation one uses a new directory name in the command
\begin{center}
\file{python3 -B replay.py --full generated-tests}
\end{center}
This generates the tests, checks every batch against its observation rows and enforces
the bounds of Section~\ref{c:sec:finite}. The generated arrays (about~$1.4$~GiB) can be
checked again by replacing~\file{--full} with~\file{--verify}. We did not repeat the
full calculation in preparing this manuscript.

We point out that the numerical eigenvectors can change sign or basis from one run to
another. Thus agreement of the row counts in~\eqref{c:matrix} alone does not
imply~\eqref{c:adj}. The observation rows for each batch must agree with the actual
ones, as checked by their digest. The shorter calculation checks the recorded totals
separately from the new matrix calculation. Independent reproduction requires a full
calculation with matching rows.

\section{Computer-assisted estimates for pipe Poiseuille flow}\label{ap:pipe}

\subsection{Arithmetic assumptions}\label{ap:arith}
The programs and data in the directory
\href{\codetree/InverseReynolds}{\file{InverseReynolds}} are part of the proof.
The prescribed data are the three profiles in
Appendix~\ref{p:sec:profiles}, the table \file{compact.dat} and
the real measurement matrices in \file{measurements.npz}. Their
digests are specified in \file{pipe-inverse/combine.py}. All other
data are given explicitly in the source or generated as candidates
for the verification. We use the real Fourier conventions, the
integrated polynomial bases and several arithmetic routines from
the proof for plane Couette flow in Appendix~\ref{c:sec:replay}.
For this reason \file{InverseReynolds} and \file{NagataPCF} should be kept
in the same parent directory.

We distinguish the following three kinds of calculations.
\begin{enumerate}
\item For exact rational calculations we use unbounded integers
or check the ranges of the fixed-width arrays. For the nonlinear
convolution we use the explicit integer error bounds in
Appendix~\ref{p:sec:profiles}.
\item For the Gram matrices on the compact intervals and the
adjoint estimates we use IEEE binary64 arithmetic with rounding to
nearest, ties to even, gradual underflow, correctly rounded square
roots, ordinary integer conversion and the usual arithmetic
operations. Fused multiply-add is allowed. The dot products to be
verified are evaluated explicitly. We assume correct execution of
the language, compilers and array operations under these conventions.

In the interval computations we use $\epsilon_{\mathrm{mach}}=2^{-52}$ as an
upper bound for the relative roundoff. For a sum of at most $n$
positive terms we may multiply by $1+32n\epsilon_{\mathrm{mach}}$ and add
$10^{-280}$. In \file{dual.py} the sums used to compute norms have
length at most $10^8$. We add $10^{-280}$ before taking the square
root and use a factor of at least $1+16n\epsilon_{\mathrm{mach}}$. For the last
seven nonnegative quantities in~\eqref{p:batch} we include the
additional factor $1+32\cdot10^8\epsilon_{\mathrm{mach}}$ and an absolute
allowance.

The absolute allowances account for underflow in summing squares.
In particular, the norm computed for the assembled array is at
least $10^{-140}$. Thus the error allowed in the assembly alone
is at least $256\epsilon_{\mathrm{mach}}\,10^{-140}$. Even after multiplication
by $10^{100}$, a subnormal error of size $2^{-1074}$ is less than
$10^{-220}$. The assembly allowance therefore bounds the sum of
these errors for the stated array sizes.

For each spectral gap evaluated by a hypotenuse routine, we check
that its square differs from the sum of the two squares by at most
$16\epsilon_{\mathrm{mach}}$ times that sum. The nonzero inputs are in the normal
range. We also test the native product routines on subnormal inputs
and outputs.
\item The numerical solutions of linear and nonlinear equations,
interpolations, eigenvectors and square factors give only candidate
coefficients. We draw no conclusion about their accuracy from the
termination of a solver. In particular, any other choice of adjoint
columns satisfying the same estimates for the same measurements
would suffice. After rounding or compressing these columns we
recompute the signed terms in~\eqref{p:adjload}.
\end{enumerate}

\subsection{Estimates for the adjoint equation}\label{p:sec:adjoints}

In view of Section~\ref{p:sec:ext}, we have~\eqref{p:energy-inv}. To apply
Proposition~\ref{p:inverse} it remains to prove~\eqref{p:allrows}. For each real
measurement $P$ we construct a divergence-free test function $z$ and estimate $\et z$
and $\norm{P-\A^* z}_{\X^*}$. Taking $P=\Phi$ gives the additional test function needed
to determine the speed.

We emphasize that although $z$ can be chosen in a finite dimensional space, we have to
estimate $Ph-(\A h)z$ for an arbitrary $h\in\X$. To this end we integrate by parts on
each radial slab, so that the derivatives fall on the known fields. We can then estimate
the integrals and the boundary terms involving $h$ also for the modes omitted in
constructing $z$.

\subsubsection*{Admissible tests and the force on a slab}
As in~\eqref{p:potentials}, we use the real axial cosine and sine basis of
frequency $ma$, $m\ge0$. In these coordinates $\partial_X=ma\,Q_*$, where
$Q_*(u,v)=(v,-u)$. For $n>0$ the flat velocity of $h$ is given by
\begin{equation}\label{p:polgeom}
 \begin{aligned}
 (Jh_x,Jh_y,h_z)&=(\tilde h_x,\tilde h_y,\tilde h_z),\\
 \tilde h_x&=(nb\,D+ma\,Q_*\psi')/k_f,\qquad \tilde h_y=k_f\psi,\qquad
 \tilde h_z=-(-1)^m(ma\,Q_*D+nb\,\psi')/k_f .
 \end{aligned}
\end{equation}
The terms containing $Q_*$ vanish when $m=0$. For $n=0$ we use the conventions
following~\eqref{p:potentials}. Including both phases in the Euclidean norm of the
coefficients, we obtain by the orthogonality of the two terms in~\eqref{p:polgeom}
\begin{equation}\label{p:potnorm}
 \begin{aligned}
 |\tilde h|^2&=|D|^2+|\psi'|^2+k_f^2|\psi|^2,\\
 |\tilde h'|^2&=|D'|^2+|\psi''|^2+k_f^2|\psi'|^2.
 \end{aligned}
\end{equation}

We use the endpoint traces and the radial functions in~\eqref{p:shapes} on each slab. In
order to cancel the negative powers of $J$ in the adjoint equation, for every
nonconstant harmonic of the test function we let $D=J^3\widetilde D$,
$\psi=J^4\widetilde\psi$, except on the slab containing the axis. We determine the
endpoint data of the new potentials from the physical traces by differentiating these
identities. We divide the interior coefficients by the corresponding power of $J$ at the
midpoint. For the pure mean we use the physical scalar polynomial. Since we only require
the mean to vanish at $Y=0$, outside the support of the fluctuations we can extend it by
its constant endpoint value up to the wall, extending the other components by zero.

On the last slab both the reference field and the test functions have only $n=0$. At the
axis we require $D=0$ for the swirl and $\psi=\psi'=0$ for the poloidal potential. For
the adjoint tests we further impose $\psi'''=0$ there by subtracting a multiple of the
last clamped interior polynomial. This leaves all traces at the other end unchanged.
Consequently the nonconstant axial components of the tests have zero radial derivative
at the axis and the transverse components vanish at least to first order. The pure mean
is still a scalar polynomial. In particular the resulting fields belong to $H^1$ on the
physical disk.

We regard the computed test coefficients as exact binary numbers before applying the
exact maps for the potentials. We check the agreement of the endpoint values and
poloidal derivatives at every knot, including the zero extensions at changes of Fourier
cutoff, as well as the conditions at the wall, the axis and $Y=0$. Since the partition
of $[-10,6]$ consists of exactly the same $30$ slabs as in the compact calculation, the
interior coordinates entering the measurements are unchanged.

Let us now compute the functional $(\A h)z$. As in Section~\ref{p:sec:compact}, we write
$V_0=A(Y)\ex+f_0$. Letting $\mathcal K(v_x,v_y,v_z)=(0,v_z,-v_y)$, on each open slab
$(l,r)$ we set
\begin{equation}\label{p:adjvol}
 \begin{aligned}
 \Delta z&=z''-(\eps/J)z'+\partial_X^2 z+
                   J^{-2}(\partial_Z+\eps\mathcal K)^2 z,\\
 L_z&=-\Delta z-A\partial_X z+A' z_x e_y
                        -(Gz+(Gz)^T)f_0 .
 \end{aligned}
\end{equation}
We claim that
\begin{equation}\label{p:adjload}
 (\A h)z=\sum_{l,r}\left\{\int_l^r J\av{h\cdot L_z}\dd Y+
                   [J\av{h\cdot z'}]_l^r\right\}
            +1000\Phi(h)\Phi(z) .
\end{equation}
Indeed, we integrate the diffusion term by parts on each slab. The boundary term at the
axis vanishes for smooth fields and hence by density. In the convection term we
integrate by parts on the whole pipe, leaving the derivative on $A$ in the term
involving $A'$. Thus the convection terms at the common endpoints cancel.

Observe that where $z$ is a constant axial vector, $L_z=A'z_x e_y$. Since $\av{h_y}=0$
at each radius, this term makes no contribution. We omit the radial mean of the force
throughout. For the pure axial mean the differentiated term is $-(Jz_x')'$, so we do not
need to prescribe the radial derivative of this component at the axis.

On an ordinary slab with $L$ interior functions, $D,\psi$ have degrees at most
$L+4,L+7$, respectively. Each nonconstant component of the physical test is divisible by
$J^2$. On the last slab $n=0$, and $z_i'+\eps z_i/J$ is divisible by $J$ for each
transverse component. Moreover $z_x'=0$ at the axis for the nonconstant axial component.
Thus the apparent singularities in~\eqref{p:adjvol} cancel. We check that every
polynomial division has zero remainder. If $v_d$ bounds the degrees of the background
field including $A$, the degrees of the force polynomials with their respective factors
of $J$ are strictly less than
\begin{equation}\label{p:gaussorder}
 K=L+v_d+9 .
\end{equation}
The horizontal cutoffs are the sums of the respective cutoffs of the two factors.
By~\eqref{p:polgeom}, in pairing with the flat components $\tilde h$, the factors in the volume
and endpoint terms are $1,1,J$, respectively. For the pure mean the factor is $J$.

We can now see why only finitely many coefficients of $h$ enter the calculation. On each
ordinary slab we expand $h$ in the basis of Section~\ref{p:measurements}, with the
interior functions given by~\eqref{p:shapes}. Here we use the \emph{unweighted} basis.
The lowest Legendre degree of an interior function of index $j$ in a velocity component
is at least $j$. By orthogonality and~\eqref{p:gaussorder}, after including the above
factors in the force we may omit the degrees $\ge K$ of the trial field in the volume
integral. In particular, all interior functions of index $\ge K$ make zero contribution.
The $K$-point Gauss rule integrates the remaining products exactly.

We keep the two endpoint traces separately and add the signed fluxes from the two
adjacent intervals at each knot. We include the phase term at zero and subtract the
given measurement in the same coordinates. The argument for finite expansions extends to
$h\in\X$ by the $L^2$ convergence of the series for $D'$ and $\psi''$.

\subsubsection*{The dual norm of the loads}
Fix the absolute indices $(m,n)$ of one harmonic of $h$. For $m=0$, $n>0$,
the two polarizations are orthogonal in~\eqref{p:trial} and we treat them
separately. In the following estimates $h$ denotes the corresponding part
of the field. As in~\eqref{p:trial}, the weight on $Gh$ is $W^t$, with
$t=2$ for waves, $t=1$ for the streak and $t=4$ for the roll. Let
\begin{equation*}
 g(J)=\sqrt{(maJ)^2+(nb-\eps)_+^2}.
\end{equation*}
For pure swirl and for the axial mean streak we replace $(nb-\eps)_+$ by $\eps$ and $nb$,
respectively. Thus the covariant horizontal gradient has a spectral gap of at least
$g(J)/J$ on each of these spaces.

We first estimate the traces. Since each nonconstant harmonic vanishes on the wall and
the functions $g(J),W$ are nonincreasing in $Y$, we have
\begin{equation}\label{p:traceadj}
 |h(Y)|^2\le 2\int_{Y_l}^Y|h||h'|\dd y
       \le \frac{\norm{W^tGh}_2^2}{g(J)W^{2t}} .
\end{equation}
By~\eqref{p:polgeom}, the corresponding bound for $|\tilde h|^2$ is obtained by multiplying by
$\max(1,J^2)$, or by $J^2$ if only $\tilde h_x,\tilde h_y$ occur, and by $1$ for swirl. For the pure
mean we have
\begin{equation}\label{p:tracepure}
 |u(Y)|^2\le \norm{Wu'}_2^2\,\omega(Y),\qquad
 \omega(Y)=
 \begin{cases}
   \min(|Y|,2/\eps),&Y\le0,\\
   Y/J,&Y>0 .
 \end{cases}
\end{equation}
Indeed, by~\eqref{p:meantrace} it suffices to bound the integral of $1/(JW^2)$. To the
left of zero this integral is at most $(\log J_0+1/2)/\eps$ and also at most $|Y|$. To
the right we bound the integrand by its value at $Y$.

In view of~\eqref{p:potnorm} we apply the square roots of these estimates to the load
vectors corresponding to $(D,\psi',k_f\psi)$, dividing the $\psi$ load by $k_f$. For
each harmonic pair we sum the norms over the knots by the triangle inequality. We then
take the Euclidean norm over the pairs and, for a batch of tests, also over the separate
test index.

We next estimate the interior terms. On an ordinary slab $[l,r]$ the unweighted
integral of $|\tilde h'|^2$ is bounded by the local squared gradient norm times
\begin{equation}\label{p:interioradj}
 c_*=\frac{\max\{1/J(r),\ J(l)(1+(\eps/g(J(r)))^2)\}}{W(r)^{2t}} .
\end{equation}
The first entry comes from $\tilde h_z=h_z$. The second follows from $(Jh_i)'=Jh_i'-\eps h_i$
and the radial and horizontal energies. We retain only the entries corresponding to the
components present. For the pure mean we take $1/(J(r)W(r)^2)$.

By~\eqref{p:potnorm} and~\eqref{p:shapes}, the integral of $|D'|^2+|\psi''|^2$ is at
least twice the sum of squares of the interior coefficients. Indeed, the Legendre factor
of degree $j$ is $2(1+\lfloor\sqrt{2j}\rfloor)^2/(2j+1)\ge2$, and the differentiated
endpoint interpolants have lower degrees. Hence we multiply each squared interior load
by $c_*/2$, sum over polarizations, harmonics, intervals and tests, and take the square
root. We include all measurement entries outside the support of the force and add the
endpoint and interior estimates.

On the slab containing the axis, we keep the endpoint loads at $l$ as above and estimate
the volume integral directly. Let $r=1/\eps$, $7\le l<r$. Only $n=0$ occurs
in the force. For even $m>0$ we separate an arbitrary constant axial force pair $b_1$
from $(L_z)_x$. Its contribution is an endpoint term, since
\begin{equation*}
 \int_l^r b_1\cdot Q_*\psi'\dd Y=(Q_* b_1)\cdot\psi(l).
\end{equation*}
Indeed, $\psi'$ is integrable by~\eqref{p:traceadj}, and a nonzero limit of $\psi$ would
contradict $\int J|h_y|^2\dd Y<\infty$. As $b_1$ we take a computed approximation to the
ordinary average and regard it as exact. Subtracting this constant from the force thus
adds two signed endpoint loads.

By the Cauchy--Schwarz inequality, the dual norm of the remaining even-mode force is at
most $J(l)/\sqrt{4\eps a}$ times its unweighted $L^2(dY)$ norm. This follows by
integrating $J/(ma)$ in~\eqref{p:traceadj} and using $m\ge2$. For odd $m$ the
corresponding factor is $\sqrt{J(l)}/\eps$, by integration of $1/\eps$. For the pure mean
we keep $J$ on the force and use $|u|^2\le-\norm{Wu'}_2^2(\log J)/\eps$. The squared factor in
this case is $J(l)(1-\log J(l))/\eps^2<16$. In all three cases the factor is less than $4$
and we evaluate the norm of a polynomial by Gauss quadrature. This avoids any expansion
of the trial field at the axis.

It remains to bound the norm of the test function. Let $S_z=Gz+(Gz)^T$. Subtracting the
constant axial value of $z$ at the distant wall gives a divergence-free field with zero
trace and the same gradient. By integration by parts on the whole domain we have
\begin{equation}\label{p:Korn}
 \int J\av{|Gz|^2}\dd Y=\tfrac12\int J\av{|S_z|^2}\dd Y
 \le \sum_{l,r}\max(1,J(l))\int_l^r
       \av{\sum_{i\le j}|(S_z)_{ij}|^2}\dd Y .
\end{equation}
Since the weights in $\E$ are at most one, the last expression in~\eqref{p:Korn} bounds
$\et z^2$. The six entries of the strain are polynomials on each slab. We add the
absolute error in the computed strain norm before squaring and summing over the slabs
and test functions.

\subsubsection*{Error estimates for the finite operations}
Since the small dual norms in~\eqref{p:allrows} depend on cancellation at the knots, we
give the error estimates used in \file{dual_tables.py} and \file{dual.py}. As in the
compact calculation we write $\epsilon_{\mathrm{mach}}=2^{-52}$. All array errors in this subsection
are measured in the Frobenius norm.

For the radial polynomials, divisions by $J$, derivatives, background coefficients and
endpoint restrictions we use integer arrays with a common denominator. We either convert
the two integers and divide, or round the exact fraction. We allow $10\epsilon_{\mathrm{mach}}$ times
the rounded absolute value plus the absolute allowance of Appendix~\ref{ap:arith}, and
$12\epsilon_{\mathrm{mach}}$ for the normalization by the square root of the half length. For the
polynomial values and weights on the Gauss grid and the angular transform matrices we
use the interval tables of \file{quadrature.py} and \file{adjoint_grid.py}. For an array
map of width $j$ with midpoint $T$ and radius $R_T$, the error per unit norm of the
input is at most
\begin{equation*}
 e(T)=\norm{R_T}_{\frob}+
  4j\epsilon_{\mathrm{mach}}\,\norm{|T|+R_T}_{\frob} .
\end{equation*}
The second term bounds the sum of absolute products for explicit
binary64 dot products. The implementations use direct unoptimized
contraction or \file{product.c} with fast math disabled.

In computing the strain, the linear force and the signed fluxes at the joints, we apply
a radial table followed by a partial permutation with angular coefficients $a_i$. For
input rows $z_i$ we therefore allow
\begin{equation*}
 e(T)\left(\sum_i |a_i|^2\norm{z_i}^2\right)^{1/2}
\end{equation*}
plus $256\epsilon_{\mathrm{mach}}$ times the norm of the computed contribution. To obtain the angular
coefficients we use products, quotients and square roots of positive sums of squares,
with signs and integer factors. Since we combine fewer than $100$ signed terms, the last
allowance covers the formation of the multipliers and the summation, including an
additional allowance on an initial summand.

For the reverse projection the weighted permutations come first. We use $e(T)$ times the
norm of the resulting array and $256\epsilon_{\mathrm{mach}}\norm{T}_{\frob}$ times the sum of the
norms of the incoming terms. At an endpoint only the first four rows are needed since
all the other traces vanish. We add these bounds over the distinct tables.

For the horizontal products let $M,N$ be the sums of the axial and angular cutoffs,
respectively. We take
$4(\lfloor M/2\rfloor+1)$ equally spaced axial nodes and $N+1$
azimuthal nodes on a half-period, shifted by half a step. The axial
grid size exceeds $2M$. At each axial output frequency the symmetry
fixes the angular parity in each component, giving exact cosine or sine
orthogonality through degree $N$. With normalized real harmonics
and normalized grid the forward transform is isometric on admissible
coefficients. Its transpose is a contraction and recovers every
coefficient in the complete product band.

The paired implementation in \file{quarters.h} splits the axial sums
by frequency parity and by sine or cosine and the angular sums by
frequency parity. For a fixed output this is a dot product regrouped
into at most four sums, or the transpose of this operation. The
$4j\epsilon_{\mathrm{mach}}$ bound still applies since the unit roundoff is
$\epsilon_{\mathrm{mach}}/2$. The program \file{planes.py} checks the reused
entries to within $10^{-20}$ and adds $10^{-14}$ to the operator
error bound on grids with at most $200$ rows and columns. The
unpaired calculation uses the full grids directly.

Let $\delta_h$ be the maximum of the error bounds for a forward or transpose transform,
including its application. We check that $\delta_h<10^{-7}$.
Let $B$ bound the largest absolute entry of the nonconstant velocity
on the grid and $b_0$ the maximum entry error, including both radial
and angular evaluation. Let $s$ be the computed norm of the six
strain arrays with radial square roots of weights, and $d_s$ its
array error. The map $(S_{ij})_{i\le j}\mapsto S f_0$ has norm at most
$\sqrt6 B$ by Cauchy--Schwarz. Two forward and two reverse transforms
give $(1+\delta_h)^4-1\le5\delta_h$. We use
\begin{equation*}
 3B d_s+\left\{3b_0+4B(5\delta_h+128\epsilon_{\mathrm{mach}})\right\}s
\end{equation*}
as a bound for the contraction error, including the three products per output. We
multiply this bound by $J_*=\max(1,J(l))$ and add the contribution of the radius of $J$
in the mean and $256\epsilon_{\mathrm{mach}} J_*$ times the computed contraction norm. This allows
the array to be used as an initial summand. At the axis we treat the constant pair
chosen above as exact, allowing $128\epsilon_{\mathrm{mach}}$ for its subtraction and $64\epsilon_{\mathrm{mach}}$
for the signed endpoint addition. We check that the radii of the square roots of the
weights used in the subtraction are bounded by $24\epsilon_{\mathrm{mach}}$ times their positive midpoints.

To pass to the dual norm, we identify a computed radial array with the polynomial of
degree less than $K$ whose values at the Gauss nodes are the entries divided by the
\emph{exact} square roots of the weights. By Gauss quadrature this is an isometry from
the array norm to $L^2(dY)$. By~\eqref{p:gaussorder} the polynomial with which we
compare it lies in the same space. Thus on each ordinary slab we can multiply the volume
error by
\begin{equation*}
 \max\left(\frac{J_*}{\sqrt{J(r)}\min(a,(b-\eps)/J_*)},
      \sqrt{(r-l)\max_{Y=l,r}\omega(Y)}\right).
\end{equation*}
Here the first term follows from the horizontal gap and the Cauchy--Schwarz inequality,
and the second from~\eqref{p:tracepure}. On the last slab we use $4$.

For the error in the coordinates we take the square root of the sum of the two maximum
squared trace factors and half the maximum $c_*$ in~\eqref{p:interioradj}. This follows
from the above endpoint and interior estimates since $k_f\ge1$ for every poloidal mode.
For the flux errors before projection we also multiply by $J_*$ to pass to flat
coordinates. In adding the contributions of the two adjacent slabs, the phase term and
the measurements, we allow $256\epsilon_{\mathrm{mach}}$ times the sum of the input norms times the
coordinate bound enlarged to at least one. We check directly that $J\ge10^{-4}$ at the
ordinary endpoints. Thus the effect of cancellation in computing $J$ on these ratios is
below $10^{-10}$ and is covered by the final enlargement of the bound.

In this way for each batch $B'$ we obtain seven numbers satisfying
\begin{equation}\label{p:batch}
 \sum_{i\in B'}\et{z_i}^2\le C_{B'}^2,\qquad
 \sum_{i\in B'}\norm{P_i-\A^*z_i}_{\X^*}^2
 \le\left(\sum_{j=1}^6 e_{B'j}\right)^2 .
\end{equation}
The six errors on the right correspond, in order, to the assembled knots, interior
coordinates, formation of the volume force, projection of the coefficients, volume
integral at the axis and rounding in the assembly. Here we have used the triangle
inequality in the Euclidean direct sum over the tests. We sum the squared bounds over
disjoint batches and keep the additional row $P=\Phi$ separate for the determination of
the speed.

\subsection{The two approximate solutions and their residuals}\label{p:sec:profiles}

We now prove the estimates for the residual of the more accurate profile, the error in
solving for the change of speed, and the difference of the linearized operators at the
two profiles. By polarization of the quadratic term, we can treat the first two
estimates together. We use the following data in \file{pipe-compute/profiles}.
\begin{equation*}
 \begin{array}{ll}
 \file{dyadic16.npz}&(v_0,s_0)\quad\text{for the inverse},\\
 \file{tangent16.npz}&y\quad\text{for the response to the speed column},\\
 \file{int34.npz}&(v_*,s_*)\quad\text{for the nonlinear residual}.
 \end{array}
\end{equation*}
In this subsection $h$ denotes a test function. It is convenient to estimate the
residual in the dual of the space with norm given by
\begin{equation}\label{p:strongdual}
 W_s=\max(1,J/2),\qquad
 \norm h_s^2=\sum_{t=1,2,4}\int J W_s^{-2t}\av{|G h^{(t)}|^2}\dd Y .
\end{equation}
The exponents correspond to the three groups in~\eqref{p:test}. Since $W_s\ge W$, we
have $\norm h_s\le\et h$, so a bound in this dual norm suffices. For any outer wall
beyond the profiles we can extend the tests to the half-line by continuing the mean by a
constant and the fluctuations by zero. We have to estimate
\begin{equation}\label{p:weakcheck}
 \F_0(v_*,s_*)h,\qquad
 (\A y-\partial_X w_0)h .
\end{equation}
In the second expression, subtracting the speed derivative $\partial_X w_0$ amounts to replacing
the variation in each factor of the convection term by $y-\ex$. We also include $1000\Phi(y)\Phi(h)$.

\subsubsection*{Integer description of the fields}
In each file the coefficients and the speed shift have a common denominator which is a
power of two. The knots are binary rationals except for the axis, which is exactly
$22/3$. The stored coefficients refer to ordinary, unnormalized cosines and sines. Letting
\begin{equation*}
 \mathfrak m=(1+\ind_{m\ne0})(1+\ind_{n\ne0}),\qquad
 \bar k=\begin{cases} k_f,& k_f>0,\\1,& k_f=0,\end{cases}
\end{equation*}
we multiply the stored potentials by $\bar k/\sqrt{\mathfrak m}$ to obtain the normalized
potentials in~\eqref{p:potentials}. For instance, the unnormalized coefficient of the
inward flat component of a poloidal mode is $k_f^2\psi_{\rm raw}$, and that of the
toroidal swirl at $n=0$ is $ma\,D_{\rm raw}$. Consequently no square roots enter the
ordinary trigonometric coefficients of the stored fields.

On $[l,r]$ we take $\xi=(2Y-l-r)/(r-l)$ and denote by $I$ integration from
$-1$ to $\xi$. We use the physical derivatives in the linear and cubic Hermite
interpolation. The scalar interior functions for the stored profiles and the
unnormalized tests in this subsection are
\begin{equation}\label{p:rawshapes}
 \lceil\sqrt{2i+3}\rceil I \Leg_{i+1},\qquad
 \frac{r-l}{2}\lceil\sqrt{2i+5}\rceil I^2\Leg_{i+2},\qquad i\ge0 .
\end{equation}
These are the functions of~\eqref{p:shapes} divided by $\sqrt{(r-l)/2}$. For each stored
nonconstant mode on an ordinary slab we use the factors $J^3,J^4$ of
Appendix~\ref{p:sec:adjoints}. Thus the poloidal slope in the endpoint interpolant is
$(\psi'+4\eps\psi/J)/J^4$. We divide the interior coefficients by the corresponding
power of $J$ at the midpoint.

We omit these factors for the mean and on the last slab. At the axis we retain only
$n=0$ and clamp the nonconstant potentials so that $D=O(J)$ and $\psi=O(J^2)$. This
gives a field of finite physical $H^1$ norm. Since here we keep the weak formulation, we
do not need a condition on the third derivative at the axis.

In \file{pipe_profile.py} we check the angular representation, common traces, zero
continuations of the modes which disappear, normalization of the mean and divergence
free condition by exact polynomial identities. At the remote end the fluctuations vanish
and we extend the mean by a constant. For each polynomial array we use integer
numerators and one positive denominator. To multiply by $J$ we use the three-term
Legendre recurrence, and to differentiate we use
\begin{equation*}
 \Leg_j'=\sum_{i<j,\,j-i\ {\rm odd}}(2i+1)\Leg_i .
\end{equation*}
We check that the remainder vanishes in every division by $J$. For the products we use the formula
\begin{equation}\label{p:triple}
 \tfrac12\int_{-1}^1 \Leg_i\Leg_j\Leg_k\dd\xi
 =\frac{\binom{2s-2i}{s-i}\binom{2s-2j}{s-j}\binom{2s-2k}{s-k}}
 {(2s+1)\binom{2s}s},\qquad s=(i+j+k)/2.
\end{equation}
Here the integral vanishes if $s$ is not an integer or one of the triangle inequalities
fails. Formula~\eqref{p:triple} follows by induction from the three-term recurrence and orthogonality.

\subsubsection*{All coefficients of the weak equation}
On an ordinary slab we write $v=u\ex+f$ as in~\eqref{p:decomp}.
Since $f=J^2\widetilde f$ with $\widetilde f$ polynomial in $Y$, the three columns
of $Gf/J$ are
\begin{equation*}
 J\partial_X\widetilde f,\qquad J\partial_Y\widetilde f-2\eps\widetilde f,\qquad
 \partial_Z\widetilde f+\eps\mathcal K\widetilde f .
\end{equation*}
The tensor square of the axial mean makes no contribution by periodicity. Thus
the stress paired with $Gh$ in~\eqref{p:force} is
\begin{equation}\label{p:stress}
 u'\ex\otimes e_y+J\mathcal S,\qquad
 \mathcal S=\frac{Gf}{J}-(s+S\phi+u)\left(\ex\otimes\frac fJ+
 \frac fJ\otimes\ex\right)-\frac{f\otimes f}{J}\,.
\end{equation}
Polarizing~\eqref{p:stress} and adding the phase term gives the second expression in~\eqref{p:weakcheck}.

For an arbitrary test function we use the unweighted basis~\eqref{p:rawshapes}. In a
nonconstant harmonic, its physical axial and inward components are polynomials divided
by $J$, while the angular component is a polynomial. Thus the lowest possible power of
$J$ in the gradient is $J^{-2}$, which cancels in the pairing with $J^2\mathcal S$. For the
pure mean we pair $Ju'+J^2\mathcal S_{xy}$ with the $Y$ derivative of the axial test component.

Suppose that on this slab the two angular cutoffs are $M,N$ and there are $L$ interior
functions. The quadratic term requires \emph{all} harmonics through $2M,2N$. Since the
degrees of $f/J$ and $Gf/J$ are at most $L+6$, the stress has degree at most $2L+15$ after
inclusion of the nonnegative powers of $J$ from the test. The lowest Legendre degree of
each interior test function or its derivative is at least its index. Hence by
orthogonality $2L+16$ interior functions suffice. We retain the traces even for modes
absent from an adjacent slab.

After enclosure of the quadratic tensor, \file{pipe_weak.py} uses
integer contractions with the appropriate signs, derivatives and
curvature terms in~\eqref{p:grad}. The angular multipliers have common
denominator $22\cdot512^3$. Equal ordinary phases pair with weight
$1/\mathfrak m$. The projection of a trigonometric flux against a real
phase with $s_1$ sine factors is the real part of $\ii^{s_1}$ times
the complex coefficient in the nonnegative quadrant. We multiply the normalized radial
average by $r-l$.

\subsubsection*{The fixed-point convolution}
For the nonlinear product we use signed $128$-bit integers with unit
$\omega_0=2^{-120}$. In \file{pipe_fixed.c} we shift the unsigned magnitude of the
product by $120$ bits and check the output range. We check all sums and differences for overflow.

The quadrature and Fourier tables in \file{pipe_flux.py} use the same unit. For Gauss
order $K$, we verify $K$ disjoint sign-changing brackets of width $4/2^{144}$ for the
zeros of $\Leg_K$. As in Appendix~\ref{c:sec:arithmetic}, we use
$\norm{\Leg_j'}_\infty\le j^2$ to estimate the Legendre values. The normalized weight at a
root $\xi$ is $(1-\xi^2)/(K \Leg_{K-1}(\xi))^2$. The rounding error is at most two units
for each weight and polynomial value and at most five units for each rounded product. By
repeated use of the half-angle identities with square roots at spacing $2^{-160}$, we
enclose the radix-two roots of unity and verify an error of at most two fixed units in
complex modulus.

We scale each of the two velocity fields by a power of two so that in each component
four times the sum of the absolute real and imaginary Legendre coefficients in the
stored complex quadrant is at most one. It follows that the sum of the absolute values
of the coefficients over all angular frequencies is at most one. We take $K=2L+13$
Gauss nodes. The product has degree at most $K-1$, so before rounding the Gauss rule
gives all the moments through this degree exactly. To avoid aliasing of the quadratic
frequencies we take the first powers of two strictly above $4\max(M,1)$ and $4\max(N,1)$
as the horizontal transform lengths. Denote their product by $P$.

In units of $\omega_0$, the errors in the complex input, tables and real products give a
bound of $4(L+7)+2$ for the coefficient error at a Gauss node. A forward butterfly changes
an entrywise bound $e$ to at most $2e+7$ if $e\omega_0<1$. Indeed, the error of two
units in the root of unity is multiplied by at most two, and truncation of the four real
products in the complex multiplication contributes at most $2\sqrt2$. Iterating this
estimate gives the bound $E_0=P(4(L+7)+12)$ for the velocity sample error. Taking $k=1$
for a single product and $k=2$ for the polarized sum, we obtain for the angular
coefficient error the bound
\begin{equation*}
 Z=k(3E_0+1)+(2k+8)\log_2 P ,
\end{equation*}
since inverse butterflies halve at each stage and the exact intermediate
magnitudes are bounded by $k$. The checks $\omega_0\max(E_0,Z)<1$
justify the bounds recursively.

For $n_*=(4\max(M,1)+1)(4\max(N,1)+1)$ a bound on the normalized
tensor error is
\begin{equation*}
 3\omega_0\left[(1+\lfloor\sqrt{n_*}\rfloor)Z+
 (1+\lfloor\sqrt{2n_*}\rfloor)K^2(5(k+1)+1)\right].
\end{equation*}
For the first term we use Parseval's identity at the Gauss nodes and orthogonal
projection. In the second term we have $K$ truncations of the weighted table per real
moment, and the square root of the sum of the inverse Legendre masses is also $K$.
Denote by $\delta_1$ the resulting bound after restoring the two rational scaling
factors. Since the physical stress contains $f\otimes f$, by the Cauchy--Schwarz
inequality in~\eqref{p:strongdual} the dual norm of this error is bounded by
\begin{equation*}
 32\sqrt{r-l}\,J(l)^{5/2} W_s(l)^4\,\delta_1 .
\end{equation*}
Here $32$ allows for the transposes and reflected harmonics. On the last slab we compute
the products exactly.

\subsubsection*{The last slab, interior estimates and joint loads}
On the slab containing the axis only the tests with $n=0$ contribute. Let $T$ denote the
full physical stress for either of the expressions in~\eqref{p:weakcheck}. For each
nonconstant axial mode we project $T_{xy}$ at $Y_u$ onto its ordinary test phase and
denote the projection by $c$. To remove a singularity in the pairing we subtract the
corresponding field, constant in $Y$, in this component alone. The dual norm of the
subtracted term is bounded by
\begin{equation}\label{p:axiscost}
 \left(\tfrac12(Y_u-l)J(l)\sum \mathfrak m |c|^2\right)^{1/2}
\end{equation}
by~\eqref{p:strongdual}. We make this subtraction only in estimating the functional.

Indeed, the subtraction makes the singular axial numerator vanish at the axis. The
radial and angular terms occur in the combination $T_{yy}-T_{zz}$, which we also check
to vanish there. Thus all remaining divisions by $J$ in the contraction have zero
remainder. For each unnormalized potential $v_1$ we obtain in \file{pipe_axis.py} a
polynomial functional of the form
\begin{equation*}
 \int_l^{Y_u} (A_0 v_1+B_0 v_1'+C_0 v_1'')\dd Y ,
\end{equation*}
where $C_0=0$ in a toroidal mode. Let $\mathcal H a(Y)=\int_Y^{Y_u}a(t)\dd t$,
$M=B_0+\mathcal H A_0$ and $N=C_0+\mathcal H M$. By integration by parts we obtain the
load $(\mathcal H A_0)(l)$ on the left endpoint value and, in a poloidal mode,
$(\mathcal H M)(l)$ on the left slope. The interior terms are $\int M D'$ and
$\int N\psi''$, respectively. In the latter integral we subtract $\gamma J$ from $N$,
with $\gamma=\int N/\int J$, and add $(-\eps\gamma,-J(l)\gamma)$ to the two left loads.
Indeed, we have
\begin{equation*}
 \int_l^{Y_u}J\psi''\dd Y=-\eps\psi(l)-J(l)\psi'(l),
\end{equation*}
first for smooth tests, since the traces of $\psi,\psi'$ vanish at the axis.

The remaining interior coefficient $P$ vanishes at the axis. Thus
$\int P^2/J$ is a polynomial integral. For normalized toroidal tests
$\int J|D'|^2$ is part of~\eqref{p:strongdual}. For normalized poloidal
tests the axial component is a signed copy of $\psi'/J$, so
\begin{equation*}
 \int_l^{Y_u} J|\psi''|^2\dd Y\le
  (J(l)^2+\eps^2/(ma)^2)\norm{h_{m,0}}_s^2 .
\end{equation*}
By the Cauchy--Schwarz inequality with the above factors, we obtain the interior
estimate, with the additional factor $\mathfrak m/\bar k^2$ for the squared loads in the
unnormalized basis. To justify the calculation for general tests on the finite domain,
we subtract the wall constant, approximate by smooth divergence-free fields and average
over the symmetries. Adding a constant to restore the normalization at zero gives the
desired density.

For an interval $[l,r]$ away from the axis and a nonconstant harmonic, let
$\sigma_1^2=(ma)^2+(nb-\eps)_+^2/J(l)^2$. The covariant horizontal gap is at least
$\sigma_1$. By~\eqref{p:potnorm}, in normalized coordinates $|D'|^2+|\psi''|^2$ is the
squared magnitude of the horizontal part of the derivative of the flat test. Its
integral on this interval is bounded by the local squared norm in~\eqref{p:strongdual} times
\begin{equation*}
 C_1^2=\frac{W_s(l)^{2t}}{J(r)}\max(1,J(l)^2+\eps^2/\sigma_1^2).
\end{equation*}
Indeed, $(Jh_x)'=Jh_x'-\eps h_x$ and $\tilde h_z'=h_z'$. For an axially averaged poloidal mode
only the latter occurs and we can replace the maximum by $1$. For the pure mean we take
$C_1^2=W_s(l)^2/J(r)$. By orthogonality the multiplier for each squared interior load in
the unnormalized basis is
\begin{equation*}
 \frac{r-l}{4}\frac{\mathfrak m}{\bar k^2} C_1^2 .
\end{equation*}
Here the factor $(r-l)/4$ follows from the lower bound on the squared norm of the highest
derivative in~\eqref{p:rawshapes}. We sum over the modes and the disjoint intervals,
include the interior term at the axis and take the square root.

It remains to estimate the traces. At a knot $Y$ with $j=J(Y)>0$, let $d=1/(ma)$ for
$n=0,m>0$ and $d=j/(1+ma\,j+nb)$ for $n>0$. Write $j_+=j+\eps d$ and
$\sigma_+^2=(ma)^2+(nb-\eps)_+^2/j_+^2$. Averaging the fundamental theorem of calculus on
$[Y-d,Y]$, we obtain
\begin{equation*}
 |h(Y)|^2\le 2d\int |h'|^2+\frac2d\int|h|^2
 \le\frac{2\max(1,j_+/2)^{2t}}j
       \max\left(d,\frac1{d\sigma_+^2}\right)\norm{h_{m,n}}_s^2 .
\end{equation*}
In flat coordinates we multiply this bound by $\max(1,j^2)$. Since $k_f\ge1$ for
poloidal harmonics, this bounds both values and slopes in the squared
sum~\eqref{p:potnorm}. For the pure mean we have
\begin{equation*}
 |u_{\rm test}(Y)|^2\le |Y|\max(1,1/j,j/4)\norm{h_{0,0}}_s^2
\end{equation*}
by the normalization at zero and the maximum of $W_s^2/J$ between zero and $Y$.

At each knot we add the signed loads from the adjacent intervals, including the modes
which disappear, and omit the pure mean load at zero. For the speed response we include
the phase term $1000a^2 y_{\rm raw}(-1,0;0)/2$ before estimating the sum. Multiplying
the squared loads by $\mathfrak m/\bar k^2$ and the corresponding trace bound, we obtain a
Euclidean norm at each knot. We add the resulting bounds over the knots to the interior
estimate, the flux errors and~\eqref{p:axiscost}. In \file{pipe_balance.py} we use
integer ceilings and integer square roots to round positive rational multipliers upward
at spacing $2^{-96}$ and norms upward at spacing $2^{-160}$.

\subsubsection*{Comparison of the operators}
Let $P_1,Q_1,F_2$ bound, uniformly in the horizontal variables, the differences of the
rolls, the axial components of the axial averages \emph{including the speed shift}, and
the waves of the two transporting velocities, respectively. In \file{pipe_compare.py} we
obtain these bounds on each slab by summing the absolute differences of the ordinary
trigonometric and Legendre coefficients, extending the profile with shorter support by
its constant mean. We set
\begin{equation}\label{p:diffcost}
 \begin{aligned}
 C_u&=2\left[\int |Y|\max(1,J)(WP_1+W^2 F_2)^2\dd Y\right]^{1/2},\\
 C_q&=\frac2{b-\eps}\sup J(P_1+WF_2),\\
 C_p&=\frac2{b-\eps}\sup J(P_1+W^{-3}Q_1+W^{-2}F_2),\\
 C_w&=\frac2a\sup(P_1+Q_1+W^2F_2).
 \end{aligned}
\end{equation}
To see how these bounds arise, we pair both terms in the differentiated tensor with the
gradient of the test function. The product of two axial components independent of $X$
makes no contribution. In the axial average the product of an axial and a transverse
component pairs only with the axial component of the test. A mean and a wave pair only
with waves, whereas the product of two waves can pair with all components.

For $u$ we use $|u(Y)|\le\sqrt{|Y|/\min(1,J)}\,\norm{W u'}_2$
by~\eqref{p:meantrace}. For $p,q$ we use the angular gap $(b-\eps)/J$ and
for $w$ the axial gap $a$. By the Cauchy--Schwarz inequality with the corresponding
test weights we thus obtain~\eqref{p:diffcost}. The Euclidean norm of these four bounds
estimates the derivative difference in~\eqref{p:defects}. Integrating by parts in $X$
gives $(\int JW^4 F_2^2\dd Y)^{1/2}$ for the difference of the speed derivatives.
In the first line of~\eqref{p:diffcost}, the factor $J$ from the measure cancels
the singularity at the axis. Beyond both supports only the constant $Q_1$
remains, and there $JW^{-3}=J_0^3/J^2$.

For the profile integrals in \file{pipe_metrics.py} we use~\eqref{p:triple}. The changes
of weights at $-10$ and $\pm4$ occur at knots, and the identity $2\eps\phi=1-J^2$
determines the sign in the wave mass. In averaging the squares in the angular variables
we use the factor $1/\mathfrak m$. We round each integral down to a multiple of $2^{-128}$ and
add one unit for the upper bound. We enclose square and cube roots by integer comparisons.

To prove the dependence on both periodic variables we exhibit two coefficients which do
not vanish anywhere in the ball~\eqref{p:ball}. At $Y=0$ let $a_1$ be the normalized
cosine coefficient of the azimuthal velocity at $(m,n)=(1,0)$ and $b_1$ the
corresponding coefficient of the axial velocity at $(0,1)$. Both coefficients and $\Phi$
are given directly by the endpoint values.

Indeed, on $[-1,0]$ we have $J\ge1$, $W=1$, and the horizontal gaps are at least $a$ and
$b/(1+\eps)$ for the respective components. By the one-sided trace estimate each of the
three traces has norm less than $2$ on $\X$. Since $a_1<-5$ and $b_1<-49$ for the
refined profile, the assertion follows.

\subsection{Pointwise bounds for the reference field}\label{p:sub:envelopes}
For Table~\ref{p:tab:ext} and~\eqref{p:extfourier} the program
\file{envelopes.py} converts the exact Legendre arrays to Bernstein
controls in each radial interval. In degree $N$ the transform from
Legendre index $j$ to control $r$ has entries
\begin{equation*}
 \binom Nr^{-1}\sum_k(-1)^{j-k}\binom jk^2\binom{N-j}{r-k}.
\end{equation*}
This follows from the formula for the shifted Legendre polynomials by raising the degree
to $N$. At each control the sum of the absolute values of the ordinary trigonometric
coefficients bounds the corresponding component at every angle. Taking the squared
Euclidean norm and then the maximum over the controls gives by convexity a bound valid
at every radius.

For~\eqref{p:extfourier} we sum the absolute values over components and harmonics with
the indicated weights on the angular index. This bounds the weighted sum of Euclidean
norms since each cosine or sine contributes two complex coefficients of half its
amplitude. We make all comparisons with integer arithmetic. Beyond the outermost
interval the mean is constant and the fluctuations vanish.

For the estimates in~\eqref{p:strain} and~\eqref{p:compacttable} we add $SJ$ to the $xy$
entry of the computed gradient, which already includes the mean correction, and take the
symmetric part. On $I_0$ we first remove the nonconstant axial modes from the strain. At
each Bernstein control we use \file{compact_envelopes.py} to perform the following
integer calculation in the two horizontal angles.

We round each rational coefficient to the nearest multiple of $2^{-25}$.
By the half-angle identities we enclose the sine and cosine values at dyadic
angular fractions with error at most $2^{-23}$. We use integer square roots at
spacing $2^{-100}$ and compare each rounded trigonometric entry with its
enclosure. We compute the two horizontal transforms at scale $2^{48}$,
rounding to scale $2^{25}$ after each one, and finally to scale $2^9$.

The checks limit the number of coefficients per entry to $47000$,
the number of angular columns to $241$ and the absolute coefficient
sum to $2048$. In the first transform the absolute product sum is
at most $2049\cdot2^{48}$. In the second, rounding the first-stage
entries adds at most $241/2$ at scale $2^{25}$ before multiplication
by $2^{23}$, still within signed $64$-bit arithmetic.
The error per entry is at most
\begin{equation*}
 \frac{47000}{2^{26}}+\frac{2\cdot2048}{2^{23}}
      +\frac{242}{2^{26}}+\frac1{2^{10}}<\frac4{2^9}.
\end{equation*}
Hence $12/2^9$ suffices on a symmetric three by three matrix or on
a vector of up to nine entries.

For a component with ordinary coefficients $v_{mn}$ the interpolation
error on a grid of size $N_X$ by $N_Z$ is at most
\begin{equation*}
 5\sum_{m,n}|v_{mn}|\left(\frac{m^2}{N_X^2}+
                         \frac{n^2}{N_Z^2}\right).
\end{equation*}
Indeed, we apply the one-dimensional estimate $\Delta^2\sup|f''|/8$ successively in the
two angles and use $\pi^2/2<5$. For the symmetric strain we take the largest row sum of
the component errors and for the other fields their Euclidean norm. To prove the matrix
inequality we subtract both allowances as scalar multiples of the identity from
\begin{equation*}
 \sym GV_0+\begin{pmatrix}
 x&-s_1&0\\ -s_1&y&0\\ 0&0&z_1
 \end{pmatrix},
\end{equation*}
and check the positivity of all leading principal minors at every angular grid point and
every radial control. At scale $2^9$ the absolute values of the entries are at most
$2^{19}$, so that signed $64$-bit arithmetic suffices for the determinant. By convexity
of the cone of positive semidefinite matrices, the inequality holds after interpolation
in the angles and then on the entire slab. For the amplitude estimates we use the
convexity of the norm.

\subsection{Reproducing the computations}\label{ap:replay}
To reproduce the finite estimates, run the following command in
\href{\codetree/InverseReynolds}{\file{InverseReynolds}}.
\begin{verbatim}
python3 -B verify_pipe.py --work /tmp/pipe-verification
\end{verbatim}
The calculation requires a little-endian $64$-bit platform, Python
3.11 or later, NumPy, SciPy, a C11 compiler supporting signed and
unsigned $128$-bit integers, a C++17 compiler and a BLAS library with a C interface.
Each run writes new logs and checks the adjoint residuals. The option
{\small\verb|--recompute|} regenerates the candidate columns in the
work directory, while {\small\verb|--replay|} requires existing
columns. With {\small\verb|--full-transform|} the horizontal
transforms are evaluated without pairing reflections. Only a full
run can report completion.

The above command also checks the finite sum in Section~\ref{p:pressure}.
To check it separately without solving the adjoint equations, run
\begin{verbatim}
python3 -B pipe-compute/verify_pressure.py
\end{verbatim}

\end{document}